\documentclass[11pt]{article}
\usepackage[letterpaper,top=0.94in,bottom=0.96in,left=1.04in,right=1.04in,headheight=14pt,headsep=17pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,booktabs,enumitem}
\usepackage[final]{microtype}
\usepackage{upquote}
\usepackage{xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{12354C}
\definecolor{sea}{HTML}{086764}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={Power savings for exceptional Galois groups in every degree},
pdfauthor={Alexei Entin (Contributor), ChatGPT 6.3 Astra (AI author)}]{hyperref}
\titleformat{\section}{\large\sffamily\bfseries\color{ink}}{\thesection}{0.8em}{}
\titleformat{\subsection}{\normalsize\sffamily\bfseries\color{sea}}{\thesubsection}{0.65em}{}
\titlespacing*{\section}{0pt}{2.0ex plus 0.5ex}{1.0ex}
\titlespacing*{\subsection}{0pt}{1.5ex}{0.65ex}
\setlist[enumerate]{leftmargin=*,topsep=3pt,itemsep=2pt}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathbb A}
\newcommand{\OO}{\mathcal O}
\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\disc}{\operatorname{disc}}
\newcommand{\eps}{\varepsilon}
\newcommand{\BL}{\textup{(BL)}}
\newcommand{\htp}{\operatorname{ht}}
\newcommand{\paper}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\sep}{\mathrm{sep}}
\newcommand{\all}{\mathrm{all}}

\newcommand{\FF}{\mathbb F}
\newcommand{\EE}{\mathbb E}
\newcommand{\HH}{\mathbb H}
\newcommand{\cD}{\mathcal D}
\newcommand{\cL}{\mathcal L}
\newcommand{\cS}{\mathcal S}
\newcommand{\cF}{\mathcal F}
\newcommand{\cK}{\mathcal K}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\BM}{\mathrm{BM}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\small\color{sea}\bfseries ARITHMETIC STATISTICS
\hfill 18 DECEMBER 2026}\par
\vspace{0.7em}
\noindent{\LARGE\sffamily\bfseries\color{ink}Proof of the van der Waerden conjecture in enumerative Galois theory}\par
\vspace{0.75em}
\noindent\begin{minipage}[t]{.51\linewidth}
{\sffamily\bfseries\color{sea}Alexei Entin}\enspace{\small Contributor}\\[2pt]
{\small Tel Aviv University\\
\href{mailto:aentin@tauex.tau.ac.il}{\texttt{aentin@tauex.tau.ac.il}}}
\end{minipage}\hfill
\begin{minipage}[t]{.47\linewidth}
{\sffamily\bfseries\color{sea}ChatGPT 6.3 Astra}\enspace{\small AI author}
\end{minipage}\par
\vspace{0.7em}
\noindent\textbf{Abstract.}
Van der Waerden conjectured in 1936 that for any fixed $n\ge 1$ we have
$$\#\left\{f=X^n+\sum_{i=0}^{n-1}a_iX^i\in\mathbb Z[X]:|a_i|\le H,\,\mathrm{Gal}(f/\Q)\neq S_n,\,f\mbox{ has no root in }\mathbb Q\right\}=o(H^{n-1}).$$

The weaker bound $O(H^{n-1})$ was proved by Bhargava and the original conjecture was settled for $n\ge 40$ by Anderson et al \cite{TwistedChowla} who also obtained the result for $n\ge 6$ (private communication). The cases $n\le 4$ were previously known.

Here we complete the remaining case $n=5$ and settle the conjecture in full. We also include a proof for $6\le n\le 39$ for completeness. A power saving error term is obtained in all results. We give two proofs: one shorter and with a better error term, but assuming the Bombieri-Lang conjecture on rational points on varieties of general type, AI-generated proofs of which were recently obtained by Alp\"oge and OpenAI; the other longer and with weaker power saving exponents, but only relying on prior human literature.
\\ \\
The new results in this paper were obtained by ChatGPT 6.3 Astra and ChatGPT 6.2 Astra under the guidance of the contributor and reviewed by Claude Opus 5.5. The abstract is written by the contributor and the rest of the paper was written by ChatGPT under the guidance of the contributor. The paper was not reviewed by a human.

\section{Introduction and main results}

For an integer \(n\ge1\) and a real \(H\ge2\), write
\[
 \mathcal B_n(H)=
 \{f=X^n+a_1 X^{n-1}+\cdots+a_n\in\Z[X] : \max_i |a_i|\le H\}.
\]
On the separable locus \(G_f\le S_n\) denotes the Galois action on the roots,
up to conjugacy. Write \(P_i=\{\sigma\in S_n:\sigma(i)=i\}\).
Let \(E_n^\sep(H)\) count separable \(f\in\mathcal B_n(H)\) with
\(G_f\ne S_n\) and \(G_f\ne P_i\) for every \(i\). In particular we count the
transitive copy of \(S_5\) in \(S_6\). Let \(E_n^\all(H)\) add \emph{every}
polynomial of discriminant zero. Write \(I_n\) and \(R_n\) for the irreducible
and reducible parts of \(E_n^\all\), respectively. Thus repeated roots are
charged to \(R_n\). All implicit constants may depend on the fixed degree.

Let \(N_n(H)\) count all polynomials in the box with nonzero square
discriminant.

\begin{thm}[Unconditional argument in all degrees]\label{allmain}
For each fixed \(n\ge1\),
\[
 E_n^\sep(H)\le E_n^\all(H)\ll_n H^{n-1-\delta_n},\qquad
 \delta_n=
 \begin{cases}
  0.09&1\le n\le4,\\
  10^{-200}&n=5,\\
  1/2{,}000{,}000&n\ge6.
 \end{cases}
\]
For \(n\ge3\) the same bound holds for \(N_n(H)\).
\end{thm}

For \(n\ge3\), a nonzero square discriminant forces \(G_f\le A_n\)
by the Vandermonde determinant. Both \(S_n\) and each \(P_i\) contain
transpositions, so \(N_n(H)\le E_n^\sep(H)\).

\noindent\textbf{Scope of the claim.}
The proof of Theorem~\ref{allmain} uses no conjectural hypothesis.
The argument, including the quintic estimate, awaits independent
verification.

\subsection*{Guide to the proofs}
For degree five use the group reduction in Section~1.1,
Lemma~\ref{det}, Section~6 and Sections~\ref{qstart}--\ref{qend}.
Proposition~\ref{boost} moves the triple-root threshold above \(H^2\).
Lemmas~\ref{real} and \ref{small} quantify the real and finite-place
cutoffs. The exponent is checked in Section~\ref{exponent}.

For \(n\ge6\) see \hyperref[roadmap]{How the square sieve gives a saving}
at the end of Section~6.
Sections~\ref{marks}--\ref{fourier} prove the estimates of
Section~\ref{local}. The conditional argument in Sections~2--6
can be read independently.
\\ \\
\noindent\textbf{Weak Bombieri--Lang \BL.}
For every number field \(k\) and every positive-dimensional smooth
projective geometrically integral variety of general type over \(k\),
the \(k\)-points are not Zariski dense.

\smallskip
\noindent\textbf{Status of the hypothesis.}
We use the classical weak Bombieri--Lang conjecture in this formulation
\cite{Lang,CHM,H}. We assume it in Theorem~\ref{main} and its proof.
The only step requiring it is the application of non-density to the
target of a correlation map in Lemma~\ref{uniform}. We do not rely on
any announced proof. Theorem~\ref{allmain} and its explicit savings
are independent of \BL.

\begin{thm}[Stronger estimate under \BL]\label{main}
For every fixed \(n\ge5\), assuming \BL,
\[
 I_n(H)\le E_n^\sep(H)\le E_n^\all(H)\ll_n H^{n-3/2}\log(2H).
\]
\end{thm}
\subsection*{Boundary cases and the reducible contribution}
For \(n\ge3\) we have \(R_n(H)\ll_n H^{n-2}\log^2(2H)\)
unconditionally. For every \(\eps>0\) Chow and Dietmann \cite{CD4} give
\[
 I_3(H)\ll_\eps H^{3/2+\eps},\qquad
 I_4(H)\ll_\eps H^{5/2+1/\sqrt 6+\eps}.
\]
Both \(E_1^\sep\) and \(E_1^\all\) vanish. In degree two
\(I_2=E_2^\sep=0\) and \(E_2^\all=2\lfloor\sqrt H\rfloor+1\)
for \(H\ge4\). The restriction \(n\ge3\) on \(N_n\) is necessary. Linear
discriminants equal one and quadratics with two rational roots
already include \(X(X-r)\) for \(0<|r|\le H\).

\noindent
An alternative convention labels copies of each distinct root \(\alpha\) by
\(1,\ldots,\mathrm{mult}(\alpha)\) and transports each label unchanged.
For a repeated polynomial of degree \(n\ge3\), either there are at most
\(n-2\) distinct roots, or there is just one double root and it is rational.
In both cases the group has order at most \((n-2)!\), so the count under
this convention equals \(E_n^\all\). In degree two the repeated-root action
is trivial and hence equals \(P_1=P_2\), giving count zero. A repeated
quadratic is \((X-r)^2\) with \(r\in\Z\), explaining the displayed formula.
Every irreducible quadratic has group \(S_2\). Degree zero is outside the
problem.

\subsection*{Remark on effectivity}
\noindent\textbf{Theorem~\ref{allmain} is effective in principle.
Theorem~\ref{main} can also be made effective if either of the recent
claims on uniform Bombieri--Lang or effective Vojta holds in the form
specified below. The proof from qualitative \BL\ alone is ineffective.}
Here effectivity means an algorithm which, given \(n\), computes
an implied constant \(C_n\) and a threshold \(H_0(n)\).
The exponents are explicit in both theorems.

For Theorem~\ref{allmain}, Section~\ref{computing} explains how to
bound the constants and the excluded primes. We have not evaluated
these bounds numerically.

For Theorem~\ref{main}, the missing input is a computable bound on
the number and degrees of the curves covering the rational points
of the surfaces in Proposition~\ref{tf}. Qualitative \BL\ gives no
procedure here for bounding the exceptional sets in Lemma~\ref{uniform}.
Finiteness off an unspecified proper closed set would leave the same
problem.

The uniform hypersurface claim supplies the required degree bound
directly, independently of the heights of the plane coefficients
(Section~\ref{uniformeffective}). Alternatively, the effective Vojta
claim computes exceptional sets and height constants on individual
correlation targets. This suffices by a finite induction
(Section~\ref{vojtaeffective}). We treat both stronger assertions as
hypotheses. Neither is needed for the stated estimate under \BL.

\clearpage
{\small\setlength{\parskip}{0pt}\tableofcontents}
\clearpage

\subsection{Prior work and the group reduction}\label{lit}
Van der Waerden \cite{VDW} studied how often the full symmetric group
fails to occur. In the monic box, the linear factor obstruction is already
visible in Chela's asymptotic for reducible polynomials \cite{Ch}.
Knobloch \cite{Kn} and Gallagher \cite{Gal} developed quantitative
estimates. Gallagher's large sieve gives \(O_n(H^{n-1/2}\log(2H))\).
For quantitative Hilbert irreducibility and subsequent bounds on
exceptional groups see Cohen \cite{Coh},
Dietmann \cite{DQ,Dist,Diet} and Anderson et al.\ \cite{And}.
Bhargava \cite[Theorem 1]{B} proved \(O_n(H^{n-1})\) for the full
exceptional count in the range \(n\ge3\) used here. The strong question
is whether one gains a power after excluding the point stabilizers.
The reducible contribution under this convention is treated in
Lemma~\ref{red}. For the probabilistic questions raised by square
discriminants see Bary-Soroker, Ben-Porath and Matei \cite{BBM}.

Anderson, Chow, Dietmann, Hokken, Koymans, Lemke Oliver, Sawin and
Shusterman \cite[Theorem 1.2]{TwistedChowla} established the strong
form for every \(n\ge40\). In our notation their bound for monic
irreducible polynomials in the same coefficient box is
\(I_n(H)\ll_n H^{n-1-1/440}\). Adding the reducible contribution
\(R_n(H)\ll_n H^{n-2}\log^2(2H)\) from Lemma~\ref{red} gives the
same bound for \(E_n^\all(H)\). Their saving in this range is
stronger than the one in Theorem~\ref{allmain}.

Chow and Dietmann \cite[Theorems 1.4 and 1.6]{CD4} give the bounds in
degrees three and four stated above. Their quintic bound
\cite[Theorem 1.1 and (1.3)]{CD} is \(O(H^{3.91})\) for irreducibles
with solvable group. These account for every transitive quintic group
other than \(A_5,S_5\). In higher degrees the following reduction
specifies exactly which irreducibles we still have to consider.
For \(n\ge5\) put
\begin{equation}\label{residual}
 J_n(H)=\#\{f\in\mathcal B_n(H): f\ \text{irreducible},\
                 G_f\not\supseteq A_n\}\ll_n H^{n-1.017}.
\end{equation}
We give the precise ranges of the estimates used here.
For \(n\ge5\) outside \(\{7,8,10\}\), the monic irreducible count
in \eqref{residual} is exactly the one bounded by
\(\ll_n H^{n-1.017}\) in \cite[Theorem 1.7]{CD}.
For \(n=10\), use Bhargava \cite[Corollary 3(a)]{B}, which gives
\(\ll_n H^{n-2}\) for any prescribed primitive group distinct from
\(A_n,S_n\) in degrees \(n\ge10\), and Lemma~\ref{imp} for imprimitive
groups. Summing over the finitely many groups costs only a constant.

For \(n=7,8\) use \cite[Theorem 1.12]{CD}. If \(n\ge3\) is neither an
odd square nor one more than an odd square and \(G<A_n\) is transitive,
then \(d=[S_n:G]\ge6\) and the count with group \(G\) is
\(\ll_{n,\eps}H^{n-3/2+1/\sqrt d+\eps}\). Both degrees qualify, and
\(\eps=10^{-3}\) gives \(\ll_n H^{n-1.09}\).
Again Lemma~\ref{imp} removes the imprimitive groups. By the degree
seven and eight tables of Butler and McKay \cite{BM}, a remaining
primitive group is contained, up to conjugacy, in
\(\mathrm{AGL}_1(7)\) or \(\mathrm{PGL}_2(7)\), respectively.
Indeed the other proper primitive possibilities apart from \(A_n\)
lie in the degree-seven simple group \(\mathrm{GL}_3(2)\), or in
degree eight in \(\mathrm{AGL}_3(2)\) or \(\mathrm{PSL}_2(7)\).
The simple nonabelian groups act evenly. On eight points a
translation is four transpositions and a linear transvection is two,
so \(\mathrm{AGL}_3(2)\) also acts evenly.

The index of a permutation is \(n\) minus its number of cycles.
A nonidentity affine map in degree seven fixes at most one point,
and a nonidentity projectivity in degree eight fixes at most two.
Their indices are therefore at least three, since each nontrivial
cycle contributes at least half its length. Put
\(j=\min_{1\ne g\in G}\ind(g)\), \(b=1-1/j\).
If the number of degree-\(n\) fields with permutation group \(G\)
and absolute discriminant at most \(X\) is \(O(X^a)\), the first
alternative of \cite[Theorem 2]{B} bounds the polynomial count by
\[
 \ll_{G,a} H^{n+1-j}+
 H^{\,n-(n-1)b/(a+b-u)}(\log(2H))^{c},
\]
where \(u=1/(n(n-1))\) for primitive groups and zero otherwise, and
\(c\) counts partitions of \(j\) into at most \(n-j\) parts.
Use Schmidt's bound \(a=(n+2)/4\) \cite{Sch}. Replacing \(u\) by zero
and then \(b\) by \(2/3\) can only increase the bound, giving
\[
 \ll_n H^{n-2}+
 H^{\,n-(n-1)(2/3)/(a+2/3)}(\log(2H))^{O_n(1)}.
\]
The subtracted exponent is \(48/35\) for \(n=7\) and \(28/19\)
for \(n=8\). This proves \eqref{residual}.

For an irreducible polynomial the sign action on a Vandermonde
product detects \(G_f\le A_n\). Thus \(I_n\le J_n+N_n\) for
\(n\ge5\). In particular \(A_n\) is the only group for which a
further bound is needed. The argument under \BL\ below does not
require these small-degree group tables.

\subsection{Methods and attributions}
The sieve requires pointwise bounds for a local correlation and
cancellation among translates in the shift and frequency together.
For odd \(p\), Pellet's formula for monic polynomials reads
\[
 \chi_p(\disc f)=(-1)^n\mu_p(f).
\]
Indeed, if \(f\) has \(r\) distinct irreducible factors and no repeated
factor, then \(\mu_p(f)=(-1)^r\) and Frobenius acts on the Vandermonde
product by \((-1)^{n-r}\). Both sides vanish on repeated factors.
For correlations see Carmon and Rudnick \cite{CR}. We fix all
coefficients above degree five and allow additive twists.

The use of twisted discriminant correlations in this problem and
of spaces of sections for the untwisted estimate follows the approach
of Anderson et al.\ \cite{TwistedChowla}. We also credit
E.~M.~O'Dorney for the idea of counting coefficients over a minimal
intermediate field. We give the arguments needed here, including the
passage from mod-two homology to rational sign coefficients in
Section~\ref{marks}. The square sieve and differencing have antecedents
in Heath-Brown \cite{Sieve,HBV} and Heath-Brown and Pierce \cite{HBP}.

In degree five, taking a discriminant twice as in Bhargava \cite{B}
bounds the number of constant coefficients over a fixed four-tuple.
The subsequent counts of index divisors, simultaneous integral values
and rational planes must each retain a power of the box size.

\subsection{The precise conditional input}
In Vojta's conjecture \cite[Conjecture 14.6(b), Proposition 14.9]{V} take
empty boundary. For an ample divisor \(A\) on a smooth projective \(X\)
of general type, choose \(m>0\) with \(mK_X\sim A+D\) for \(D\) effective.
Outside its support \(m h_{K_X}\ge h_A-O(1)\). Vojta's bound
\(h_{K_X}\le\eta h_A+O(1)\) off a proper closed set, with \(\eta<1/m\),
and Northcott's theorem give \BL. Birational passage to a smooth projective
model gives the same non-density on any integral variety of general type
over the field in question, after extension of the field for geometric
components if necessary.

The uniformity argument below needs only non-density.
If one assumes the stronger assertion that the \(k\)-points outside a
proper closed set are finite, adjoining those finitely many points to
the set gives \BL\ since the variety is integral of positive dimension.

\subsection{Counting conventions and the grid bound}\label{grids}
We use geometric dimension and sum the degrees of the components of
the projective closure. For boundedly many equations of bounded
degree this sum is bounded by B\'ezout. Elimination gives the same
uniformity for our fixed projections and strata.

We repeatedly use the following grid estimate over an arbitrary
field. If \(Z\) has dimension at most \(r\) and total degree at most
\(D\), and each coordinate is restricted to a set of size at most
\(M\ge1\), there are at most \(DM^r\) points of \(Z\) in the grid.
It suffices to prove this on each irreducible component. The claim
in dimension zero is the definition of degree with multiplicities
discarded. In positive dimension slice by a nonconstant coordinate.
Each of its at most \(M\) fibers has dimension at most one less and
total degree bounded by the degree of the component, by hyperplane
intersection. Induction proves the estimate. For a constructible
set use its closure. For boxes of different sizes in a base and its
fibers we apply the estimate first to each constant fiber-dimension
stratum of the base and then to each fiber.

\clearpage
\section{Uniformity on surfaces and a determinant estimate}

\begin{lem}[Surface uniformity under \BL]\label{uniform}
Let \(Y\subset B\times\PP^N\) be closed and flat over a finite type base \(B\) over a
number field \(k\), with geometrically integral surface fibers of general
type. Under \BL, for some \(D\) independent of \(b\in B(k)\), at most \(D\)
geometric curves and points on \(Y_b\) of degree \(\le D\) cover \(Y_b(k)\).
\end{lem}
\begin{proof}
The fiber-power method originates in the uniformity argument of
Caporaso, Harris and Mazur \cite{CHM}. The form we need is the
bounded-degree containment in the proof of Hassett's
Theorem 6.2 \cite{H}. We give the argument to specify the uniformity.
Work on one irreducible component of the base at a time, extending the
number field finitely to separate geometric components and shrinking to a
smooth dense affine open. By the surface correlation theorem
\cite[Theorem 1.1]{H}, for some \(r\) a fiber power \(Y_B^r\) admits a
dominant rational map to a positive-dimensional variety of general type.
One can resolve the generic fiber and spread over an open before invoking
correlation, since its conclusion is birational. The same conclusion follows
from \cite[Theorem 0.1]{Abr}. If the geometric theorem is applied over
\(\C\), the map and target can be taken over a finite extension of \(k\).
Indeed, spread a smooth projective model of the target, the dominant map,
and a generically finite pluricanonical system over a finitely generated
\(k\)-algebra. Shrink to preserve smooth integral fibers and the generic
ranks of the two maps, witnessed by nonzero differential minors in
characteristic zero. A closed point then gives the required number field.
 
By \BL, the preimage of the closure of the target's rational points,
together with the indeterminacy locus, gives a proper closed subset
\(Z\subset Y_B^r\) containing the rational points of the product.
Over a smaller open \(Z_b\ne Y_b^r\). Finitely many multihomogeneous
equations in the projective coordinates define \(Z\) there. For each \(b\)
choose such an equation \(\Phi\) nonzero on \(Y_b^r\), with degrees
\(e_1,\ldots,e_r\). Write \(S=Y_b(k)\) and let \(S_{\rm geom}\) consist
of all geometric points of the fiber. For a set \(D\) in this fiber
write \(W_i(D)\) for the span over an algebraic closure of the vectors
of degree-\(e_i\) monomials evaluated on homogeneous representatives
of \(D\). Rescaling a representative preserves this span.
The equation is a multilinear form in these \(r\) vectors. Since it
vanishes on \(S^r\), linearity in the first factor allows every vector
of \(W_1(S)\), with the others still evaluations on \(S\). Repeating
in factors \(2,\ldots,r\) gives vanishing on \(\prod_i W_i(S)\).
If every \(W_i(S)=W_i(S_{\rm geom})\), it vanishes on the whole
geometric product, a contradiction. A linear functional separating
one proper inclusion gives a polynomial vanishing on \(S\) and
nonzero on the fiber. Its degree is bounded by the largest individual
degree in the fixed finite list of equations over the open base. For
empty \(S\) the assertion is immediate.
B\'ezout gives the assertion, since the fiber
degrees are bounded. Noetherian induction treats the complement in the base.
\end{proof}

The curves in Lemma~\ref{uniform} need not have small defining equations.
The following elementary determinant argument uses only bounds on their
degrees and the coordinates to be counted. Its asymmetric box allows one
coordinate to be a polynomial in the roots.

We use the determinant method of Bombieri and Pila \cite{BP} in
its \(p\)-adic form \cite{HB}. The choice of monomials below retains
a logarithmic loss when the second side of the box is a fixed power
of the first.
\begin{lem}[Two coordinates]\label{det}
Fix \(D\ge2\) and \(A\ge1\). For any irreducible
\(F\in\C[x,y]\) of degree at most \(D\) with \(\deg_y F\ge2\), the number of
integer pairs satisfying
\[
 F(x,y)=0,\qquad |x|\le H,\qquad |y|\le H^A
\]
is \(O_{D,A}(H^{1/2}\log(2H))\), uniformly in \(F\).
\end{lem}

\begin{proof}
Write \(d=\deg F\). If there are more than \(d^2\) such points, the kernel
of their evaluation matrix on monomials of degree at most \(d\) is
one-dimensional by B\'ezout. Taking maximal minors of independent rows gives
an integral equation proportional to \(F\) with coefficients
\(O_{D,A}(H^{O_{D,A}(1)})\). Use this equation from now on. At most
\(d(d-1)\) points have \(F_y=0\).
Let \(P=e^{A+4}H^{1/2}\). Each remaining point has \(F_y(x,y)\) a nonzero
integer of size \(O_{D,A}(H^{O_{D,A}(1)})\). Hence a fixed sufficiently
large number of distinct primes in \([P,2P]\) suffices to give at least
one prime with \(F_y(x,y)\not\equiv0\pmod p\) at each point. These primes
exist for large \(H\), and bounded \(H\) is harmless.

For a given prime there are at most \(dp\) such residue classes of pairs,
by fixing \(x\bmod p\). Within one class \(y\) is a single \(p\)-adic analytic
function of \(x\) with integral power-series coefficients about any one
solution \((x_0,y_0)\) in the class. Indeed the formal implicit function
recursion divides only by the unit \(F_y(x_0,y_0)\), and Hensel uniqueness
identifies the series at \(x-x_0\in p\Z_p\).
Take a positive integer \(m\) and the \(2m\) functions
\[
 x^i,\quad x^i y\qquad(0\le i<m).
\]
Any evaluation determinant at \(2m\) points in the class is divisible by
\(p^{m(2m-1)}\). Expanding the columns as series in \(x-x_0\), terms with
repeated powers vanish and the least possible sum of distinct powers is
\(0+\cdots+(2m-1)\). On the other hand the absolute determinant is at most
\((2m)!\,H^{m(m-1)+Am}\).
Take \(m=\lceil\log H\rceil\). For all sufficiently large \(H\),
\[
 \log\frac{P^{m(2m-1)}}{(2m)!\,H^{m(m-1)+Am}}
 \ge m\big((2m-1)(A+4)-(A-\tfrac12)\log H-2\log(2m)\big)>0.
\]
Thus all these determinants vanish. The entire
class lies on a nonzero auxiliary curve of degree at most \(m\), linear or
constant in \(y\). It has no common component with \(F\). B\'ezout gives at
most \(md\) points per class. Summing over the chosen primes gives \(O_{D,A}(Pm)\), as required.
\end{proof}

\section{The ordered roots and their quotients}\label{geom}
Work henceforth with \(n\ge5\). We identify \(\PP^n=\mathrm{Sym}^n\PP^1\)
with degree-\(n\) binary forms up to scale. The coefficient of \(X^n\) is
\(a_0\). Its nonvanishing defines the monic chart \(a_0=1\). Let \(U\)
be the squarefree locus in this chart. The finite quotient morphism
\[
 q:T=(\PP^1)^n\longrightarrow\PP^n,\qquad
  ([u_i:v_i])_{i=1}^n\longmapsto
  \left[\prod_{i=1}^n (v_i X-u_i Z)\right]
\]
satisfies \(q^*\OO(1)=L=\OO_T(1,\ldots,1)\).
For \(G\le S_n\) put \(W_G=T/G\), with finite map
\(\pi:W_G\to\PP^n\). Over a squarefree form the geometric fiber consists
of \(G\)-orbits of orderings. Consequently for \(f\in U(\Q)\)
\begin{equation}\label{lift}
 \pi^{-1}(f)(\Q)\ne\varnothing
 \quad\Longleftrightarrow\quad G_f\text{ is conjugate into }G .
\end{equation}
In particular the forward and reverse implications use the actual
permutation representation.

\begin{lem}\label{surface}
Let a projective plane \(\Pi\subset\PP^n\) meet the squarefree locus,
avoid forms with at most \(n-3\) distinct roots, and have smooth inverse image
\(T_\Pi=q^{-1}(\Pi)\). Then \(T_\Pi\) is geometrically integral. If \(G\)
contains no transposition, \(Y_\Pi=\pi^{-1}(\Pi)=T_\Pi/G\) is an integral
surface of general type over the algebraic closure.
\end{lem}
\begin{proof}
The finite surjective map gives the expected dimension, so \(T_\Pi\) is a complete
intersection of \(n-2\) divisors of class \(L\). It is connected over the
algebraic closure. Indeed, for \(j>0\) the K\"unneth formula gives
\(H^i(T,L^{-j})=0\) for \(i<n\). The Koszul resolution therefore gives
\(H^0(T_\Pi,\OO)=\overline{\Q}\) over \(\overline{\Q}\), and likewise over
any algebraically closed extension. Smoothness now gives integrality.
Adjunction gives the ample canonical bundle
\begin{equation}\label{adj}
 K_{T_\Pi}\simeq L^{n-4}|_{T_\Pi}.
\end{equation}

In the full symmetric group the only nontrivial stabilizers possible
are \(S_2\), \(S_2\times S_2\) and \(S_3\), corresponding to one double
root, two double roots and one triple root. Intersecting with \(G\) leaves
at most an involution interchanging two pairs, or a cyclic group of order
three acting on the triple. The normal space of \(T_\Pi\) in \(T\) is a
trivial representation of the stabilizer, since the defining equations
are pulled back from the base and their differentials are independent.
Thus the two nontrivial eigenvalues on the ambient tangent space occur
on the surface tangent space. They are \((-1,-1)\) or
\((\zeta_3,\zeta_3^{-1})\). In particular the quotient is unramified in
codimension one. The only possible singularities are \(A_1,A_2\), as
linearization gives invariant equations \(uv=w^2\) or \(uv=w^3\).
These are canonical. The canonical divisor downstairs pulls back to
\eqref{adj}, hence is ample, and its pullback to the minimal resolution is
canonical there by crepancy. This proves general type. Formation of the
quotient commutes with the indicated base restriction by averaging in
characteristic zero.
\end{proof}

\noindent
For \(G=A_n\) the quotient on the monic chart is the double cover
\(z^2=\disc(f)\), with \(z\) the Vandermonde product. The calculation
also explains the threshold at five. In degree four the canonical bundle
in \eqref{adj} is trivial.

\section{Pencils and the exceptional directions}
On a plane as in Lemma~\ref{surface}, the uniformity lemma may produce
curves lying over lines. A component of degree one over a line would allow
order \(H\) integral points on that line. We exclude this possibility by
choosing the planes carefully.

\begin{lem}[Pencils without simple branching]\label{pencil}
There is a closed subset \(\mathcal E\) defined over \(\Q\) of the
Grassmannian of projective lines in \(\PP^n\), of dimension at most \(n-1\),
with the following property. On any line \(\ell\notin\mathcal E\) whose
generic form is squarefree, the geometric monodromy on the roots contains
a transposition. In particular, if \(G\) contains no transposition, no
geometric curve on \(W_G\) maps with degree one onto such an \(\ell\).
\end{lem}
\begin{proof}
Over \(\C\), write a pencil as
\[
 [s:t]\longmapsto [B(sF_0+tF_1)],\qquad
 \deg B=n-m,\quad \deg F_i=m,\quad \gcd(F_0,F_1)=1 ,
\]
where \(B\) is the full common factor. The fixed roots of \(B\) have trivial
monodromy. The moving roots form the fibers of the degree \(m\) rational map
\(\varphi=[-F_1:F_0]\) of projective lines. A branch value of total
ramification weight one, meaning \(\sum_{P\mapsto b}(e_P-1)=1\), gives a
transposition. Even if a moving root meets a fixed root in this fiber,
the extra fixed sheets have trivial monodromy around it. Deleting further
unbranched values does not remove any of the monodromy of the moving cover.

For \(m\ge2\), the absence of weight-one values implies that at most
\(m-1\) distinct branch values occur, by Riemann--Hurwitz.
The locus of such maps with parametrized target has dimension at most
\((m-1)+3\). To see this, for fixed branch values the fundamental group
of the punctured sphere is finitely generated, so only finitely many
permutation representations into \(S_m\) occur. The corresponding covers
are determined up to source isomorphism by the covering classification
and unique extension over the punctures. Parametrizing a genus-zero source
adds three dimensions. This is an algebraic dimension count, since the
branch divisor is algebraic in the map. For example it is given by the
binary discriminant of \(sF_0+tF_1\), whose multiplicities are the local
ramification weights. The condition of at most \(m-1\) support points is
closed in the relevant symmetric power.

Passing to the pencil forgets the target parametrization, subtracting three
dimensions. Equivalently the ordered independent pairs modulo common
scaling form a \(\mathrm{PGL}_2\)-bundle over the base-point-free pencils.
There are therefore at most \(m-1\) parameters for this moving pencil, also
true for \(m=1\), when the moving pencil is unique. The fixed form \(B\)
adds \(n-m\) parameters. Take \(\mathcal E\) to be the union of the closures
of these algebraic images over all \(m\), including \(m=1\). It has the
asserted dimension and is defined over \(\Q\).

A component of generic degree one over \(\ell\) gives a fixed sheet in the
unbranched locus of the \(G\)-quotient, hence a monodromy-invariant
\(G\)-orbit of orderings. This forces the geometric monodromy into a
conjugate of \(G\), contradicting the transposition.
\end{proof}

Call a plane \emph{good} if it satisfies the geometric hypotheses of
Lemma~\ref{surface}, meets \(U\), and contains no line from \(\mathcal E\).
These are open conditions on the Grassmannian. In particular the incidence
of planes containing a member of \(\mathcal E\) has closed image by
properness.

\begin{lem}[Finitely many directions]\label{directions}
There are a closed subset \(Z_0\subset\PP^n\) of dimension at most two
and finitely many rational two-dimensional vector subspaces
\(V_j\subset\Q^n\) such that every geometric point \(a\in U\setminus Z_0\)
lies on a good plane of the form \(\overline{a+V_j}\), with scalars
extended to the ground field of the point.
\end{lem}
\begin{proof}
Let \(\mathcal E_a\) be the family of lines of \(\mathcal E\) through \(a\).
The incidence of pairs \((a,\ell)\) has dimension at most \(n\).
By properness and the fiber dimension theorem,
\[
 Z_0=\{a:\dim\mathcal E_a\ge n-2\}
 \quad\text{is closed of dimension at most }2.
\]
Fix \(a\in U\setminus Z_0\). Planes through \(a\) are parametrized by
\(\Gr(2,n)\) of dimension \(2n-4\). A line of \(\mathcal E\) missing \(a\)
determines just one such plane containing the line. These planes have
dimension at most \(n-1<2n-4\) since \(n\ge5\).
The lines through \(a\) give at most
\((n-3)+(n-2)=2n-5\) dimensions, since there are \(n-2\) parameters for a
plane containing a given line. Thus a general plane through \(a\) avoids
all the forbidden lines.

Forms with at most \(n-3\) distinct roots make up a closed locus of dimension
at most \(n-3\), by parametrizing their distinct roots and multiplicities.
It misses \(a\), so projection from \(a\) shows that a general plane through
\(a\) misses this locus. Finally pull back general hyperplanes through
\(a\) one at a time along \(q\). Bertini gives smooth complete intersections
away from the finite base locus \(q^{-1}(a)\), and there smoothness follows
from the \'etaleness of \(q\) and independence of the hyperplanes. Hence
good planes through \(a\) form a nonempty open set.

The Grassmannian of directions is rational over \(\Q\). Its rational points
are Zariski dense even after extending scalars, as is seen on an affine
matrix chart. Thus some rational direction works at \(a\). For fixed
direction the set of \(a\) where it works is open, since the projective
closure of a translate varies algebraically. Quasi-compactness of
\(U\setminus Z_0\) gives a finite subcover.
\end{proof}

\noindent
The last lemma avoids a potential loss of a whole power. Merely discarding
a hypersurface of bad translates from a single direction could cost
\(O(H^{n-1})\).

\section{Counting on the quotient}

\begin{prop}\label{tf}
Assume \BL. For \(n\ge5\) and \(G\le S_n\) containing no transposition,
\[
 \#\{f\in\mathcal B_n(H)\cap U : G_f\text{ is conjugate into }G\}
 \ll_n H^{n-3/2}\log(2H).
\]
In particular this bounds all nonzero square discriminants in the box.
\end{prop}
\begin{proof}
We first specify an embedding independent of the plane. On the monic chart
the coordinate ring of \(W_G\) is
\(\Q[r_1,\ldots,r_n]^G\), where the \(r_i\) are affine roots.
Choose a finite set of polynomial generators \(q_j\) with integer
coefficients, including the signed elementary symmetric functions \(a_i\).
This is possible by finite generation for finite groups and clearing fixed
denominators. For a rational point of \(W_G\) above a monic integral
polynomial, all the \(q_j\) are rational algebraic integers and hence
integers. The root bound \(|r_i|\le1+H\) gives
\begin{equation}\label{box}
 |a_i|\le H,\qquad |q_j|\le H^{A}
\end{equation}
for some fixed \(A\) enlarged to absorb constants.

Write \(M=\pi^*\OO(1)\), an ample line bundle. For \(s\) sufficiently large
all the functions just chosen are ratios of sections of the very ample
\(M^s\) to the common section \(a_0^s\). Indeed on \(T\), multiplication
by \((\prod_i v_i)^s\) clears every denominator and gives an invariant
multihomogeneous section which descends to \(W_G\). Use the complete
linear system of \(M^s\) to measure degrees. Projections to pairs of these
functions are then given by projective linear projections on the indicated
chart.

Over the open base of good planes the \(Y_\Pi\) form a flat projective
family in this fixed embedding. For example, the incidence family on \(T\)
is smooth over this base by the relative Jacobian criterion. Taking the
finite quotient preserves flatness, since the invariant rings on affine
charts are direct summands by the averaging operator. Formation of the
fibers also commutes with invariants. Lemmas~\ref{surface} and \ref{uniform}
therefore apply. On each good rational plane all rational lifts are covered
by a bounded number of points and integral geometric curves \(C\) of bounded
degree. Disregard curves whose image misses \(U\).

\smallskip
\noindent\emph{Claim.} Each such curve accounts for
\(O_n(H^{1/2}\log(2H))\) coefficient vectors in the box.

Since \(\pi\) is finite, its image on \(C\) is a curve. We find two functions
\(x,y\) on \(C\) with \(x\) nonconstant, \(|x|\ll_n H\), \(|y|\le H^A\),
both integral at the points being counted, such that the plane image has
equation \(F(x,y)=0\) with \(\deg_y F\ge2\).
There are two cases.
\begin{enumerate}
\item If the coefficient image is not a line, some pair \(a_i,a_j\)
has nonlinear image. Indeed, fix one nonconstant coordinate \(a_i\).
If each other coordinate is affine linear in it, the image is a line.
Let \(P(u,v)\) define the nonlinear plane image, of degree \(d\ge2\).
Its degree is bounded by \(\deg C\) by linear projection. Take
\(x=a_i+c a_j,\ y=a_j\), choosing \(c\in\{0,\ldots,d\}\) so that the
degree-\(d\) part of \(P\) is nonzero at \((-c,1)\).
Then \(P(x-cy,y)\) has \(y\)-degree \(d\).

\item If the image is a line \(\ell\), the generic form on it is squarefree.
The plane is good, so Lemma~\ref{pencil} gives
\([\C(C):\C(\ell)]\ge2\). Take any nonconstant coefficient \(x=a_i\)
on this line. Then \(\C(\ell)=\C(x)\). The functions \(q_j\) generate
\(\C(C)\) as a field because they generate the chart's coordinate ring
before restriction. At least one \(y=q_j\) lies outside \(\C(x)\).
Its minimal equation after clearing denominators and taking primitive
part defines the plane image and has \(y\)-degree at least two. Its total
degree is again at most \(\deg C\).
\end{enumerate}
In both cases the plane equation is geometrically irreducible, and
Lemma~\ref{det} applies with a fixed enlargement of \(H\). Each pair lifts
to at most \(\deg C\) points of \(C\) on the chart, since fixing \(x\) is
a hyperplane section not containing \(C\). This proves the claim, including
for geometric components defined only over an extension. All bounds are
uniform in the good plane. There are only finitely many possible \(G\)
for fixed \(n\).

For each \(V_j\) in Lemma~\ref{directions} choose an integral matrix of
rank \(n-2\) with kernel \(V_j\). Its values on the coefficient box number
\(O_n(H^{n-2})\), and each value fixes a translate. Retain just the good
translates. The exceptional set \(Z_0\) contributes \(O_n(H^2)\) vectors,
by a fixed finite linear projection on its affine part to at most two
coordinates (Noether normalization over \(\Q\), clearing denominators).
By \eqref{lift} and the claim the total is at most
\[
 O_n(H^2)+O_n(H^{n-2}H^{1/2}\log(2H)).
\]
This proves the proposition. For the last assertion take \(G=A_n\)
and use the sign character on the Vandermonde product.
\end{proof}

\section{Imprimitive groups and factorization}

\begin{lem}\label{imp}
For \(n\) composite with smallest prime divisor \(p\), the number of
irreducible imprimitive polynomials in \(\mathcal B_n(H)\) is
\(O_n(H^{p+n/p-1})\). In particular it is \(O_n(H^{n-2})\) for \(n\ge6\).
There are none in prime degree.
\end{lem}
\begin{proof}
For the relation between imprimitive groups and subfields see
Widmer \cite{Wid} and Bhargava \cite{B}. We count the coefficients
over a minimal intermediate field, keeping the height used to generate
that field in the subsequent lattice count.
Let \(f\) have root \(\alpha\). A nontrivial block system gives a proper
intermediate field by the subgroup correspondence between a point
stabilizer and the full group. Choose
\(\Q\subsetneq K\subsetneq\Q(\alpha)\) minimal over \(\Q\), and set
\(d=[K:\Q]\), \(e=[\Q(\alpha):K]\), so \(de=n\).
Write \(g\in\OO_K[X]\) for the monic minimal polynomial of \(\alpha\)
over \(K\). Then \(f=\prod_\sigma \sigma g\) over the \(d\) embeddings.
At least one nonleading coefficient \(v\) of \(g\) is nonrational, since
otherwise \(g\) would contradict irreducibility. Minimality implies
\(K=\Q(v)\). We sum over the \(e\) possible positions of a nonrational \(v\).
This avoids any condition on partial products of the roots.
 
Let \(M(h)\) denote the Mahler measure of a polynomial. For a monic
polynomial it is the product of \(\max(1,|\rho|)\) over roots with
multiplicity. We use
\(\htp(h)\le 2^{\deg h}M(h)\) and
\(M(h)\le\|h\|_2\) for the coefficient sup and Euclidean norms respectively,
by expansion and Jensen's inequality with Parseval. For every coefficient
\(u\) of \(g\) we have
\[
 \prod_{\sigma:K\to\C}\max(1,|\sigma u|,|\sigma v|)
 \le 2^{ed}\prod_\sigma M(\sigma g)=2^n M(f)\le X_0=C_n H .
\]
Put \(R=\prod_\sigma\max(1,|\sigma v|)\).
For \(R\le Y\), the monic degree-\(d\) minimal polynomial of \(v\) has
integer coefficients of size \(O_d(Y)\), so there are \(O_d(Y^d)\)
possibilities for the pair \(K,v\), counting embeddings too.

For each such pair and \(u\), start with the bounds
\(U_w=\max(1,|v|_w)\) at the archimedean places, with ordinary modulus and
weights \(d_w=1,2\) at real and complex places. Enlarge them dyadically
to \(2^{k_w}U_w\), using the least nonnegative \(k_w\) covering \(u\).
Then \(\sum_w d_w k_w\le\log_2(X_0/R)+d\). Each resulting box contains
\(O_d(X_0)\) algebraic integers uniformly in \(K\). Indeed its product of
weighted radii is \(O_d(X_0)\). Subdivide each real coordinate interval
(including each coordinate of a complex square) into
\(\lceil C_d X_0^{1/d}\rceil\) equal parts for sufficiently large \(C_d\).
The absolute norm of a nonzero difference in the same cell would be less
than one. Thus each remaining coefficient has
\(O_d(X_0(1+\log(X_0/R))^d)\) choices.
 
Grouping by \(X_0 2^{-j-1}<R\le X_0 2^{-j}\) gives the bound
\[
 \ll_n X_0^{d+e-1}\sum_{j\ge0}2^{-jd}(1+j)^{d(e-1)}
 \ll_n H^{d+e-1}.
\]
The pair \(K,g\) determines \(f\). Since \(p\le d\le n/p\), convexity gives
\(d+n/d-1\le p+n/p-1\le n/2+1\). This proves the result.
\end{proof}

\begin{lem}\label{red}
For \(n\ge3\),
\[
 H^{n-2}\ll_n R_n(H)\ll_n H^{n-2}\log^2(2H).
\]
The lower bound holds already on the separable locus.
\end{lem}
\begin{proof}
Gauss's lemma permits monic integral factors. If \(f=gh\) has factors
of degrees \(d,n-d\) both at least two, their heights have product
\(O_n(H)\) by multiplicativity of Mahler measure and the preceding
inequalities. For \(\htp(g)\asymp T\), dyadic \(1\le T\ll_n H\), there
are \(O_n(T^d(H/T)^{n-d})\) choices. Summing gives
\(O_n(H^{n-2}\log(2H))\).

Otherwise a reducible \(f\) has an integer root \(r\) and
\(f=(X-r)g\) with \(\htp(g)\le C_n H/\max(1,|r|)=T_r\).
If \(g\) is separable with full group \(S_{n-1}\), it is irreducible of
degree at least two and \(G_f\) is a point stabilizer. For \(n\ge4\),
Bhargava \cite[Theorem 1]{B} therefore bounds the remaining count for
this \(r\) by \(O_n(T_r^{n-2})\), for \(T_r\ge1\).
If one states the input only for separable polynomials, the repeated
ones are also \(O_n(T_r^{n-2})\) by the nonzero discriminant equation.
Summing over \(|r|\ll_n H\) gives \(O_n(H^{n-2})\). For \(n=3\) the bad
quadratic splits, including the repeated case. Its two integer roots
have product of their \(\max(1,|\cdot|)\) bounded by \(O(T_r)\).
There are \(O(T_r\log(2T_r))\) choices, giving \(O(H\log^2(2H))\) in total.

For the lower bound take \(X(X-1)h(X)\), with \(h\) monic of degree \(n-2\)
and height at most \(H/3\). Avoid the zero sets of the discriminant of \(h\)
and \(h(0)h(1)\). The remaining \(\gg_n H^{n-2}\) choices fix two roots
and yield distinct separable polynomials in the desired box.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{main}]
A primitive subgroup containing a transposition is \(S_n\). Indeed,
the graph formed by the transpositions in the group has components
forming an invariant partition. With an edge present, primitivity forces
connectedness, and edge transpositions of a connected graph generate \(S_n\).
Irreducibility gives transitivity in characteristic zero. Thus, for \(n\ge5\),
sum Proposition~\ref{tf} over the finitely many primitive proper groups
and use Lemma~\ref{imp} for the remaining irreducibles. Add
Lemma~\ref{red}. This gives the asserted \(H^{n-3/2}\log(2H)\) bound.
\end{proof}

\subsection*{How the square sieve gives a saving}\label{roadmap}
Return to Theorem~\ref{six} and write \(B\) for the height. The group
bound in Section~1.1 and Lemma~\ref{red} leave the count \(N_n(B)\)
of nonzero square discriminants. There are \(O_n(B^{n-6})\) choices of
the coefficients of \(X^6,\dots,X^{n-1}\), so the target on a typical
slice is \(O_n(B^{5-\delta})\). Section~\ref{endSieve} treats the
exceptional slices separately.

It helps to see where the strict inequality in the exponent must enter.
For the full product of primes in the square sieve, write \(N=DQ\).
The initial choice of scales, before the small perturbation in
\eqref{lengths}, is
\[
 D\asymp B^{2/3},\qquad Q\asymp B^{4/3},\qquad
 H=B/D\asymp B^{1/3},\qquad L=Q/B\asymp B^{1/3}.
\]
Here \(H\) and \(L\) are the lengths of the shift and frequency sums.
The square of the normalized character average must save more than
\(B^{-2}\). At these scales the diagonal, the contribution from bounded
local factors estimated in absolute value, and the zero frequency
in \eqref{completion} all have the same order of magnitude in the
initial bounds,
\[
 H^{-6}\asymp Q^{-3}L^6\asymp Q^{-3/2}\asymp B^{-2}.
\]
Increasing \(H\) and \(Q\) improves the first and last estimates but
increases \(Q^{-3}L^6=Q^3/B^6\). To compensate, Section~\ref{sieve}
uses cancellation in the joint sum over shifts and frequencies.

There is a second equality of exponents. On an exceptional set of
codimension \(c=2\) or \(4\), the local bounds permit a factor \(p^{c/4}\).
If this happens at every prime of \(Q\), the resulting \(Q^{c/4}\)
exactly cancels the factor \(B^{-c/3}\) from imposing \(c\) independent
equations on the box at the initial scales. Lemma~\ref{bigp} breaks
this equality by using one prime larger than the box. The two gains
together allow the perturbation, as quantified in \eqref{fullbound}.
\clearpage
\section{Six free coefficients and two finite-field estimates}\label{local}
\begin{thm}[Six-coefficient sieve]\label{six}
For every fixed \(n\ge6\),
\(E_n^\all(H)\ll_n H^{n-1-1/2{,}000{,}000}\).
\end{thm}
The proof counts square discriminants on six-dimensional slices.
It is independent of the surface argument. We use \(B\) for the height \(H\) of Section~1
and reserve \(H\) below for a shift length. Write
\[
 F=X^n+\sum_{j=6}^{n-1}d_jX^j,\qquad
 V=k[X]_{\le5}\simeq k^6,\qquad f=F+x,\quad x\in V .
\]
We order coordinates by ascending powers of \(X\).
Over \(\FF_p\) with \(p\) sufficiently large in terms of \(n\), let
\(\chi_p(0)=0\) for the quadratic character and \(e_p(t)=\exp(2\pi it/p)\).
For \(a\in V,\ m\in V^\vee\), put
\begin{equation}\label{localK}
 \begin{split}
 \psi_p(x)&=\chi_p(\disc(F+x)),\\
 C_p(a,m)&=\EE_{x\in V}\psi_p(x)\psi_p(x+a)e_p(m(x)),\qquad
 K_p(a,m)=p^3 C_p(a,m).
 \end{split}
\end{equation}
Here \(\EE\) is a normalized average. All complexity bounds below
are uniform in \(p,F\) for fixed
\(n\) and fixed number of translates.

\begin{prop}[Local cancellation]\label{locbound}
For every \(F\) and \(a\ne0\),
\[
 |\EE_x\psi_p(x)|+|C_p(a,0)|\ll_n p^{-3/2}.
\]
There is a closed set \(T\subset V\times V^\vee\) of bounded degree and
dimension at most eight such that, for \(a,m\ne0\),
\[
 |C_p(a,m)|\ll_n p^{-2}\quad\text{everywhere},\qquad
 |C_p(a,m)|\ll_n p^{-5/2}\quad\text{off }T.
\]
\end{prop}

\begin{prop}[The shift and frequency together]\label{joint}
There is a nonzero \(\Delta_*\in\Z[\boldsymbol d]\), equal to \(1\)
for \(n=6\), such that if \(\Delta_*(\boldsymbol d)\ne0\bmod p\)
there are closed sets \(Z_1\supset Z_2\) of bounded degree and codimension
at least one and two respectively in the joint twelve-dimensional space.
We have \(|K_p|\ll_n1\) outside \(Z_2\). Put \(G_p=K_p\ind_{Z_1^c}\).
For fixed \(k\ge1\) write \(v_I=\sum_{i\in I}v_i\), \(v_i\in\FF_p^{12}\),
and let \(\mathfrak c\) denote complex conjugation. Outside a hypersurface
of bounded degree in the tuple of shifts, uniformly for all linear forms
\(\lambda\),
\begin{equation}\label{cube}
 \left|\EE_{u\in\FF_p^{12}} e_p(\lambda(u))
 \prod_{I\subseteq\{1,\ldots,k\}}\mathfrak c^{|I|}G_p(u+v_I)\right|
 \ll_{n,k}p^{-1/2}.
\end{equation}
The excluded hypersurface is independent of \(\lambda\).
\end{prop}

Sections~\ref{marks}--\ref{deletion} prove the local estimates and
Section~\ref{fourier} proves the joint transform estimate. The sieve
starts in Section~\ref{sieve}. With nonzero arguments the possible losses
in \(K_p\) are \(p^{1/2}\) in codimension two and \(p\) in codimension
four. When all primes incur the same loss, dimension counting alone is
borderline. Section~\ref{exceptional} uses one prime just larger than the
summation box to obtain a strict saving.

\section{Marked roots and the zero frequency}\label{marks}
Use one shift \(b_0=0\), or two shifts \(b_0=0,b_1=a\ne0\). Let
\(j:U\hookrightarrow V\) now denote the open set where all \(F+x+b_i\)
are squarefree. A mark at \(y\) prescribes the two values
\[
 (x(y),x'(y))=\bigl(-(F+b_i)(y),-(F+b_i)'(y)\bigr).
\]
If the prescriptions agree, count the position once. Let \(q_r:Y_r\to V\)
record an unordered set of \(r\) distinct marked positions, with \(Y_0=V\).
Use the reduced union of the prescription graphs over the affine
line, take \(r\) factors, discard equal positions, impose their conditions
on \(x\), and divide by the free ordering action. The maps are separated
and quasi-finite. The map \(q_1\) is finite by monicity. On \(U\) the square
root of the product of the discriminants defines a sign system \(\cS\)
and a class \(\eta\in H^1(U,\FF_2)\).

\begin{lem}\label{dimmark}
For \(1\le r\le6\), \(\dim Y_r\le6-r\). For \(r\le3\) the projection to the
prescribed configurations is an affine bundle of rank \(6-2r\).
On each component of dimension \(6-r\) for \(r\le4\), the general point
has just the marked double roots, each ordinary, with no coincident jets.
\end{lem}
\begin{proof}
Use ordered points and fixed labels over \(\C\). On a reduced component
the projection to \(x\) has generically injective differential by generic
separability and quasi-finiteness. Differentiating the value equations
gives \(\dot x(y_i)=0\), since the first derivatives vanish. These
conditions are independent. A triple root or a fixed position gives the
additional equation \(\dot x'(y_i)=0\) by the derivative equation, an
independent condition when \(r\le4\). Coincidence positions belong to
the finite multiple-root set of \(a\). An extra mark imposes the next
dimension bound, including \(r+1=5\). The affine bundle assertion is
Hermite interpolation modulo \(\prod_i(X-y_i)^2\), also on the base with
identical prescriptions identified. The dimension statements hold
uniformly in large characteristic. Indeed the argument bounds the
dimensions of the full incidence loci and of the closed or locally
closed loci with a prescribed extra degeneracy. For an additional
mark use the image from \(r+1\) positions. In each fixed family
over \(\Z\), constructibility of fiber dimensions and Chevalley's
theorem \cite{EGA} make the failure set constructible in the parameters.
Its image in \(\operatorname{Spec}\Z\) misses the generic point, hence
is finite. This is the uniformity in the coefficients used below.
\end{proof}

\subsection{A finite inclusion--exclusion complex}
For the coefficient rings \(\Lambda\) used below set \(A=(q_1)_*\Lambda\).
On \(V\) consider the complex starting in degree zero
\begin{equation}\label{incidence}
 \cD=\bigl[\Lambda\longrightarrow A\longrightarrow
 \textstyle\bigwedge^2 A\longrightarrow\cdots\bigr],
 \qquad d(s)=\mathbf1\wedge s.
\end{equation}
It represents \(j_!\Lambda\). On a nonempty fiber the all-ones vector is
unimodular and contraction with a coordinate contracts the complex.
The empty fiber leaves just degree zero. Thus the natural inclusion is
a quasi-isomorphism. The term of degree \(r\) is \((q_r)_!\) of the
ordering sign system. On the ordered fiber power extend by zero from
distinct tuples, then send an ordered basis tuple to its wedge. The
ambient direct image is \(A^{\otimes r}\) by proper base change. Taking
signed coinvariants on the free ordering cover gives the asserted
stalkwise isomorphism without division by \(r!\). Higher direct images
with compact supports vanish by quasi-finiteness. For the general
inclusion--exclusion construction see Das and Howe \cite{DH}.

Write \(\cD_{\ge r}\) for the tail and \(\gr_r\) for its quotient by the
next tail. In characteristic two the ordering signs disappear. For a
coefficient field \(k\) of characteristic two and a lisse twist \(L\) on
\(V\), with pullbacks implicit,
\begin{equation}\label{graded}
 \gr_r=(q_r)_!k[-r],\qquad
 H_c^i(V,\gr_r\otimes L)=H_c^{i-r}(Y_r,L).
\end{equation}
By stalk exactness the tail starting at \(r\ge1\) is a single sheaf in
degree \(r\) supported where there are at least \(r\) marks or on its
closure. In particular \(\cD_{\ge6}\) contributes only in degree six,
by Lemma~\ref{dimmark}. This handles the possibility of more than six
marks when \(n>6\).

\subsection{Topological comparison}
Over \(\C\) include \(V\) into
\(V'=H^0(\PP^1,\OO(5)^{\oplus2})\) by \(x\mapsto(x,x')\). Forbid the
same pairs of values at the finite positions. There is no condition at
infinity, because the first coordinate of each forbidden graph has a
pole there in the bundle chart. The forbidden set \(T_0\) is a closed
algebraic subset of complex codimension two in the total space of
\(E_0=\OO(5)^{\oplus2}\). In section space its incidence image is a
hypersurface. Write \(U'\) for the avoiding open of \(V'\).

\smallskip
\noindent\emph{Comparison of the finite-dimensional complements.}
Define \(q'_r:Y'_r\to V'\) by the same distinct positions and prescriptions
as \(q_r\), now evaluating the two sections separately. The first value
equation is monic of degree \(n\) in the position, so \(q'_1\) is finite.
With \(k_0=\FF_2\), \(A'=(q'_1)_*k_0\), use
\[
 \cD'=[k_0\longrightarrow A'\longrightarrow\wedge^2 A'
                  \longrightarrow\cdots],\qquad d=\mathbf1\wedge- .
\]
The stalk argument for \eqref{incidence} gives
\(\cD'\simeq j'_!k_0\), \(j':U'\hookrightarrow V'\), and
\(\gr'_r=(q'_r)_!k_0[-r]\). This uses each prescribed position just
once even at an intersection of the graphs.
For \(r=4\), the base of positions and prescriptions has dimension
at most four. Interpolation in the two summands imposes eight independent
conditions. Thus \(\dim Y'_4\le12-4\), and Lemma~\ref{dimmark} gives
\(\dim Y_4\le6-4\). In either ambient dimension \(e\), the tail
starting at four is a sheaf in degree four supported on a set of dimension
at most \(e-4\). Consequently its compact cohomology vanishes above
\(4+2(e-4)=2e-4\).

For \(i:V\hookrightarrow V'\) the incidence squares are Cartesian,
and base change identifies \(i^*\cD'\) with \(\cD\), including
differentials and tails. The Thom class of the complex normal
six-space gives the following morphism for every filtration index \(s\)
in the derived category \cite{Iv}, given by
\[
 i_*\cD_{\ge s}\simeq (i_*k_0)\otimes^L\cD'_{\ge s}
 \xrightarrow{\operatorname{Th}_i\otimes1}\cD'_{\ge s}[12].
\]
Using one representative for the Thom morphism and tensoring the
whole filtered object gives compatible maps on the tails and their
quotients. Over the common configuration space for \(r\le3\),
\(Y_r\subset Y'_r\) is a pair of affine bundles of ranks
\(6-2r,12-2r\). Indeed, Hermite interpolation makes evaluation on \(V\)
onto, so the map from the kernel of evaluation on \(V'\) to \(V'/V\)
is onto, with kernel the smaller evaluation kernel. Locally choose
a section of the smaller affine bundle and split this surjection of
vector bundles. These choices work on the base of prescribed values
itself, including where two graphs meet, since interpolation only uses
inverses of differences of distinct positions. The graded morphism,
by the projection formula for \(q'_r\), is thus the compact direct
image of the Thom map for the zero section of the last six coordinates.
Fiber integration takes its class to one. This gives isomorphisms in
all compact degrees, with shift twelve, on each of the first four
graded terms, hence on the quotient by the fourth tail by the exact
triangles. In degrees \(2e-j\), \(0\le j\le3\), the tail and its next
cohomology group vanish, so projection to this quotient is an isomorphism.
On the full complex the Thom map restricts to the inclusion of the
avoiding opens. Poincar\'e duality identifies the resulting isomorphism
with \(H_j(U,k_0)\to H_j(U',k_0)\).

\smallskip
\noindent\emph{Passage to continuous sections.}
Let \(\mathcal Y\) be the space of continuous avoiding sections.
For a holomorphic bundle on a smooth complex projective variety of
dimension \(d\), Aumonier \cite[Definitions 2.8, 2.10 and Theorem 2.13]{Aum}
requires \(((N+1)(r+1)-1)\)-jet ampleness and a closed real semialgebraic
forbidden subset of the \(r\)-jet bundle of excess
\(e_T=\operatorname{codim}_{\mathbb R}T-2d\ge2\).
The jet map from nonsingular holomorphic sections to continuous
avoiding jets induces integral homology isomorphisms in degrees
\(<N(e_T-1)+e_T-2\). Take \(d=1,r=0,N=5\).
Each graph has real dimension two, as does their union even when
they meet. Thus \(e_T=4-2=2\). In algebraic charts the graphs are
semialgebraic. For every divisor of length six, twisting \(E_0\)
down by it gives \(\OO(-1)^{\oplus2}\) with zero first cohomology.
The restriction exact sequence gives the required simultaneous jets
with every multiplicity pattern. The map is therefore \(U'\to\mathcal Y\)
and the upper endpoint is \(5(2-1)+2-2=5\), excluded.
The two homology comparisons, reduction of integral homology by
universal coefficients, and duality over \(\FF_2\) give an isomorphism
\(H^1(\mathcal Y,\FF_2)\to H^1(U,\FF_2)\). Thus \(\eta\) extends uniquely.
Restrict sections to the complement of the interior of a small closed disk
away from coincidence positions. Over the disk trivialize the bundle and
translate the first forbidden point to zero. If there is a second
point, its difference from the first is nowhere zero and extends to
a continuous frame since the disk is contractible. Thus the allowed
fiber is a fixed \(X=\C^2\) minus one or two points. Restriction
is a pullback of \(\operatorname{Map}(D^2,X)\to
\operatorname{Map}(S^1,X)\), a fibration by the homotopy extension
property. The space \(X\) is homotopy equivalent to a wedge of one
or two 3-spheres. Every boundary loop fills and each fiber is
homotopy equivalent to \(\Omega^2 X\), connected since \(\pi_2 X=0\).
The comparison in degree
zero shows the total space is path connected, since \(U\) is a nonempty
Zariski open in affine space. The base is connected as well.

Choose the disk around a general ordinary mark with no other mark,
which exists by the lemma and interpolation. A transverse meridian in
\(U\) has nontrivial sign since the corresponding discriminant has a
simple zero. More explicitly take a transverse holomorphic family
\(x_t\) through that polynomial at \(t=0\), restricting to a sufficiently
small parameter circle about zero. Write \(s_t=(x_t,x'_t)\).
Choose a continuous cutoff \(\chi\) supported inside the position disk
and equal to one near the mark. The homotopy of loops of sections
\[
 s_0+(1-u+u\chi)(s_t-s_0),\qquad 0\le u\le1,
\]
leaves the meridian unchanged near the mark. On the compact complement
of this neighborhood \(s_0\) avoids the closed forbidden set, so all
sufficiently small uniform perturbations there also avoid it.
The final loop is fixed outside the disk. It therefore belongs to a
single fiber and still has sign \(-1\) by homotopy invariance.
Path lifting transports the restricted character to every fiber since
the base is path connected.
Use the fiber over a constant boundary loop, obtained by transport
along a null homotopy of a given loop. It has the homotopy type of
a connected double loop space, for which we take a Moore loop model with strict unit. Left multiplication by a loop of
elements based at the unit supplies a homotopy from the identity to
itself. For the chosen loop of nontrivial sign the induced transport
on the rank-one local system is multiplication by \(-1\). Indeed this
holds at the unit and hence everywhere by connectedness. Homotopy
invariance with transport thus identifies the identity with its
negative on rational twisted homology. This homology is zero.
The homology Serre spectral sequence with local coefficients now
gives \(H_i(\mathcal Y,\Q_\eta)=0\) for every \(i\).

For the map \(U\to\mathcal Y\) use a mapping cylinder to form relative
groups. Its relative homology with \(\FF_2\) coefficients vanishes
through degree three by the comparisons above. Write \(\Z_\eta\)
for the integral sign system. The sequences
\[
 0\longrightarrow\Z_\eta/2^{r-1}\xrightarrow{\,2\,}
 \Z_\eta/2^r\longrightarrow\FF_2\longrightarrow0\qquad(r\ge2)
\]
give the same relative vanishing for \(\Z_\eta/2^r\) by induction.
Thus the absolute maps are injective below degree three for every
\(r\). If an integral class in that range dies rationally on
\(\mathcal Y\), some nonzero multiple dies there integrally and hence
modulo every \(2^r\). By injectivity and the coefficient sequence on
\(U\), that multiple belongs to \(2^r H_i(U,\Z_\eta)\) for every \(r\).
Since \(U\) has finite CW type, the free part must vanish. Tensoring
with \(\Q\) proves injectivity for rational signs. Duality of the
sign character with itself gives \(H^i(U,\Q_\eta)=0\) for \(i<3\).

\subsection{Families and change of characteristic}\label{families}
For clarity, fix \(n\), invert \(2n!\) and take the prefix space
\(\A^{n-6}\) over this ring. Adjoin the six coordinates of \(a\)
for two labels, deleting \(a=0\) when required. Over this base the
incidences, the avoiding opens, the double cover extracting the
square root of the discriminant product and the two finite ordered-root
maps of Section~\ref{fourier} all have fixed finite presentations.
Use the sign summand over \(\Q_2\) of the finite direct image, extended
by zero on the complement of the avoiding open. For the universal
hyperplanes adjoin \(m\in V^\vee,t\in\A^1\), impose \(m(x)=t\)
and take compact direct image along \(x\), using the product-sign
summand of the two root maps. These projectors commute with base
change since we use characteristic-zero coefficients.

We use comparison on the complex fibers, constructibility and base
change for compact direct images \cite{SGA4,SGA45}. More explicitly
one may compactify the projection, extend by zero and use proper
base change. Generic base change for constructible complexes, applied
on the strata and then by induction on their complements, permits
simultaneous stratification of the fixed diagrams after inverting a
further integer. Stalk ranks and Euler characteristics are constant
on a finite constructible partition. Any constructible failure locus
empty over the geometric generic characteristic has image contained
in finitely many primes. For instance the preceding sign vanishing,
by comparison and duality, gives compact cohomology zero above
degree nine on every complex fiber. It therefore holds for every
allowed \((\boldsymbol d,a)\) once \(p>p_0(n)\).
With one and two labels respectively, the trace
formula and Deligne's weight bound \cite{Weil} now give the first
inequality of Proposition~\ref{locbound}, since \(9/2-6=-3/2\).

In contrast, the additive systems in Sections~\ref{twistsec}--\ref{fourier}
are formed separately over each \(\FF_p\). Only the untwisted algebraic
families, including the maps to the phase line, are spread out.
Uniform Betti bounds for the twisted complexes follow from
\cite[\S\S6--7]{QST} by pullback of the rank-one Artin--Schreier
system of conductor bounded independently of \(p\), tensor product
and compact pushforward in these fixed presentations. The extra
condition \(\Delta_*(\boldsymbol d)\ne0\bmod p\) is used for
Proposition~\ref{joint} alone. It ensures a nonempty open of
hyperplanes with varying Euler characteristic for each such prefix.

\section{The additive twist and three marked positions}\label{twistsec}
Use both shifts, with \(a,m\ne0\). Work geometrically in characteristic
\(p\). Take a finite unramified extension of \(\Q_2\) containing the
\(p\)-th roots of unity, with integer ring \(\OO\), fraction field \(E\)
and residue field \(k\). Write \(\cL\) for the Artin--Schreier lattice
of \(m(x)\), and \(L\) for its reduction. Its additive character still
has order \(p\). The vanishing needed for the two bounds is
\begin{equation}\label{rationalvan}
 H_c^i(U,(\cS\otimes\cL)\otimes E)=0
 \quad\begin{cases} i>8 &\text{for all }a,m\ne0,\\
 i>7 &\text{off a closed set of dimension at most eight.}\end{cases}
\end{equation}
Indeed the weights are at most \(i\) and the Betti numbers uniformly
bounded by quantitative sheaf theory \cite[\S\S6--7]{QST}. Division by
\(p^6\) gives the desired exponents.

On \(H_c^*(U,L)\) the first Bockstein for the signed lattice satisfies
\begin{equation}\label{bock}
 \beta=\beta_0+\eta\smile - ,
\end{equation}
where \(\beta_0\) uses \(\cL\) alone. To specify the morphisms, use
the derived category of sheaves of \(\OO\)-modules, viewing residue
sheaves by restriction of scalars. For a flat lattice complex \(P\)
let \(\partial_P:P/2\to(P/2)[1]\) be the boundary of
\(0\to P/2\xrightarrow{2}P/4\to P/2\to0\).
For \(\beta_0\) take \(P=\cD_\OO\otimes\cL\), filtered by tails.
Each term has free stalks, and on the \(r\)-th term
one uses the integral ordering character, including in \(P/4\).
Reduction modulo two identifies this term with \((q_r)_!L\).
The sequences are exact on all tails and successive quotients.
Thus \(\partial_P\) gives a filtration-preserving boundary, commuting
with the maps of tails after \(R\Gamma_c\).
For \(\beta\) take \(P=j_!(\cS\otimes\cL)\), whose reduction is
identified with \(\cD_k\otimes L\) by \eqref{incidence}.
No filtration-preserving sign lift on \(V\) is assumed.
On \(U\) both lifts modulo four
are extensions of \(L\) by \(L\), using multiplication by two to
identify the kernel with \(L\). In their Baer difference take pairs
of lifts of the same residue and quotient by simultaneous addition
of a kernel element. Locally this difference splits by taking the
same lift in both factors after trivializing the sign. Changing the
sign trivialization by \((-1)^e\) changes the splitting by the map
\(e\cdot\mathrm{id}_L\), since \((-1)^e=1+2e\bmod 4\).
These maps form the cocycle of \(\eta\) acting on \(L\). The difference
extension is killed by two, since doubling the pair gives a diagonal
kernel element. It is the pushout of the character extension tensored
with \(L\). Its boundary is cup product by \(\eta\). The exact
functor \(j_!\) and additivity of the boundary on extensions give
\eqref{bock} after compact cohomology. Thus the difference is induced
by the \(k\)-linear morphism \(\gamma\otimes1_L\) of Section~\ref{deletion}.
The individual boundaries need only be \(\OO\)-derived morphisms.
For the two filtration steps used below, \(\gamma\) lowers the
filtration by at most one in the sense of Lemma~\ref{del}.
Vanishing of the cohomology of \(\beta\) in a degree implies vanishing
after inverting two there. Indeed a bounded finite free representative
of the perfect compact-support complex over \(\OO\) splits into one-term
summands and two-term maps \(2^e\) up to units. Unit maps are acyclic,
the Bockstein is an isomorphism for \(e=1\) and zero for \(e>1\), and
one-term summands always survive. We use naturality of \(\beta_0\) on
the lifted tails of \eqref{incidence} with their ordering signs. The cup
product needs a different argument, given in Section~\ref{deletion}.

\subsection{One and two marks}
Write \(\HH^i(M)=H_c^i(V,M\otimes L)\). The term \(r=0\) is acyclic.
Regard \(V\) as binary quintics, and let \(\mathcal J\subset V^\vee\)
be the cone of functionals supported on a first jet. At a finite \(z\)
these are \(m(g)=\mu g(z)+\lambda g'(z)\). At infinity they involve
the two highest coefficients. This cone is closed of dimension at most
three by the projective parameter and the two-dimensional fibers. A
nonzero jet has unique support by interpolation. The evaluation cone
has dimension two.

Integrate first on the affine fibers in Lemma~\ref{dimmark}. A nonconstant
linear phase is acyclic for compact supports, by the additive covering
and character decomposition. Constant phase gives just the top group.
Thus the one-mark term vanishes unless \(m\) is a finite jet at \(z\),
when its only group is
\begin{equation}\label{markone}
 H_c^8(Y_1,L)=\bigoplus_i L_i .
\end{equation}
Here \(i\) runs over distinct prescriptions at \(z\) and \(L_i\) is the
one-dimensional coefficient space at that prescription. Restrict to the
fixed-position fibers and apply trace, suppressing geometric Tate twists.
At a common jet the one copy maps diagonally to the separated labels.

For two marks let \(P\) be the monic quadratic on their positions. The
free variations are \(P^2\langle1,X\rangle\), so only
\begin{equation}\label{twoeq}
 m(P^2)=m(XP^2)=0
\end{equation}
can contribute. For a finite jet these equations say \(P(z)=0\), by
subtracting \(z\) times the first from the second and then using the
first. For a nonzero jet at infinity there is no solution.

For \(m\notin\mathcal J\) the set of solutions is finite. On the plane of
binary quadratics the conics \(m(ZP^2),m(XP^2)\) cannot be dependent.
Polarization would make \(m\) annihilate all multiples of a fixed linear
form, giving an evaluation. Any common curve is therefore a line, say
the pencil \(\langle A,B\rangle\). For coprime \(A,B\), the six products
of \(A^2,AB,B^2\) with \(X,Z\) are independent, by reducing a relation
modulo \(A\) and \(B\). If there is a common linear factor \(D\), the
pencil consists of all linear multiples of \(D\). Then \(m\) annihilates
\(D^2\) times every cubic, again impossible.

Consequently \(H_c^j(Y_2,L)=0\) for \(j>6\) and also for \(j=6\) except
at a finite jet. There we obtain
\begin{equation}\label{marktwo}
 H_c^6(Y_2,L)=\bigoplus_{i,k'}L_i,\qquad k'=0,1.
\end{equation}
To see this, projection to the position base has zero compact direct
image off configurations containing \(z\), by affine integration.
Restriction to this closed locus is consequently an isomorphism.
The prescribed jet at \(z\) makes the phase constant there. With it
fixed, the free position differs from \(z\), its two labels giving
two irreducible curves of prescriptions meeting only at finitely many
positions. The affine two-space fibers give one top class for each
component. The intersections have dimension at most two and affect
neither degree five nor degree six.

Suppose now that the prescriptions never coincide. Complete an equal-label
piece by using all monic quadratics \(P\) and imposing
\(P^2\mid F+x+b_i\), even on the diagonal. This is a smooth affine
two-space bundle over the quadratic plane. The projection to \(V\)
is finite since the two roots and hence the coefficients of \(P\)
are integral. The unlike-label piece is already finite, since the
closed product of the two labeled incidences admits no common position.
For an equal-label piece let \(D\) be the added diagonal and \(Y^\circ\)
the original piece. At a finite jet the compact direct image over
\(D\) is supported over \(P=(X-z)^2\) by \eqref{twoeq}, giving
only degree four. The sequence
\[
 H_c^5(D,L)\longrightarrow H_c^6(Y^\circ,L)
 \longrightarrow H_c^6(\overline Y^\circ,L)\longrightarrow H_c^6(D,L)
\]
therefore identifies the middle groups. At other frequencies the
original degree-six group is zero. This proves the needed injectivity
into the completed target.

\subsection{A vanishing criterion on a threefold}
\begin{lem}\label{threefold}
Let \(M\) be a smooth irreducible threefold in a fixed bounded algebraic
family and let \(\phi:M\to\A^1\) be nonconstant of bounded complexity.
For the reduced additive system \(L_\phi\), \(H_c^6(M,L_\phi)=0\).
If the generic fiber is geometrically irreducible and generically smooth
and every geometric level has a smooth point of the map, then
\(H_c^5(M,L_\phi)=0\). The conclusions hold for all sufficiently large
\(p\) in the families here, namely the three-position interpolation
spaces in Sections~9.3--9.4 over \((\boldsymbol d,a,m)\), with optional
deleted positions as additional parameters, as in Section~\ref{families}.
\end{lem}
\begin{proof}
The character is geometrically nontrivial. Otherwise
\(\phi=g^p-g\) in the geometric function field. Cut the graph by a general
curve section on which \(\phi\) is nonconstant. The normalized projective
curve has a pole of \(\phi\) of order bounded by the graph degree, hence
less than \(p\), whereas poles of \(g^p-g\) have order divisible by \(p\).
This argument applies in all positive dimensions. Duality kills the top
group.

For \(H_c^5\) discard the nonsmooth locus of the map. Its dimension
is at most two, so the open surjects on degree five. Write \(\rho\)
for the remaining smooth map. Only \((1,4),(2,3)\) can contribute in
compact-support Leray. The relative trace \(R^4\rho_! k\to k(-2)\)
is onto on stalks by the smooth-point hypothesis, and is generically
an isomorphism. Its kernel has finite support. Tensoring with the
additive system on the line and using acyclicity kills \((1,4)\).
On a dense open \(R^3\rho_!\FF_2\) is lisse of uniformly bounded rank
\(N\) by constructibility for the fixed family over \(\Z[1/2]\).
Its geometric monodromy has order dividing \(|\mathrm{GL}_N(\FF_2)|\)
after enlarging \(N\) and embedding by a trivial complementary block, so it has no quotient of character order \(p\)
for large \(p\), even after extending scalars. Duality kills \((2,3)\),
since a finite complement contributes nothing to the top group.
\end{proof}

For three marks the interpolant \(x\) is unique. Remove a bounded finite
set \(D\) of positions including all coincident prescriptions and, when
needed, one additional position. The label patterns give smooth irreducible
threefolds on the remaining configurations. We check the lemma for
\(\phi=m(x)\). The top vanishing needs only \(m\ne0\). For the next
vanishing we exclude evaluations and jets at infinity.

\subsection{Three equal labels}
Write \(P=X^3+uX^2+vX+w\), \(F_i=F+b_i\), \(d=n-6\), and
\(m_j=m(X^j)\). Let \(T_0\) be the polynomial quotient of \(F_i\)
by \(P^2\), so \(F_i+x=P^2T_0\). On the squarefree cubics avoiding
\(D\), the degree \(d+2\) part in \(u,v,w\) of the phase is
\begin{equation}\label{leading}
 (-1)^d(d+1)u^d Q_m,\qquad Q_m=m\big((uX^2+vX+w)^2\big).
\end{equation}
Indeed the expansion of \((1+ut+vt^2+wt^3)^{-2}\) through \(t^d\)
gives coefficient of \(X^{d-j}\) in \(T_0\) of degree at most \(j\)
and leading part \((-1)^j(j+1)u^j\). Only the constant coefficient of
\(T_0\) times the quadratic part of \(P^2\) can attain degree \(d+2\).
For \(m=\lc_5\), extraction of the \(X^5\) coefficient, the first
omitted term gives leading part \(-(-1)^{d+1}(d+2)u^{d+1}\).
Since \(Q_m=0\) forces \(m_0=\cdots=m_4=0\), every nonzero \(m\)
gives a nonconstant phase.

Now exclude the evaluations and jets at infinity. We verify that \(\phi\)
admits no polynomial composition with outer degree at least two and
that each \(\phi-c\) has a simple component meeting the required open.
If \(Q_m\) has rank at least two, \(u^d Q_m\) has a factor other than
\(u\) of multiplicity one. This excludes a proper power as leading form.
Such a factor can be chosen away from the leading forms of the excluded
divisors. The leading cubic discriminant is \(u^2(v^2-4uw)\).
In \(Q_m\) the \(uw\) coefficient is twice the \(v^2\) coefficient, so
\(Q_m\) cannot be proportional to \(v^2-4uw\). Put \(L_s=s^2u+sv+w\),
the leading form of \(P(s)\). The same relation for \(L_sL_t\)
forces \(s=t\), and fails for \(uL_s\). This proves the choice.
Comparing the leading forms of the factors of \(\phi-c\) now gives a
simple component away from the excluded divisors.

In rank one the Hankel matrix \((m_{i+j})_{0\le i,j\le2}\) forces
\(m=\mu\ev_s+\nu\lc_5\) with \(\mu\nu\ne0\) under the exclusions.
Indeed if \(m_0\ne0\) the moments through \(m_4\) are geometric, and
otherwise \(m_0,\ldots,m_3\) vanish. The leading form is proportional to
\(u^d L_s^2\). The part of degree \(d+1\) reduces modulo \(L_s\) to
a nonzero multiple of \(u^{d+1}\), since
\(x(s)=P(s)^2T_0(s)-F_i(s)\) has degree at most \(d\) on \(L_s=0\)
and the \(\lc_5\) term has the leading part just computed.
In a composition of outer degree \(e\ge2\) one has \(e\mid2\) and
\(e\mid d\). Thus \(e=2\), and the next homogeneous part would be
divisible by \(L_s\), also for \(d=0\). This is impossible. Likewise, if
every factor carrying \(L_s\) in its leading form were repeated, that
next part would be divisible by \(L_s\). A simple such factor exists.
It cannot be the discriminant. On \(P(s)=0\) the evaluation term is
constant and the \(\lc_5\) term still has degree \(d+1\) in \(u,v\).
Thus this plane cannot be the simple component either. In both ranks
a general point of the simple component is a smooth point of the map.

To justify geometric irreducibility of the generic fiber, work over the
algebraically closed geometric base \(K\). The relative algebraic closure
of \(K(\phi)\) in \(K(u,v,w)\) is a rational function field in one variable.
Indeed its associated map to a curve restricts dominantly to a suitable
line, so L\"uroth applies. Write \(\phi=h(g)\) with generator \(g\)
and rational \(h\). Move a pole of \(h\) to infinity. Then \(g\) has
no affine divisorial pole, hence is polynomial. No finite pole of \(h\)
is possible since a nonconstant polynomial \(g\) takes every finite
value. Thus \(h\) is polynomial of degree one by the preceding argument.
The extension is separably generated by generic smoothness at the generic
point, giving geometric integrality there. Passing to the open preserves it.

\subsection{Two equal labels}
Place label \(i\) at \(y+t,z\) and the other at \(y\). Write
\(P=(X-y-t)(X-z)\), \(b=b_i-b_{1-i}\ne0\) and let \(R\) be the quotient
of \(F_i\) by \(P^2\). Then \(F_i+x\) is a multiple of \(P^2\) with the
jet of \(b\) at \(y\), so
\[
 F_i+x=P^2\left[R+\left(\frac{b}{P^2}-R\right)(y)
       +(X-y)\left(\frac{b}{P^2}-R\right)'(y)\right].
\]
The coefficients of \(R\) are regular at \(t=0\). For \(z\ne y\),
\begin{equation}\label{pole}
 (t^3\phi)|_{t=0}=\frac{2b(y)}{(y-z)^2}
 m\big((X-y)^3(X-z)^2\big).
\end{equation}
The last factor does not vanish identically, since setting \(z=y\)
gives fifth powers spanning \(V\). Hence \(\phi\) is nonconstant.

With evaluations and infinity jets excluded, the last factor has two
distinct roots in \(z\) for general \(y\). Write \(A,B_1,C\) for
\(m((X-y)^j)\), \(j=3,4,5\). The quadratic is
\(A(z-y)^2-2B_1(z-y)+C\), with \(A\not\equiv0\).
If \(B_1^2=AC\) identically, then \(4(C')^2=5CC''\).
A root of multiplicity \(r\) gives \(4r^2=5r(r-1)\), hence \(r=5\)
for large \(p\). So \(C\) is constant or proportional to a fifth power,
either case an evaluation on binary quintics. Neither root is generically
\(y\). A constant root \(v_0\) forces \(m\) to kill \((X-v_0)^2\)
times all cubics, and uniqueness of jet support permits at most one
such root.

Fix general \(y\) with \(b(y)\ne0\) and a simple root \(z_0\) outside
\(D\cup\{y\}\). At \((t,z)=(0,z_0)\) the equation \(t^3(\phi-c)=0\)
has nonzero \(z\)-derivative for every \(c\). The formal implicit function
theorem gives a smooth point of the level over \(K((t))\), so its
smooth locus is nonempty over \(K\). For indeterminate \(c\) we get a
smooth point over \(K(c)((t))\). The generic level of the ordered space
is integral over \(K(c)\) by dominance, so its geometric components
are permuted transitively. The smooth Laurent-series point selects a
single component fixed by Galois, since \(K(c)\) is separably algebraically
closed in \(K(c)((t))\). Thus there is only one component. The free
quotient exchanging the two like labels preserves these conclusions.

\subsection{The last incidence bounds}
Lemma~\ref{threefold} gives
\begin{equation}\label{markthree}
 \begin{aligned}
 H_c^6(Y_3,L)&=0 &&\text{for every nonzero }m,\\
 H_c^5(Y_3,L)&=0 &&\text{outside evaluations and infinity jets}.
 \end{aligned}
\end{equation}
Indeed the omitted configurations have dimension at most two, so the
open surjects on both groups. The conclusions still hold with additional
fixed positions removed. Suppose there are no coincident prescriptions
and \(m\) is a finite jet at \(z\) with nonzero derivative coefficient.
For \(Y_3(z)\) the configurations containing \(z\), localization gives
\begin{equation}\label{liftthree}
 H_c^4(Y_3,L)\twoheadrightarrow H_c^4(Y_3(z),L)
    =\bigoplus_{i,\{k',l'\}} L_i .
\end{equation}
The obstruction is \(H_c^5\) on the open avoiding \(z\), just shown zero.
The summands are the top classes of constant-phase irreducible surfaces
with label \(i\) at \(z\) and free labels a multiset \(\{k',l'\}\).

On a surface component of \(Y_4\), take a general point and let \(G\)
be the monic quartic on its positions. The tangent variations of \(x\)
are exactly \(G\langle1,X\rangle\). The four derivative equations solve
for the position velocities by ordinariness, and the value equations
give four independent conditions. These quartics vary in dimension two,
since the four jets determine \(x\) uniquely up to the finite label
choices. Their linear span \(W\) has dimension at least three by monicity,
and \(\dim(W+XW)\ge4\) by the increase in maximum degree. Constant phase
forces \(m\) to annihilate this last space. For fixed \(a\) the union
of these annihilators has dimension at most two.

More precisely, impose \(m(G)=m(XG)=0\) on the ordinary incidence
and take the locus in \((a,m)\) where the fiber has dimension at least
two. Such a fiber is dense on a surface component, so the closure has
dimension at most \(6+2=8\). The degree is bounded by constructibility
in fixed families, stratifying over the parameters of \(F\) before taking
fiberwise closures. Off this set \(H_c^4(Y_4,L)=0\) by the pole argument
on the smooth opens of the surfaces and the dimension bound on the
remainder. To form \(T\), include also all shifts paired with evaluations
or infinity jets, singular binary quintic shifts paired with
\(\mathcal J\), and the coordinate axes. The respective dimension bounds
are \(6+2,\ 5+3,\ 6\). Off \(T\) a finite jet therefore has a nonzero
derivative coefficient and there are no coincident prescriptions.

\section{Deleting a mark and recovering the sign}\label{deletion}
All morphisms in this section have geometric coefficients in \(k\).
Let \(\gamma:\cD\to\cD[1]\) be the morphism induced by cup product with
\(\eta\) on \(j_!k\). We must identify the part that lowers the number
of marks by one.

\begin{lem}\label{del}
For \(r=2\), or \(r=3\) when prescriptions never coincide, the restriction
of \(\gamma\) to \(\cD_{\ge r}\) lifts uniquely to \(\cD_{\ge r-1}[1]\).
Project to \(\gr_{r-1}[1]\), then to the separated one-label targets
for \(r=2\), or the completed two-mark targets of Section~\ref{twistsec}
for \(r=3\). The resulting map factors uniquely through \(\gr_r\).
On incidence cohomology it is the sum of the degree-two Gysin maps
forgetting one mark, with separated labeled flags used prior to identifying
coincident prescriptions.
\end{lem}
\begin{proof}
For \(q:Y\to V\) separated quasi-finite and \(\pi:Z\to V\) finite with
\(Z\) smooth of dimension \(e\), duality gives, up to twist,
\begin{equation}\label{ext}
 \Ext_V^j(q_!k,\pi_*k)\simeq H^{\BM}_{2e-j}(Y\times_V Z,k).
\end{equation}
Apply adjunction for \(\pi^*\), base change for \(!\), and adjunction
against the dualizing complex \(k[2e](e)\) of \(Z\). Borel--Moore homology
is cohomology of the dualizing complex in opposite degree. Thus the
groups vanish for \(j<2(e-\dim Y)\), and at equality only fundamental
classes of top components occur.

For \(t<r-1\) the targets \(Y_t\) are smooth and finite over \(V\)
in the cases stated. In particular \(t=1\) here requires \(r=3\),
precisely where the two prescription graphs are disjoint. For \(l\ge r\), a morphism \(\gr_l\to\gr_t[1]\)
has Ext degree \(l-t+1<2(l-t)\), so vanishes by \eqref{ext}, as does
the corresponding unshifted Hom. Use \(l=6\) for the entire last tail,
a sheaf on a finite set shifted by \(-6\). Filtering both sides and
using the exact triangle gives existence and uniqueness of the lift.
Indeed, write \(D_r=\cD_{\ge r}\) and \(B=\cD/D_{r-1}\).
For \(h=0,1\) we have \(\operatorname{Hom}(D_r,B[h])=0\) by the two
graded vanishings. The long exact Hom sequence thus identifies
\(\operatorname{Hom}(D_r,D_{r-1}[1])\) with
\(\operatorname{Hom}(D_r,\cD[1])\).
For \(C=\bar q_{r-1,*}k[-(r-1)]\) on the smooth separated or
completed target, \eqref{ext} gives
\(\operatorname{Hom}(D_{r+1},C[h])=0\) for \(h=0,1\) by the same
inequality with \(t=r-1,\ l\ge r+1\). Applying
\(\operatorname{Hom}(-,C[1])\) to \(D_{r+1}\to D_r\to\gr_r\)
therefore identifies \(\operatorname{Hom}(\gr_r,C[1])\) with
\(\operatorname{Hom}(D_r,C[1])\). The target map is
pullback to separated labels or extension by zero to the completion.
The resulting class lies in
\[
 H^{\BM}_{2(6-r)}(Y_r\times_V\overline Y_{r-1},k).
\]
By Lemma~\ref{dimmark} every top component generically has precisely
\(r\) ordinary marks away from coincidences. An added diagonal requires
multiplicity at least four. The target is finite over \(V\), so no other
top components occur. The possible classes are the closures of the
flags retaining \(r-1\) marks.

\smallskip
\noindent\emph{Local multiplicity.}
At such a general point, separate the double-root clusters by \'etale
factorization. Each quadratic discriminant has differential a nonzero
multiple of evaluation at its double root. These evaluations are
independent, so the branches have normal crossings. After extracting
square roots of the other units \'etale locally, \(\eta\) is the sum of
the Kummer classes of the local parameters.
Here \eqref{incidence} is the tensor product of the complexes
\([k\to k_{\{t=0\}}]\), filtered by total degree. For the origin \(i\)
and complementary open \(j_0\) of a line, the composite
\[
 i_*k[-1]\longrightarrow j_{0!}k
 \xrightarrow{[t]\smile-} j_{0!}k[1]\longrightarrow k[1]
\]
is the fundamental class of the origin. Indeed the rotated localization
triangle, after applying \(\operatorname{Hom}(-,k[1])\), gives the boundary
\(H^1(\mathbb G_m,k)\to\Ext^2_{\A^1}(i_*k,k)=k(-1)\).
The Kummer class maps to its residue, one by the valuation of the
uniformizer. More explicitly, on this neighborhood there are just
\(r\) branches, so the last tail is the tensor product of their
degree-one terms. For the cup class of one parameter, include its
degree-one term in its two-term complex and cup there, leaving all
other factors in their degree-one terms. This gives a lift into the
shifted tail from \(r-1\), since those \(r-1\) factors alone have
that total degree. The projection to degree \(r-1\) is exactly the
displayed one-variable composite tensored with their identities.
The lift is unique also on this neighborhood by the same Ext bounds.
Each deletion therefore has coefficient one. The fundamental classes
are determined on these dense opens. In particular the ordering cover
introduces no factorial. On the split neighborhood the unique basis
vector for the full subset maps with residue one to each subset of
size \(r-1\), independently of the enumeration of the branches.

\smallskip
\noindent\emph{Restriction to a fixed retained position.}
For each flag first pull back by the finite choice of deleted point and
labels, then apply the compact trace \(Rb_!k\to k[2](1)\) for the
forgetting map \(b\) to the smooth completed target. The labeled sources
are smooth by interpolation. The choice map is finite by the finite
ordering cover followed by closed choices of labels, and the induced
map to the flag correspondence has generic degree one. This realizes
the classes above. The additive twist is pulled back from the common
base. To retain \(z\), work over the distinct-position locus with that
point locally distinguished. Its position minus \(z\) is a parameter
on the target and pulls back to a nonzerodivisor of multiplicity one
on the source by the affine bundle description. The square is
Tor-independent. The forgetting map is a local complete intersection
morphism by graph factorization between smooth spaces, so the trace
commutes with this restriction by \cite[Theorem A(ii)]{Khan}.
To be precise about compact supports, on each target first restrict
to the closed incidence of configurations containing \(z\). This is
a root equation, \(P(z)=0\) for equal labels. Base change for
\(Rb_!\) restricts the source to flags retaining \(z\), since the
target map records the retained positions. For a pair of equal labels
the only added target stratum in this fiber has \(P=(X-z)^2\).
The flag space maps into the distinct-position open, so its compact
direct image is extension by zero from that open. By adjunction the
trace after restriction is determined by its map there, followed by
extension by zero. On that open the choice of the retained position
is unique, and the transverse base change just proved applies.
In particular we have used no restriction map on compact cohomology
to a nonproper open.
\end{proof}

The compact trace between connected smooth spaces sends the normalized
top class to the normalized top class by functoriality to a point.
Multiplicity thus comes from the pullback choosing flags. For a
component with constant phase, pullback of the normalized top class by
a finite generically separable map of degree \(d\) multiplies it by
\(d\), as is seen over the finite \'etale open using trace. Lower
dimensional complements have no effect on the top group.
In \eqref{marktwo} there is exactly one flag for each free second label
when retaining \(z\). The resulting map to \eqref{markone} is
\begin{equation}\label{delone}
 (v_{i,0},v_{i,1})_i\longmapsto (v_{i,0}+v_{i,1})_i .
\end{equation}
At a common prescription the same sum occurs on both separated targets,
which detects \eqref{markone} injectively. Coincidences at the other
position have smaller dimension.

In \eqref{liftthree} choose the free labels \(0,1\) and retain \(z\)
of label \(i\). Each free label can be deleted in precisely one way, so
the map into \eqref{marktwo} is
\begin{equation}\label{deltwo}
 v\longmapsto (v,v)\ \text{in row }i,\qquad 0\ \text{in the other row}.
\end{equation}
The position \(z\) is distinguished even if its label repeats.
A flag deleting the point at \(z\) cannot occur in the restricted
source. For the other flags the two free labels are distinct, so
specifying which one is deleted has degree one even when the label
at \(z\) is repeated.
For equal labels the added fiber at \(P=(X-z)^2\) has dimension two
and contributes in neither degree five nor six. For unlike labels
there is no diagonal. Hence the calculation detects the image in the
completed target.

\par\penalty-300
\begin{proof}[Completion of Proposition~\ref{locbound}]
Entries for the tail filtration are
compact groups in \emph{total} degree, so that the index on \(Y_r\)
is smaller by \(r\). An asterisk denotes a possible contribution.
\[
\begin{array}{c|ccc|l}
 r&8&9&10&\text{reason}\\ \hline
 0&0&0&0& m\ne0\\
 1&0&H_c^8(Y_1,L)&0&\eqref{markone}\\
 2&H_c^6(Y_2,L)&0&0&\eqref{marktwo}\\
 3&H_c^5(Y_3,L)&0&0&\eqref{markthree}\\
 4& * &0&0&\dim Y_4\le2\\
 5,\ \ge6&0&0&0&\dim Y_5\le1,\ \dim\supp D_6=0\ \text{or empty}
\end{array}
\]
In the last row \(D_6=\cD_{\ge6}\). All higher columns are zero.
The entries for three and four marks in degree eight vanish off \(T\).
The exact triangles for tails give \(\HH^9(\cD_{\ge2})=
\HH^{10}(\cD_{\ge2})=\HH^9(\cD_{\ge3})=0\), whence
\[
 H_c^9(U,L)\simeq H_c^8(Y_1,L),\qquad
 \HH^8(\cD_{\ge2})\twoheadrightarrow H_c^6(Y_2,L).
\]
Lift any vector of \eqref{marktwo} on the right and take its image
in \(H_c^8(U,L)\). Its unsigned boundary is the image of a class
in \(\HH^9(\cD_{\ge2})=0\), by the exact sequences on the lifted
tails above. By \eqref{bock} and Lemma~\ref{del}, its signed
Bockstein is the surjection \eqref{delone}. Hence degree nine does
not survive, proving the first part of \eqref{rationalvan}.

Outside \(T\) the three- and four-mark groups of total degree eight
vanish. Therefore
\[
 \HH^8(\cD_{\ge2})\simeq H_c^6(Y_2,L),\qquad
 \HH^8(\cD_{\ge2})\twoheadrightarrow H_c^8(U,L).
\]
Only finite jets with nonzero derivative part require attention. Lift
a degree-eight Bockstein cycle to the two-mark tail. By \eqref{delone}
its rows are \((v_i,v_i)\). Choose classes in \eqref{liftthree} with
distinct free labels and coefficients \(v_i\). These lift further to
\(\HH^7(\cD_{\ge3})\) since \(\HH^8(\cD_{\ge4})=0\). Their \(\beta_0\)
stays in the three-mark tail and vanishes in degree eight. Their cup
product lifts to the two-mark tail with exactly the given rows by
\eqref{deltwo}. Thus the original cycle bounds. No injectivity of the
surjection to \(H_c^8(U,L)\) is needed. This proves \eqref{rationalvan}
and the claimed local bounds.
\end{proof}

\section{The joint Fourier transform}\label{fourier}
We prove Proposition~\ref{joint}. Let \(W_{\boldsymbol d}\subset\A^n\)
be the ordered-root space obtained by fixing the leading \(n-6\) signed
elementary symmetric functions. Its map \(r:W_{\boldsymbol d}\to V\)
is finite surjective. Generic smoothness for the dominant map to these
leading coefficients in characteristic zero gives a smooth sixfold for
general \(\boldsymbol d\), a condition valid on an open after excluding
finitely many primes. For \(n=6\) the source is affine space.

In the finite direct image of the constant \(\Q_2\)-sheaf take the sign
summand \(\cF\), extending scalars as needed. It has rank one on the
squarefree open and stalk zero elsewhere since any repeated ordering
has a transposition in its stabilizer. Its trace is \(\psi_p\).
Each source component dominates by dimension and finiteness. Smallness
of the finite map and the intermediate-extension theorem \cite{BBD}
give that \(\cF[6](3)\) is geometrically simple perverse and pure of
weight zero. Take the external square, change variables
\((x,y)\mapsto(a=y-x,x)\), and apply relative Fourier--Deligne transform
from \(x\) to \(m\) over \(a\), normalized by \([6](3)\).
The result \(\cK\) is geometrically simple perverse and pure of weight
zero by Fourier equivalence \cite[\S1]{Laumon}. Indeed both directions
are perverse exact, and the normalized \(!\)-formula preserves upper
weight bounds. Duality and equality of the \(!\) and \(*\) transforms
give the other bound. The total twist contributes \(p^{-9}\) times
the unnormalized sum, hence the trace of \(\cK\) is \(p^{-6}K_p\).

\subsection{Full support}
First work over \(\C\) with general \(\boldsymbol d,a\). The difference
map on \(W_{\boldsymbol d}^2\) is dominant, so
\[
 M_a=\{(u,v)\in W_{\boldsymbol d}^2:r(v)-r(u)=a\}
\]
is smooth of dimension six for general \(a\). Its projection
\(\pi(u,v)=r(u)\) is finite, and the product-sign summand of its
direct image is \(\cF(x)\otimes\cF(x+a)\).
For general \(m\), \(g=m\circ\pi\) has at most isolated critical points.
Indeed the rank-\(j\) locus of \(d\pi\) has dimension at most \(j\)
by generic separability and finiteness on each reduced component,
while criticality imposes \(j\) independent conditions on \(m\).
The critical incidence thus has dimension at most six.

Consider \(F+x=(X-y)^6R_y\), where \(R_y\) is the quotient of \(F\)
by \((X-y)^6\). For general \(y,\boldsymbol d\) it has simple roots
away from \(y\), by triangular invertibility from the leading
coefficients to those of \(R_y\) for fixed \(y\). Take \(R_y=1\)
when \(n=6\). The second polynomial is squarefree for general \(a\).
Local coordinates on \(M_a\) are the six root displacements \(t_i\)
from \(y\). The cofactor is obtained by division by
\(\prod_i(X-y-t_i)\), its ordered simple roots lift uniquely, and the
second root map is locally invertible.

Choose a simple zero \(y\) of \(m((X-y)^5)\). For general \(m\) this
polynomial has five simple roots satisfying the preceding open conditions
for general \(\boldsymbol d,a\). Reduction modulo \((X-y)^6\) shows
that the first variation of \(x\) in each \(t_i\) is
\(-R_y(y)(X-y)^5\), making this a critical point. On
\(\sum_i t_i=0\) the quadratic term of \(g\) is
\[
 R_y(y)m((X-y)^4)\sum_{i<j}t_it_j .
\]
The quadratic variation of the moving factor is
\((X-y)^4\sum_{i<j}t_it_j\). Reducing the cofactor product adds only
a multiple of \((X-y)^5\) to that term, killed by \(m\). The displayed
scalar is nonzero by simplicity, and the form is nondegenerate on the
sum-zero space. On the diagonal line the first derivative as the center
moves is \(-6R_y(y)m((X-y)^5)\), with a simple zero. Symmetry kills
the cross term. Hence this critical point is Morse.

The stabilizer of the ordered pair is the \(S_6\) permuting the
coincident roots. It acts on the vanishing line by its determinant,
the sign. To see the equivariance directly, use the six root displacements
\(z\) as coordinates and subtract the critical value. The phase is
\(z^t A(z)z\), where \(A\) is the integral of the Hessian at \(tz\)
against \((1-t)\,dt\) on \([0,1]\). Write \(A_0=A(0)\).
The matrix \(C=A_0^{-1}A(z)\) is self-adjoint for \(A_0\) and
transforms by conjugation. Its binomial square root near the identity
has the same properties. Thus \(z\mapsto C^{1/2}z\) is equivariant,
has identity differential and makes the form constant. Rescaling
the diagonal and sum-zero summands separately changes this quadratic
form to \(\sum z_i^2\). The real vanishing sphere generates the
reduced middle homology, and permutations act on its orientation
by their sign. Induction from
the stabilizer gives one copy of the product sign of \(S_n\times S_n\)
in this orbit of vanishing cycles.

To check the boundary, take a smooth equivariant compactification
extending \(\pi\) to \(\PP^6\), with normal crossings boundary.
One may resolve the normalization of the projective target in the
finite cover, keeping the smooth affine part unchanged, by
functorial resolution of the pair in characteristic zero
\cite[Ch.~3]{Ko}. Functoriality preserves the finite group action. On each
boundary stratum the pencil \(m(x)=t x_0\) in homogeneous coordinates
restricts independently of finite \(t\) to the hyperplane system at
infinity as \(m\) varies. It is base-point-free. By Bertini \cite[Ch.~II]{Hart}, general
\(m\) gives transversality on every stratum. At the boundary the
pencil equation is therefore one coordinate along the stratum.
Projection to \(t\) is locally a product with the boundary, so
extension by zero has no vanishing cycles there. Proper base change
for vanishing cycles \cite[Exp.~XIII]{SGA7} expresses the compact cohomology change
equivariantly by the affine local vanishing cycles. Those at isolated
critical points on a smooth sixfold occur only in degree five
\cite{Milnor}. Thus the product-sign contribution cannot cancel in
the Euler characteristic, even at a shared critical value.

The compact Euler characteristic of the product-sign summand on
\(m(x)=t\) consequently varies with \(t\) for general
\((\boldsymbol d,a,m)\). Here the quantifiers are successive.
For general \(\boldsymbol d\) choose general \(a\) with \(M_a\)
smooth and with the squarefree condition on the second polynomial
holding on a dense open of the \(y\)-line. Its finite complement can
be avoided by every zero of \(m((X-y)^5)\) for general \(m\).
The conditions of isolated critical points and transversality at the
boundary also hold on dense opens of this same space of \(m\)'s.
This gives a dense set of triples. Use the universal hyperplane
complex of Section~\ref{families}, whose stalk at
\((\boldsymbol d,a,m,t)\) is the compact cohomology in question
by base change. Project the constructible locus of unequal stalk
Euler characteristics at \(t,t'\) to \((\boldsymbol d,a,m)\).
By comparison this contains a dense open in characteristic zero, so
contains a principal open after inverting an integer. Require a nonzero
coefficient of its defining polynomial in \((a,m)\) to remain nonzero,
together with the smooth-source condition. Clearing denominators and
multiplying the conditions gives the nonzero \(\Delta_*(\boldsymbol d)\).
In degree six only finitely many primes need be removed.

If \(\cK\) had proper geometric support for such a slice, the support
in the frequency fiber for general \(a\) would be proper. A general
line \(\lambda m\) through zero would meet it in a finite set.
Set \(A_a=\cF(x)\otimes\cF(x+a)\), \(B_{a,m}=R(m(x))_!A_a\)
and \(\iota(\lambda)=(a,\lambda m)\).
For the one-dimensional transform with shift \([1]\) and no twist,
base change for \(!\) in the relative transform \cite[\S1]{Laumon}
and the projection formula give
\[
 \begin{aligned}
 \iota^*\cK
 &=R\operatorname{pr}_{\lambda,!}
   (A_a\otimes\mathcal L_{\psi(\lambda m(x))})[18](9)\\
 &=\operatorname{FT}_1(B_{a,m})[17](9).
 \end{aligned}
\]
Indeed, integrate first along \(x\mapsto t=m(x)\), leaving kernel
\(\mathcal L_{\psi(\lambda t)}\). The two original shifts contribute
twelve and the relative Fourier shift contributes six.
The inverse transform
of a punctual complex has lisse cohomology by the formula for
skyscrapers, contradicting the variation of Euler characteristic.
Thus \(\cK\) has full support.

\subsection{Translations of the lisse part}
For the general strategy of proving cancellation in products of
trace functions through geometric independence, see Fouvry, Kowalski
and Michel \cite{FKM}. Here it suffices to separate the ramification
of one factor along a single divisor.
On the lisse open the ordinary system underlying \(\cK[-12](-6)\)
has trace \(K_p\) and weight zero. Strict support for intermediate
extension gives
\[
 \dim\supp\mathcal H^{-12+j}(\cK)\le11-j \quad (j>0)
\]
with weights at most \(-12+j\). Let \(Z_2\) be the union of the closed
supports for \(j>0\), and \(Z_1\) contain \(Z_2\), the complement of
the lisse open and the coordinate axes. Off \(Z_2\) the normalized
trace is bounded. The starting systems are summands of fixed finite direct
images. The Fourier kernel, affine changes and six operations have
uniformly bounded complexity by \cite[\S\S6--7]{QST}. For the
standard embedding of the smooth ambient affine space,
\cite[Theorem 6.23]{QST} bounds the degree of the nonlisse complement
by a constant times the complexity. By \cite[Lemma 6.26]{QST}
a stratification with bounded numbers and degrees of closures makes
each cohomology sheaf lisse on every stratum. Thus \(Z_2\) is obtained
by taking closures of strata where a higher stalk is nonzero.
Take \(Z_1\) to be the union specified above. The ranks and compact
Betti numbers for a fixed number of translates, duals, linear twists
and restrictions to their common open are bounded by the same calculus.

\smallskip
\noindent\emph{An affine ramification divisor.}
Let \(\mathcal E\) denote the weight-zero system underlying
\(\cK[-12](-6)\) on the lisse open. If every affine divisorial inertia
acted trivially, normalize affine space in the finite covers defined by
successive reductions of a stable lattice. Triviality at codimension one
and Zariski--Nagata purity \cite[Exp.~X]{SGA1} make each cover \'etale
on all of \(\A^{12}\). The compatible extensions give a lisse extension
of \(\mathcal E\), including its Frobenius structure by uniqueness.
Ramification at infinity is irrelevant. By intermediate extension
\(\cK=\mathcal E[12](6)\) there, and purity gives
\[
 |p^{-6}K_p(0,0)|\le p^{-6}\operatorname{rank}\mathcal E.
\]
This contradicts \(K_p(0,0)=p^3(1+O_n(p^{-1}))\) for sufficiently
large \(p\), by Lemma~\ref{dimmark} and the uniform rank bound.

Fix a ramified geometric divisor with irreducible equation \(f\).
It is a component of \(Z_1\). For each divisorial component with
equation \(g\) and each nonempty \(I\), exclude proportionality of
\(g(u+v_I)\) and \(f(u)\). The coefficient minors have degree at most
\(2\deg Z_1\) in the tuple. At least one is nonzero since \(v_I\)
ranges freely and a proper nonempty divisor cannot be invariant
under all translations. Multiply one nonzero minor per pair.
If needed, take its product over Frobenius conjugates, whose number
is bounded because the components are permuted and equations can be
normalized by a leading coefficient. This gives the required bounded
degree hypersurface, independently of \(\lambda\).
On the common open use duals for
conjugates by purity and tensor by the lisse additive twist. At the
chosen divisor only the unshifted factor has nontrivial inertia.
An invariant covector is fixed by this inertia and its conjugates, all
acting on that factor alone. Its covectors invariant under the resulting
normal subgroup form a proper invariant subspace and hence vanish by
geometric irreducibility, preserved on shrinking the open. There are
therefore no geometric coinvariants. Duality kills compact degree 24.
The trace formula and weight bound give \(O_{n,k}(p^{23/2-12})\)
after normalization. This proves \eqref{cube} and
Proposition~\ref{joint}.

\section{The square sieve and two differencing arguments}\label{sieve}
Fix an integral prefix \(\boldsymbol d\) of size at most \(B\) with
\(\Delta_*(\boldsymbol d)\ne0\) over \(\Z\). Set
\begin{equation}\label{scales}
 \epsilon=10^{-6},\qquad
 \alpha=\tfrac13+\tfrac1{200},\qquad
 w=\tfrac12(\tfrac23-2\epsilon-\alpha),\qquad
 b=\tfrac12(1+\epsilon-\alpha-2w).
\end{equation}
Choose five disjoint prime sets, one at scale \(B^\alpha\), two at
\(B^w\) and two at \(B^b\), using disjoint fixed subintervals at a
shared scale in \([B^s,2B^s]\). Remove primes dividing
\(\Delta_*(\boldsymbol d)\). Since its absolute value is
\(O_n(B^{O_n(1)})\), only \(O_n(1)\) primes are removed. A set of
exponent \(s_j\) has size \(N_j\asymp B^{s_j}/\log B\) by the prime
number theorem. The five exponents sum to \(1+\epsilon\).

For a smooth nonnegative compactly supported majorant \(W\) of
\(\ind_{[-1,1]^6}\), put
\[
 \av{f}=B^{-6}\sum_{x\in\Z^6}W(x/B)f(x),\qquad
 A_j=N_j^{-1}\sum_{p\in j}\psi_p,\quad
 D_j=N_j^{-2}\sum_{p\in j}\psi_p^2,\quad U_j=A_j^2-D_j .
\]
Let \(I\) be a selection of prime sets, \(M_I=\av{\prod_{j\in I}A_j^2}\)
and \(\sigma_I=\sum_{j\in I}s_j\). We have
\[
 \prod_{j\in I}U_j=\sum_{J\subseteq I}(-1)^{|J|}
 \prod_{j\in J}D_j\prod_{j\in I\setminus J}A_j^2.
\]
Isolate \(J=\varnothing\), average and use \(A_j^2\ge0\) and
\(0\le D_j\le N_j^{-1}\) to get
\begin{equation}\label{recur}
 M_I\le\left|\av{\prod_{j\in I} U_j}\right|+
 \sum_{\varnothing\ne J\subseteq I}
 \left(\prod_{j\in J}N_j^{-1}\right)M_{I\setminus J}.
\end{equation}
This keeps the diagonal terms out of the signed sums without assuming
positivity of \(U_j\). The first term averages ordered pairs of distinct
primes in each set with total coefficient mass at most one.

For squarefree \(N\) write \(\psi_N=\prod_{p\mid N}\psi_p\). We prove
uniformly for the product \(N\) of any such choice of pairs that
\begin{equation}\label{goalproducts}
 |\av{\psi_N}|\ll_n
 \begin{cases} B^{-1-3\epsilon}& I\text{ full},\\
 B^{-\sigma_I-1/100}&\varnothing\ne I\text{ proper}.\end{cases}
\end{equation}
For the full selection put one prime at scale \(B^\alpha\) and one
from each set at \(B^w\) into \(D\), with the rest in \(Q\), so \(N=DQ\).
Then
\begin{equation}\label{lengths}
 \begin{aligned}
 D&\asymp B^{2/3-2\epsilon},& Q=Pq_1\cdots q_6&\asymp B^{4/3+4\epsilon},\\
 P&\asymp B^\alpha,& B^{0.16}&<q_i<B^{1/4},\\
 H=B/D&\asymp B^{1/3+2\epsilon},& L=Q/B&\asymp B^{1/3+4\epsilon}.
 \end{aligned}
\end{equation}
Here \(L\) denotes a length.

\subsection{Completion with the shift retained}
For any coprime partition \(N=DQ\) with \(H=B/D\ge1,\ L=Q/B\ge1\), average
the original sum after translating \(x\) by \(Du\) with probabilities
\(\omega(u/H)/\sum_v\omega(v/H)\), where \(\omega\) is smooth,
nonnegative, compactly supported and positive near zero in six variables.
Pull the periodic \(\psi_D\) out of the average. Cauchy--Schwarz in
\(x\) on the common support of size \(O(B^6)\), expansion and reindexing
by the difference \(h\) yield
\[
 |\av{\psi_N}|^2\ll
 \frac1{H^6}\sum_h\gamma_H(h/H) B^{-6}\sum_x
 W(x/B)W(x/B+h/H)\psi_Q(x)\psi_Q(x+Dh),
\]
where \(\gamma_H(y)=H^6\sum_u\omega(u/H)\omega(u/H+y)/
(\sum_u\omega(u/H))^2\). The term \(h=0\) costs \(O(H^{-6})\).
Apply Poisson summation in \(x\) with period \(Q\) and the Chinese
remainder theorem. With \(c_p=(Q/p)^{-1}\bmod p\), this gives
\begin{equation}\label{completion}
 |\av{\psi_N}|^2\ll H^{-6}+
 \frac{Q^{-3}}{H^6}\left|
 \sum_{\substack{h,m\in\Z^6\\h\ne0}}
 V_H(h/H,m/L)\prod_{p\mid Q}K_p(Dh,c_pm)\right|.
\end{equation}
Indeed the normalized complete factor is \(C_p=p^{-3}K_p\).
With negative exponential in the Fourier transform,
\(V_H(y,z)=\gamma_H(y)\widehat{W(\cdot)W(\cdot+y)}(z)\).
It is supported on bounded \(y\), rapidly decreasing in \(z\), with
uniform bounds for all derivatives. Keeping the absolute value outside
both sums is important for the next step.

\subsection{Cancellation on the open part}
For the full product \eqref{lengths} we claim that replacing every
\(K_p\) by \(G_p\) in the double sum of \eqref{completion} gives
\begin{equation}\label{openbound}
 O_n(H^6L^6B^{-1/1000}).
\end{equation}
Put \(X_0=B^{1/3}\), \(u=(h,m)\), and \(g_p(u)=G_p(Dh,c_pm)\).
On any box with sides at most \(X_0\) let \(S_0\) be the sum of
\(\prod_{p\mid Q}g_p(u)\) divided by \(X_0^{12}\). The factors are
bounded and \(p\)-periodic.

For \(i=1,\ldots,6\), difference by \(q_i t_i\) with \(t_i\) initially
uniform in \([1,J_i]^{12}\cap\Z^{12}\), \(J_i=\lfloor X_0/q_i\rfloor\).
At step \(i\) all surviving \(q_i\)-periodic factors, including their
previous translates, leave the shift average unchanged. Pull them
outside, apply Cauchy--Schwarz on the enlarged box of volume \(O(X_0^{12})\)
and expand the square. This replaces \(t_i\) by a difference of two
independent uniform vectors and intersects the translated domains.
Iteration using Jensen on the earlier probability averages gives
\begin{equation}\label{sixdiff}
 |S_0|^{64}\ll_n
 \EE_{t_1,\ldots,t_6} X_0^{-12}
 \left|\sum_{u\in I(t)}\prod_{J\subseteq\{1,\ldots,6\}}
 \mathfrak c^{|J|}g_P\Big(u+\sum_{i\in J}q_i t_i\Big)\right|,
\end{equation}
where \(I(t)\) is a box with sides at most \(X_0\). The difference
coordinates are independent, with maximum atom \(1/J_i\).

We have \(J_i\gg B^{1/12}\) and \(2J_i<P\). The exceptional polynomial
in \eqref{cube} vanishes with probability \(O_n(B^{-1/12})\).
Indeed an invertible linear change modulo \(P\) preserves nonvanishing
of the polynomial, and the grid bound follows by induction in the
coordinates, separating the zeros of a leading coefficient. The same
induction bounds the probability by the degree times the maximum atom.
Otherwise complete \(I(t)\) modulo \(P\). The sum of absolute normalized
Fourier coefficients of an interval of length at most \(P\) is
\(O(\log P)\) by the geometric series. All linear twists in \eqref{cube}
are allowed, giving a bound
\[
 \ll_n(P/X_0)^{12}P^{-1/2}(\log P)^{12}
\]
for the normalized inner sum. Since
\(\alpha/2-12(\alpha-1/3)>0.109\), \eqref{sixdiff} gives
\(|S_0|\ll_n B^{-1/768}\).

Tile by boxes of side \(\lfloor X_0\rfloor\) and use partial summation
in all coordinates. Mixed derivatives of the scaled weight with at most
one derivative per coordinate, multiplied by the corresponding powers
of \(X_0\), are \(O_A((1+\|m\|_\infty/L)^{-A})\) for any \(A\).
Summing the suprema over boxes costs \(O((H/X_0)^6(L/X_0)^6)\).
Removing \(h=0\) or \(m=0\) costs \(O(L^6+H^6)\). This proves
\eqref{openbound} also when both vectors are required nonzero.

\section{Exceptional shifts and frequencies}\label{exceptional}
When both local arguments are nonzero, Propositions~\ref{locbound}
and \ref{joint} give
\begin{equation}\label{regions}
\begin{array}{c|ccc}
 \text{region}&Z_2^c&Z_2\setminus T& Z_2\cap T\\ \hline
 \text{minimum codimension}&0&2&4\\
 \text{bound for }|K_p|&O(1)&O(p^{1/2})&O(p).
\end{array}
\end{equation}
To gain a strict saving even when all primes are on the same exceptional
level we first estimate the mass along affine subspaces.

\subsection{Restriction to affine subspaces}
For an affine \(\Pi\subset\FF_p^{12}\) of codimension \(c=2\) or \(4\),
\begin{equation}\label{affine}
 \EE_\Pi |K_p|^2\ll_n 1+p^{c-3}.
\end{equation}
To prove this write \(t_a(x)=\psi_p(x)\psi_p(x+a)\),
\(A_a(z)=\EE_x t_a(x)t_a(x+z)\). Expanding gives
\[
 |K_p(a,m)|^2=\sum_z A_a(z)e_p(m(z)),\qquad
 \EE_a A_a(z)e_p(\xi(a))=|C_p(z,\xi)|^2 ,
\]
the second equality using \(A_a(z)=A_z(a)\).
The projection to \(a\) has codimension \(c-r\) and the frequency
fibers are \(m_0(a)+S\) with \(m_0\) affine and \(\operatorname{codim}S=r\).
Fiber averaging retains \(z\in S^\perp\). The zero term is at most one.
For each nonzero \(z\), extend the affine phase from the projected space
and expand its normalized indicator into \(p^{c-r}\) characters with
coefficients of modulus one. Each resulting average is \(O_n(p^{-3})\)
by Proposition~\ref{locbound}, including zero frequency. Summing over
at most \(p^r\) possible \(z\) proves \eqref{affine}.

\begin{lem}[A prime larger than the box]\label{bigp}
Let \(J=B^{1/3+10\epsilon}\), \(P\asymp B^\alpha\) prime, \(c=2\)
or \(4\), and \(d'=12-c\). Suppose \(\mathcal S\) is a subset of an
integer box of radius \(O(J)\) reducing into a bounded-degree variety
of dimension at most \(d'\). If \(M\) is invertible modulo \(P\) and
\(|K_P(Mu)|\ll_n P^{c/4}\) on \(\mathcal S\), then
\[
 \sum_{u\in\mathcal S}|K_P(Mu)|
 \ll_n J^{d'}P^{c/4}B^{-1/300}.
\]
\end{lem}
\begin{proof}
A bounded-degree variety of dimension \(j\) meets a product of coordinate
sets of size \(O(J)\) in \(O_n(J^j)\) points. Slice each irreducible
component by a nonconstant coordinate, using the degree bound on sections
and induction. This suffices for components of dimension below \(d'\).
Intersect any component not defined over \(\FF_P\) with a distinct
conjugate for its rational points.

On an affine \(d'\)-plane the box injects modulo \(P\) for large \(B\).
Cauchy--Schwarz, the grid bound and \eqref{affine} on the transformed
plane bound the ratio to \(J^{d'}P^{c/4}\) by
\[
 \ll_n(P/J)^{d'/2}P^{\max(0,c-3)/2-c/4}
 \le (P/J)^5P^{-1/2}.
\]
For a geometrically irreducible nonlinear component of dimension \(d'\),
project its affine span isomorphically to \(s\ge d'+1\) original
coordinates. The image has no affine linear equation in these coordinates.
Complete the projected intervals modulo \(P\). The number of points is
\[
 \ll_n J^sP^{d'-s}+P^{d'-1/2}(\log P)^s .
\]
Indeed the first term is the zero mode. At every other mode the linear
phase is nonconstant on the variety. The pole argument in
Lemma~\ref{threefold} gives a geometrically nontrivial additive system
on its smooth open. Duality, weights and uniform Betti bounds give the
stated complete-sum estimate, and the singular remainder has lower
dimension. Dividing by \(J^{d'}\) bounds these terms by
\(O_n(J/P+(P/J)^{10}P^{-1/2}(\log P)^{12})\). Each ratio saves
\(B^{1/300}\), since \(\alpha-1/3=1/200\).
\end{proof}

\subsection{Several simultaneous congruences}
At boundedly many distinct large primes impose bounded-degree conditions
of codimension at least two in twelve coordinates, with codimension at
least four at a subcollection. Let \(R\) be the product of these primes
and \(S\) the product for the subcollection. In a box of side lengths at
least \(Y_0\ge1\) the proportion, normalized by the box volume, is
\begin{equation}\label{crt}
 \ll_n\min(R,Y_0)^{-2}\min(S,Y_0)^{-2}.
\end{equation}
Partition into boxes of comparable sides \(\asymp Y_0\) with integer
rounding. A single bounded integral matrix can be chosen invertible at
all these primes so that projection to its first ten or first eight rows,
as required, is finite on each variety. Indeed the projection centers
must avoid the sets at infinity of the projective closures. For each
component these are nonempty open conditions, and failure is contained
in a bounded-degree hypersurface by the Chow form, enlarging the center
to complementary dimension if needed. Include the determinant condition.
A sufficiently long fixed interval for the entries works by the polynomial
grid bound and a union bound for large primes. Fibers have bounded
cardinality by degree.

The matrix is injective on the integer box and its image fits in a box
of sides \(O_n(Y_0)\). Fix the first eight coordinates. The next two
have boundedly many possibilities modulo each prime of \(S\). Having
fixed them, the final two have boundedly many possibilities modulo each
prime of \(R\). Chinese remaindering gives \eqref{crt}. The same argument
for one codimension-one condition gives \(O_n(\min(p,Y_0)^{-1})\).

For \(h,m\ne0\) as integer vectors in \eqref{completion}, take dyadic
boxes \(\|h\|_\infty\ll H,\ \|m\|_\infty\le2^jL,\ j\ge0\).
Let \(g_0,g_1,g_2\) be the products of primes of \(Q\) dividing both
vectors, only \(h\), and only \(m\), respectively, and put \(g=g_0g_1g_2\).
The respective bounds for \(K_p\) are \(p^3,\ O_n(p^2),\ O_n(p^{3/2})\).
For the middle bound, \(\psi_p^2\) differs from one on a proportion
\(O_n(1/p)\) and the frequency is nonzero. The last bound follows from
Proposition~\ref{locbound}. Since \(g_0g_1\ll H\), \(g_0g_2\ll2^j L\),
divisibility in each of six coordinates gives the combined cost
\[
 \ll_n g_0^{-9}g_1^{-4}g_2^{-9/2}\le g^{-4}.
\]

At the remaining primes take \(R\) for the union of the last two
exceptional regions in \eqref{regions} and \(S\) for the last region.
Thus \(S\mid R\mid Q/g\), with size factor \(R^{1/2}S^{1/2}\).
Divide the vectors by \(g_0g_1,g_0g_2\), respectively. These scalars
are invertible at primes of \(R\), and the shortest side is now
\(\gg Y/g\), where \(Y=\min(H,L)\), using length at least one.
By \eqref{crt}, after normalization by \(H^6L^6\) the absolute contribution
of any assignment is at most
\begin{equation}\label{mass}
 \ll_n g^{-4}
 \left(R^{-3/2}+\frac{R^{1/2}g^2}{Y^2}\right)
 \left(S^{-3/2}+\frac{S^{1/2}g^2}{Y^2}\right).
\end{equation}
Rapid decay of the weight absorbs the dyadic volume growth in \(m\).
There are boundedly many assignments.

\subsection{The full selection}
Here \(Y\gg X_0\). For \(g>1\), using \(R,S\le Q/g\) in \eqref{mass}
gives \(O_n(g^{-4}(1+B^{2\epsilon}g^{3/2})^2)
=O_n(B^{4\epsilon}g^{-1})\), which suffices since every prime exceeds
\(B^{0.16}\). When \(g=1\), if \(1<R<Q\) or \(1<S<Q\), the respective
factor is \(O_n(B^{-0.08+2\epsilon})\), while the other is
\(O_n(B^{2\epsilon})\). For \(g=R=S=1\), a point omitted from the open
product lies on \(Z_1\) at some prime, so the codimension-one bound
suffices.

It remains to treat \(g=1\) and \(R=Q\). Use \(c=2\) for \(S=1\) and \(c=4\) for \(S=Q\). The tail \(\|m\|_\infty>J\) is negligible to any fixed
power by \(J/L\gg B^{6\epsilon}\) and rapid decay. The \(h\)-box also
fits in radius \(O(J)\). Apply Lemma~\ref{bigp} at \(P\) to the inverse
image of the exceptional variety, and the bound \(O_n(p^{c/4})\)
elsewhere. Only the congruence at \(P\) is imposed in this count.
At the six \(q_i\) we retain only the pointwise bounds. Replacing
\((H^6L^6)^{-1}\) by the larger \(O(X_0^{-12})\), the cost is
\[
 \ll_n X_0^{-12}J^{12-c}Q^{c/4}B^{-1/300}
 \ll_n B^{-1/300+(10(12-c)+c)\epsilon}
 \ll_n B^{-1/1000}.
\]
This treats all terms omitted from \eqref{openbound} with both integer
vectors nonzero.

Finally, if \(m=0\), let \(g\) be the product of primes of \(Q\) dividing
\(h\). The proportion \(O_n(g^{-6})\) for \(h\ne0\) and the local bounds
give \(O_n(g^{-6}g^3(Q/g)^{3/2})\) in the \(H^{-6}\) average.
Including \(Q^{-3}\) and summing over the boundedly many divisors costs
\(O_n(Q^{-3/2})\). This is exactly \(O_n(B^{-2-6\epsilon})\).
There is no logarithmic margin here. The local constants occur only
seven times, and \(\sum_{g\mid Q}g^{-9/2}\le\zeta(9/2)\).
No frequency decomposition is used at zero.
Combining with \eqref{completion} and \eqref{openbound} yields
\begin{equation}\label{fullbound}
 \begin{aligned}
 |\av{\psi_N}|^2
 &\ll_n H^{-6}+Q^{-3}L^6B^{-1/1000}+Q^{-3/2}\\
 &\ll_n B^{-2-12\epsilon}+B^{-2+12\epsilon-1/1000}
             +B^{-2-6\epsilon}\ll_n B^{-2-6\epsilon}.
 \end{aligned}
\end{equation}
This proves the full case of \eqref{goalproducts}.

\section{Short products and the unconditional conclusion}\label{endSieve}
Let \(i,j,k\) count selected sets of exponents \(\alpha,w,b\) and put
\(\sigma=i\alpha+jw+kb\). For a nonempty proper selection,
\(N\asymp B^{2\sigma}\). If \(2\sigma<1\), smooth completion modulo
\(N\) saves any fixed power away from the zero mode. The latter is
\(O_n(N^{-3/2})\) by Chinese remaindering and the single-character
estimate of Proposition~\ref{locbound}. Since \(\sigma>0.16\), this
suffices for \eqref{goalproducts}.

For the remaining proper selections the table assigns individual primes
to \(Q\), putting the rest into \(D\). Write \(Q\asymp B^q\),
\(D\asymp B^{d_0}\) with \(d_0=2\sigma-q\). To make the comparisons
exact take \(M=6{,}000{,}000\), so
\(M(\alpha,w,b)=(2030000,984994,1000009)\).
\begin{center}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}ccc@{\qquad}ccc@{\qquad}rrr@{}}
\toprule
\multicolumn{3}{c}{Selected sets}&\multicolumn{3}{c}{Primes in \(Q\)}
&\multicolumn{3}{c}{Scaled exponents}\\
\(i\)&\(j\)&\(k\)&\(\#\alpha\)&\(\#w\)&\(\#b\)&\(M\sigma\)&\(Mq\)&\(Md_0\)\\
\midrule
0&2&2&0&4&4&3970006&7940012&0\\
1&0&1&2&0&2&3030009&6060018&0\\
1&0&2&2&0&3&4030018&7060027&1000009\\
1&1&0&2&2&0&3014994&6029988&0\\
1&1&1&2&1&2&4015003&7045012&984994\\
1&1&2&1&2&4&5015012&8000024&2030000\\
1&2&0&2&4&0&3999988&7999976&0\\
1&2&1&2&4&0&4999997&7999976&2000018\\
\bottomrule
\end{tabular}
\end{center}
Thus \(1<q\le4/3+4\epsilon,\ d_0<0.34,\ \sigma<0.84\) and
\(3q/4-\sigma>0.16\). We have \(H\gg L\gg1\). Apply \eqref{mass}
to the entire sum for \(h,m\ne0\), including the open part, with \(Y=L\).
Using \(R,S\le Q/g\) gives \(O_n((1+Q^{1/2}/L^2)^2)\). After the
prefactor in \eqref{completion} the cost is
\[
 \ll_n B^{3q-6}\bigl(1+B^{2-3q/2}\bigr)^2
 \ll_n B^{-2+12\epsilon}.
\]
For \(q\le4/3\) the exponent is \(3q-6+2(2-3q/2)=-2\).
For larger \(q\) use \(3q-6\le-2+12\epsilon\).
After taking square roots the zero mode costs \(O_n(B^{-3q/4})\)
and the diagonal \(O_n(H^{-3})\), as before. The inequalities above
give the second case of \eqref{goalproducts}.

\begin{proof}[Proof of Theorem~\ref{six}]
Induct in \eqref{recur} from \(M_\varnothing\ll1\), using
\(N_j\asymp B^{s_j}/\log B\) and \eqref{goalproducts}. For proper
subsets we obtain \(M_I\ll_n B^{-\sigma_I}(\log B)^{|I|}\).
For the full set this gives
\[
 M_I\ll_n B^{-1-3\epsilon}+B^{-1-\epsilon}(\log B)^5
 \ll_n B^{-1-\epsilon/2}.
\]
For a nonzero square discriminant every \(A_j\) is at least \(1/2\)
for sufficiently large \(B\). Indeed \(|\disc(f)|\ll_n B^{2n-2}\)
and only \(O_n(1)\) primes of each scale can divide it. Thus the
nonnegative product of squares, with the majorant, bounds the desired
number on a good slice by \(O_n(B^{5-\epsilon/2})\).

If \(n>6\), at most \(O_n(B^{n-7})\) integral prefixes have
\(\Delta_*(\boldsymbol d)=0\) by the polynomial grid bound. For each,
take one prime set of scale \(B^{1/4}\) with no restriction on
\(\Delta_*\). Squaring its character average costs
\(O_n(B^{-1/4}\log B)\) on the diagonal. For distinct primes complete
at product \(\asymp B^{1/2}\), giving \(O_n(B^{-3/4})\) at zero by
Proposition~\ref{locbound} and rapid decay elsewhere. Majorization now
bounds the total from these prefixes by
\(O_n(B^{n-7}B^6 B^{-1/4}\log B)\). There are no such prefixes for
\(n=6\). The \(O_n(B^{n-6})\) good slices consequently give, including
the preceding error,
\[
 N_n(B)\ll_n B^{n-1-\epsilon/2}.
\]

For clarity, this square-discriminant count includes reducibles but
does not count every irreducible exception. A separable polynomial
has square discriminant precisely when \(G_f\le A_n\), by the sign of
the Vandermonde product. If an irreducible exception has \(G_f\not\le A_n\),
it cannot contain \(A_n\), since that would force \(S_n\).
The group estimate \eqref{residual} bounds
these remaining irreducibles by \(O_n(B^{n-1.017})\). Hence
\[
 E_n^\all(B)=I_n(B)+R_n(B)
 \le N_n(B)+O_n\!\left(B^{n-1.017}+B^{n-2}\log^2(2B)\right)
\]
by Lemma~\ref{red}. This proves the claim since
\(\epsilon/2=1/2{,}000{,}000\). None of the steps in this argument
requires \BL.
\end{proof}

\section{Quintics and the first large prime}\label{qstart}
In degree five the square sieve must be supplemented by information
on ramification. We first force a large ramified prime. We then move the
threshold for a triple root past \(B^2\) by translating nearby residue
classes to a common class. This gain absorbs the \(P^\eps\) loss in
the count of rational planes in Proposition~\ref{planes}. If all the
large ramified primes give two double roots, we instead use nine
simultaneous integrality conditions.

\begin{thm}[Quintic estimate]\label{qmain}
With \(\delta_5=10^{-200}\) one has
\[
 N_5(B)+E_5^\all(B)\ll B^{4-\delta_5}.
\]
\end{thm}
The reduction in Section~1.1 and Lemma~\ref{red} show it suffices to
count polynomials with group \(A_5\). Indeed a reducible polynomial of
nonzero square discriminant cannot have the full point stabilizer, which
contains odd permutations. Use
\[
 F=X^5+bX^4+cX^3+dX^2+eX+f,\quad z=(b,c,d,e,f),\qquad
 Y=\sqrt{\disc F}=I y,\quad y=\sqrt{|\disc K|},
\]
where \(K\) is the root field and \(I\) the index of the polynomial
order. Thus \(Y\ll B^4\). In Sections~\ref{qstart}--\ref{qend}, a
\emph{saving} or a \emph{discard} means an upper bound
\(O(B^{4-\delta})\) for a fixed positive \(\delta\), which may decrease
finitely many times. In particular an \(o(B^4)\) bound alone will not
suffice.

For each prime put \(i_\ell=\deg\gcd(\overline F,\overline F')\).
For \(\ell>5\) this is five minus the number of geometric roots
without multiplicities. In this range, if \(i_\ell=2\), write \(D\) for two double roots and \(T\) for a
triple root. These are geometric multiplicities. The two double roots
can be conjugate. A \emph{mark} is a prime and a monic squarefree
quadratic \(G\) with \(G^2\mid\overline F\), or a prime and a linear
\(G=X-t\) with \(G^3\mid\overline F\). Write \(\Lambda(\ell,G)\) for
the lattice of integral differences of degree at most four divisible
modulo \(\ell\) by the indicated power.

\subsection{Preliminary counts}
We recall three bounds used together with the grid estimate of Section~\ref{grids}.
\begin{enumerate}
\item The number of points of a rank-\(r\) lattice coset in a ball
of radius \(R\) is \(O_r(\prod_i(1+R/\lambda_i))\), for successive
minima \(\lambda_i\) in a fixed norm. Take a basis adapted to the
saturated flag of greedily chosen shortest independent vectors.
Reduce coordinate \(i\) modulo the least power of two strictly above
\(2R/\lambda_i\), allowing modulus one. Equal residues for two distinct
points would, after division of the difference by the modulus of its
last nonzero coordinate \(j\), give a vector shorter than \(\lambda_j\)
outside the previous span. We also use Minkowski's second theorem \cite{Cassels}.
\item In five variables a geometrically irreducible nonlinear hypersurface
of bounded degree has \(O(B^{3.6})\) integral points in the box,
uniformly in its coefficients. This is a case of Pila's
dimension estimate \cite[Theorem A]{Pila}. Here is a derivation
from the two-coordinate bound. Choose two bounded
integral directions so that the leading part is nonzero on the second
and a general parallel plane section is geometrically irreducible.
Bertini gives the open condition, and the reducible locus of homogeneous
forms of fixed degree is closed by projectivity of the multiplication
maps. Substitution and the grid bound therefore allow bounded directions,
completed to a bounded nonsingular integral matrix. Clear its bounded
inverse denominators. On \(O(B^3)\) ordinary slices use
Lemma~\ref{det} with \(A=1\), and on the \(O(B^2)\) exceptional slices
use \(O(B)\) by the constant nonzero leading coefficient. Lower-dimensional
sets of bounded degree satisfy the grid bound.
\item We need only the large-prime, codimension-two case of the
geometric sieve of Ekedahl and Bhargava \cite{Ek,B}. For a fixed closed
integral model \(Z\subset\A^d_\Z\) of generic codimension at least
two, the number of integral \(z\) of size \(O(R)\) reducing into \(Z\)
at some prime \(\ell>R\) is \(O_Z(R^{d-1})\). Here the constant may
also depend on the box enlargement. Choose coprime integral equations
\(P,Q\) vanishing on \(Z\), after inverting a fixed integer if needed.
Indeed, take a nonzero equation and then a linear combination avoiding
its finitely many irreducible factors. The empty generic locus is
immediate. A fixed unimodular change makes \(P\) have a nonzero
constant leading coefficient in the last variable, by taking its axis
in a primitive direction avoiding the leading form. Then
\(D=\operatorname{Res}_{z_d}(P,Q)\ne0\). The \(O_Z(R^{d-2})\)
bases with \(D=0\) allow \(O(R)\) final coordinates each. On any other
base, \(0<|D|\ll_Z R^{O_Z(1)}\) admits only \(O_Z(1)\) prime factors
above \(R\). Each such prime gives \(O_Z(1)\) residues for the final
coordinate from \(P\), hence \(O_Z(1)\) choices. Fixed bad primes only
affect bounded \(R\). All the loci used here are closures of explicit
root parametrizations. Substitution gives the required modular
inclusions outside a fixed finite set.
\end{enumerate}

We will also use the field estimate
\begin{equation}\label{fields}
 \#\{K:\operatorname{Gal}(K^{\rm nor}/\Q)=A_5,\ [K:\Q]=5,\
 Z\le y<2Z\}\ll_\rho Z^{1.99+\rho}\qquad(\rho>0).
\end{equation}
The count is up to \(\Q\)-isomorphism, with \(K^{\rm nor}\)
the normal closure. In Bhargava's quintic orbit parametrization
\cite{Bpara,Bquat}
every such maximal order occurs
among the irreducible non-\(S_5\) objects. With discriminant bound \(X\),
Shankar and Tsimerman \cite[(2) and (8)]{ST} bound the contribution
with \(a_{12}=0\) by \(O(X^{39/40})\) and the complementary non-\(S_5\)
contribution by \(O_\eps(X^{199/200+\eps})\) in their averaging region.
More precisely, the representation consists of four alternating
\(5\)-by-\(5\) integral matrices. Here \(a_{12}\) is the first
off-diagonal entry of the first matrix in the averaging region.
Equation (2) counts irreducible objects in the cusp. Equation (8)
bounds the non-\(S_5\) objects in its complement, including those
whose orders are maximal. These estimates precede the maximality
sieve. The weights are nonnegative, and each field contributes an
orbit with weight bounded below, since the stabilizer of its maximal
order is the automorphism group of the field. Summing over the
finitely many signatures and taking \(X=4Z^2\), \(\eps=\rho/2\)
gives \eqref{fields}.

\begin{prop}[Large primes]\label{force}
After a discard, some ramified prime exceeds \(B^{1.56}\).
Every prime \(\ell>B^{0.9995}\) with \(i_\ell\ge2\) exceeds
\(B^{1.56}\) and has \(i_\ell=2\).
\end{prop}
\begin{proof}
Tame inertia has index equal to the exponent in the field discriminant.
Its orbits refine the clusters with equal reductions. Thus that exponent
is \(0,2\) or \(4\) and at most \(i_\ell\), by evenness. The primes at
most five contribute a bounded factor to the field discriminant by the
local different bound \(e-1+e v_\ell(e)\) for ramification degree \(e\).
This follows by differentiating the Eisenstein polynomial over the
maximal unramified subextension, whose nonzero derivative terms at a
uniformizer have distinct valuations modulo \(e\).

\smallskip
\noindent\emph{Fourier estimates.}
Use the nonnegative weights
\[
 W_\ell=\sum_t\ind_{(X-t)^3\mid\overline F}
        +\sum_{\deg G=2,\ G\ {\rm monic}}\ind_{G^2\mid\overline F},
 \qquad V_\ell=\sum_t\ind_{\overline F=(X-t)^5}.
\]
They dominate the indicators of \(i_\ell\ge2\) and \(i_\ell=4\):
apart from a triple root, two or more lost roots require a repeated
quadratic factor defined over the residue field, allowing a conjugate
pair. Normalize the transform by \(\ell^{-5}\) with phase \(e_\ell(u(z))\),
viewing \(z\) as a polynomial of degree at most four.
We claim
\[
 \widehat W_\ell(0)=2\ell^{-2},\quad
 \widehat V_\ell(0)=\ell^{-4},\qquad
 |\widehat W_\ell(u)|\ll\ell^{-3},\quad
 |\widehat V_\ell(u)|\ll\ell^{-9/2}\quad (u\ne0).
\]
For a fixed monic divisor \(D\) of degree \(j\) write
\(F=D(X^{5-j}+v)\), \(\deg v<5-j\). Orthogonality gives zero
unless \(u(Dv)=0\) for every \(v\), and otherwise gives
\(\ell^{-j}e_\ell(u(DX^{5-j}-X^5))\). This proves both zero modes
by counting \(t\) and \(G\). For \(D=(X-t)^3\) both
\(u((X-t)^3)\) and \(u(X(X-t)^3)\) must vanish. These polynomials
in \(t\) of degree at most three cannot both vanish identically because their coefficients give \(u(1),\ldots,u(X^4)\) up to nonzero
binomial factors. Hence at most three \(t\)'s contribute.
For \(D=G^2\) the condition \(u(G^2)=0\) is a nonzero polynomial
of degree at most two in the two free coefficients. Otherwise
homogenizing and polarizing would annihilate all products of
quadratics, which span. This leaves \(O(\ell)\) terms. Finally
\(\widehat V_\ell(u)=\ell^{-5}\sum_t e_\ell(u((X-t)^5-X^5))\).
The coefficients of positive powers of \(t\) again detect every
coordinate of \(u\). The nonconstant phase has degree at most five,
less than \(\ell\), giving the stated bound by Weil's estimate
\cite{AW,CP}.

For a squarefree modulus \(r\) supported above five use either weight at
each prime and write \(D_r=\prod_{\ell\mid r}\ell^{\nu_\ell}\) with
\(\nu_\ell=2,4\) respectively. By the Chinese remainder theorem the
absolute transform of the product is at most
\[
 C^{\omega(r)}D_r^{-1}\big(\gcd(r,\operatorname{cont}u)/r\big)^{1/2}.
\]
For \(W_r=\prod_{\ell\mid r}W_\ell\) use also
\(C^{\omega(r)}r^{-3}\gcd(r,\operatorname{cont}u)\).
Here content is the coordinate gcd, zero for the zero vector.
Normalize counts by \(B^5\) until the end of the Fourier estimates.
Use a nonnegative Schwartz majorant of the box with transform supported
in \([-1/4,1/4]^5\), obtained by squaring a dilated inverse transform
of a smooth bump nonzero in integral. Poisson summation retains
\(\|u\|_\infty\le r/(4B)\) with bounded multipliers. For \(r\le B^{1.02}\)
the normalized bound is therefore \(O(C^{\omega(r)}/D_r)\), since the
\(O(B^{0.10})\) nonzero modes each gain \(O(B^{-1/2})\).

\smallskip
\noindent\emph{Crossing the box size.}
Fields with \(y\le B^{1.05}\) contribute a saving by \eqref{fields}.
Each has \(O(B(\log(2B))^4)\) possible generators by covering the
embeddings with dyadic boxes of multiplicative volume \(O(B)\) using
Mahler measure. Each box contains \(O(B)\) algebraic integers by the
norm packing in Lemma~\ref{imp}.

Let \(C_K\) be the product of ramified primes above five, \(A_K\)
the subproduct above \(B^{.01}\). If \(C_K\le B^{1.02}\), take the
actual tame exponents. The square \(D_r\gg B^{2.10}\) determines the
weights, so summation costs \(O_\eps(B^{-1.05+\eps})\) in normalized
counts. If \(C_K>B^{1.02}\) but \(A_K\le B\), adjoin primes to \(A_K\)
until the product first exceeds \(B^{1.01}\). It is at most \(B^{1.02}\).
Summing the \(W_r\) estimate costs \(O_\eps(B^{-1.01+\eps})\).

Hence \(A_K>B\). If all its primes are at most \(B\), choose a divisor
\(q>B\) minimal for divisibility. Its number of prime factors is bounded.
We record a square sieve for \(W_r\) for a divisor \(r\) of \(q\),
also applicable to a single prime \(r\). Multiply the weight by four
times the square of the mean of the discriminant characters at primes
in \([L,2L]\) not dividing \(r\), with \(L\) a fixed power of \(B\) or
between fixed positive powers. This majorizes the original weight on
nonzero squares since \(O(1)\) such primes divide the discriminant.
Write \(J\) for the number of auxiliary primes. The prime number
theorem gives \(J\gg L/\log B\), as \(r\) has boundedly many prime
factors. Expanding \(4J^{-2}(\sum_{\ell}\chi_\ell(\disc F))^2\),
the diagonal costs \(O((\log B)/L)\) times the original upper bound.
For distinct auxiliary primes \(\ell_1,\ell_2\), write \(T_\ell(u)\)
for the normalized transform of \(\chi_\ell(\disc F)\).
Pellet's identity, including zero on repeated roots, gives
\[
 \ell^5 T_\ell(0)=-\sum_{\deg F=5,\ F\ {\rm monic}}\mu_\ell(F)=0,
 \qquad
 \sum_{F\ {\rm monic}}\mu_\ell(F)T^{\deg F}
 =\prod_{\pi\ {\rm monic\ irred.}}(1-T^{\deg\pi})=1-\ell T .
\]
The last identity inverts the series counting all monic polynomials.
Thus the zero mode vanishes. Poisson summation modulo
\(r\ell_1\ell_2\) and the Chinese remainder theorem bound the
normalized off-diagonal contribution per pair by a constant times
\[
 \sum_{0<\|u\|_\infty\le R}
 |\widehat W_r(cu)T_{\ell_1}(c_1u)T_{\ell_2}(c_2u)|,\qquad
 R=rL^2/B ,
\]
where the \(c,c_i\) are units in the respective rings. The support
factor \(1/4\) absorbs \(\ell_1\ell_2/L^2\). Parseval gives
\(\sum_{v\bmod\ell}|T_\ell(v)|^2\le1\), so either the pointwise
bound one or Cauchy--Schwarz with residue multiplicity applies.
The pair average has bounded total coefficient mass.

For \(q\le B^{1.23}\) take \(r=q,\ L=B^{.001}\). The same argument
works for any single prime in \([B^{.9995},B^{1.23}]\), an enlargement
needed to save a power. For \(Q\le r<2Q\) the total nonzero cost is
\[
 \ll Q^{-2}(2QL^2/B)^6\ll B^{-1.068},
\]
by the five-dimensional grid count and the content bound \(R\).
If \(R<1\) there are no such terms. The diagonal uses the estimate
with \(L=1\) for the nonzero modes and \(O(1/Q)\) at zero, both
multiplied by \(O((\log B)/L)\) with the original \(L\). This saves
a power even at \(Q\asymp B^{.9995}\).

For \(q>B^{1.23}\) drop its least prime, leaving \(r\le B\).
If \(q\) has two primes then \(r>B^{.615}\) is prime. Otherwise
\(r\ge q^{2/3}>B^{.82}\) and all its prime factors exceed \(B^{.23}\)
by minimality. Count possible \(r\) without multiplicity from \(q\).
On a dyadic range of size \(Q\) take \(L=B^{1.001}/Q\). Now
\(R\le 2B^{1.002}/Q\) is below every prime of \(r\), so the \(W_r\)
transform costs \(O(Q^{-3})\) at nonzero frequencies. Cauchy--Schwarz
and Parseval bound the sum of the two auxiliary absolute transform
products by \(O((1+R/L)^5)=O(B^{.005})\), by residue multiplicity
including the invertible local dilations. Summation over \(r\) costs
\(O(Q^{-2}B^{.005})\), and the diagonal costs \(O((\log B)/(QL))\).
This forces a ramified prime above \(B\).

\smallskip
\noindent\emph{The rest of the interval.}
For a prime \(\ell\asymp P\) with \(B^{1.23}<\ell\le B^{1.56}\)
we have \(|\widehat W_\ell(u)|\ll\ell^{-7/2}\) outside fixed cones of
dimension at most four, with every four-dimensional component nonlinear
and geometrically irreducible. To see this, write \(H_j\) for binary
forms of degree \(j\) in \(X,Z\). For triples exclude the union of
annihilators of \(L^3H_1\) for linear \(L\) up to scale. This is
the image of the incidence in \(\PP^1\times H_4^\vee\), closed by
proper projection. The fibers over \([L]\) are vector spaces of
dimension three, with constant-rank defining equations. Hence the
incidence is a geometrically irreducible vector bundle of dimension
four and its image is geometrically irreducible of dimension at most
four. It contains evaluation at every projective point (take \(L\)
vanishing there). Five distinct evaluations are independent by
interpolation, so the cone is nonlinear. Outside it the entire
triple-root transform is zero. For the quadratic part the sum is
\[
 \ell^{-4}\sum_{G\ {\rm monic},\ \deg G=2,\ u(G^2)=0}
 e_\ell\big(u(XG^2-X^5)\big).
\]
If the phase polynomial is constant \(c_*\) on a curve component,
extend \(u\) to \(H_5\) by prescribing \(-c_*\) on \(X^5\) and
\(u\) on \(ZH_4\). Write \(\widetilde u\) for the extension. The conics on binary
quadratics given by \(\widetilde u(ZG^2),\widetilde u(XG^2)\) share
a component. We claim that \(\widetilde u\) kills \(L^2H_3\) for
some nonzero linear form \(L\). For dependent conics polarization
gives the stronger conclusion that it kills \(LH_4\). Otherwise the
common component is a pencil \(\langle A,B_1\rangle\) of quadratics.
If they are coprime then \(A^2,AB_1,B_1^2\) multiplied by \(X,Z\)
give six independent quintics. Indeed reducing a linear relation
modulo \(A\) forces the coefficient of \(B_1^2\) to vanish, and
likewise modulo \(B_1\). Polarization would then force
\(\widetilde u=0\). Hence the pencil equals \(LH_1\), proving
the claim. Restriction to \(ZH_4\) puts \(u\) in the union of the
annihilators of \(L^2H_2\). The same incidence proof gives a closed
geometrically irreducible cone of dimension at most \(1+(5-3)=3\).
Thus the preceding triple-root cone is the only possible
four-dimensional component. Off these cones the Weil bound
on the normalized conic or lines gives \(O(\sqrt{\ell})\) for the sum
before normalization. Pole orders are at most four, singular and
missing points cost \(O(1)\), and conjugate lines contribute at most
their intersection.

Complete with radius \(R=2P/B\). The zero terms cost \(O(P^{-1})\).
There are \(O(R^{3.6})\) integral vectors on the characteristic-zero
cones by the preliminary bounds. Choose fixed integral equations
for their union over \(\Q\). After excluding finitely many primes,
they vanish on both modular incidences. This follows by substituting a kernel basis
on each of finitely many nonzero-minor charts and clearing denominators.
For an integral \(u\) off the cones, at least one value is a nonzero
integer of size \(O((1+R)^C)\). The product of all candidate primes
divides it, so their number is \(O(\log(2R)/\log P)=O(1)\).
Vectors on the cones use \(O(P)\) primes at \(O(P^{-3})\) each,
the off-cone exceptional reductions use \(O(1)\) primes at the same
cost and the other reductions use \(O(P^{-7/2})\) each. Thus the
nonzero terms together cost
\[
 \ll P^{-2}R^{3.6}+P^{-3}R^5+P^{-5/2}R^5\ll B^{-1.09}.
\]
This ends the normalized estimates.

Finally let \(D_0(T)=\disc_X(F-f+T)\) and
\(\mathcal R=\operatorname{Res}_T(D_0,D_0')\).
The polynomial \(D_0\) is quartic with leading coefficient \(5^5\).
By its product over critical points, \(\mathcal R=0\) is precisely the
projection to the first four coefficients of the two collision loci
\(G^2L\) and \(L^3U\) with \(G,U\) monic quadratic and \(L\) monic
linear. It is proper by \(X^5-X\). Each projected closure is irreducible
and has dimension at most three, and contains the spanning projections
of the translated fifth powers. Its cylinder therefore costs \(O(B^{3.6})\).
Off these cylinders each prime above \(B\) with \(i_\ell\ge2\) divides
\(\mathcal R\) by Sylvester corank. There are \(O(1)\) choices per
base and \(O(1)\) lifts of \(f\) by \(D_0(f)\equiv0\bmod\ell\).
For \(i_\ell\ge3\) the base lies modulo \(\ell\) on a locus of dimension
at most two by parametrizing at most two distinct roots. The geometric
sieve costs \(O(B^3)\) bases. This proves the proposition.
\end{proof}

\section{Short differences and translated triple roots}\label{translate}

\begin{lem}[Short marks]\label{short}
Fix \(c_0=10^{-6}\). Discard the inputs with any mark at
\(\ell>B^{1.56}\) whose lattice has a nonzero vector of maximum norm
at most \(B^{1-c_0}\). Thereafter a list of \(O(B^{4-\gamma})\)
such marks costs \(O(B^{4-\gamma+5c_0})\), a saving if \(\gamma>5c_0\).
\end{lem}
\begin{proof}
The total number of separable incidences in the doubled box is \(O(B^4)\)
by the geometric sieve on the locus of at most three distinct roots.
Each nonzero discriminant has only boundedly many prime factors
\(>B^{1.56}\), and a polynomial of degree five admits boundedly many
marks at each prime. Put
\(H_0=B^{1-c_0},\ b_0=c_0/50,\ K_0=B^{1-b_0}\).
For each mark prescribe boundedly many lattice directions \(v\) of size
\(O(K_0)\). Along any such direction for which
\(\disc_X(F+Tv)\) is nonsquare in \(\C(T)\) we obtain a saving.
Indeed partition cosets along \(\Z v\) into blocks of length
\(L=\lfloor B^{b_0/2}\rfloor\). Those meeting the box are inside the
doubled box and use \(\gg L\) separable incidences each. The discriminant
on the block has bounded degree and polynomial height. Write it as
\(aUV^2\) with \(U\) primitive squarefree of positive degree and integral
factors of polynomial height by Mahler measure. At primes of size
\(L^{1/4}\) omit those dividing \(2a\,\lc(U)\lc(V)\disc U\), only
\(O(1)\) of them. The character mean is \(O(L^{-1/8})\) by Weil.
The squared prime average majorizes nonzero squares up to a factor four.
The diagonal costs \(O(L^{3/4}\log L)\) per block and the distinct
pairs \(O(L^{3/4}+L^{1/2})\) by complete periods and the remainder.
This gives \(O(L^{4/5})\) per block.

If there are two independent directions \(v_1,v_2\) of length at most
\(K_0\), a bounded list \(v_1+jv_2\) suffices at every irreducible
\(F\). Indeed \([F:v_1:v_2]\) homogenized to degree five gives a
base-point-free map because irreducibility excludes any common finite root,
and \(F\) is nonzero at infinity. A line image would give a constant
linear relation between the three forms. The coefficient of \(X^5\)
kills the coefficient of \(F\), and \(v_1,v_2\) are independent.
The degree of the map times the plane degree is five, hence the map
is birational. Here is the characteristic-zero reflexivity argument
\cite{Kleiman}. On the smooth image locus use a local lift \(P(t)\)
and tangent covector \(L(t)\). The tangent map is nonconstant since
the image is nonlinear, hence generically separable. In coordinates
\((t,f(t))\) its nonzero differential means \(f''(t)\ne0\), giving
contact exactly two. Differentiating \(L P=L P'=0\) gives \(L'P=0\).
At a general smooth dual point this determines the original point
as the common kernel of \(L,L'\). It also excludes a line as dual
image, so tangents through any fixed singular point form a proper
subset. Avoiding those points and the finitely many exceptional
parameters leaves a unique simple tangency, with transverse remaining
intersections. The dual meets the chart of lines \([1:s:t]\).
At the corresponding double root the differential of the discriminant
is a nonzero multiple of evaluation, by factoring off a quadratic
with the other roots simple. At least one of \(v_1,v_2\) is nonzero
there by base-point-freeness and the root equation. Thus the dual
appears with multiplicity one. A general line through the origin intersects it
transversely away from the other components since the origin is off
the discriminant. Substitute \((T,jT)\) in the product of the distinct
factors. Its leading coefficient and discriminant in \(T\) exclude only
boundedly many slopes, by separability and bounded degree.

Otherwise a shortest \(v\) of size at most \(H_0\) is primitive and all
vectors up to \(K_0\) are collinear. It has degree four, since \(Xv\)
would otherwise give a second direction. Take the product of the leading
coefficients, discriminants and pairwise resultants of its distinct
primitive irreducible factors. If \(\ell\) divides this nonzero integer,
\(v\) determines boundedly many marks. Indeed the integer has
size \(B^{O(1)}\), and \(v\) stays nonzero modulo every possible
prime, so its marked divisors have boundedly many choices. At dyadic size \(Q\) there are
\(O(Q^4)\) possible \(v\), by the repeated-root hypersurface or the
geometric sieve on binary quartics with at most two distinct roots.
For the latter assertion, homogenize to degree four. A marked
square of a quadratic or cube of a linear form leaves at most two
distinct projective roots, even if a leading coefficient vanishes.
The affine cone on this locus has dimension at most three in the
five coefficients.
A cube of side \(K_0/2\) contains \(O(K_0/Q)\) members of the coset.
The total is \(O((B/K_0)^5 K_0 H_0^3)\), a saving.

For other primes let \(J_0\) be the product of the distinct factors of
multiplicity at least the marked exponent \(e_0\). Good reduction gives
\(G\mid\overline J_0\), so \(J_0^{e_0}\) is a lattice vector of size
\(O(H_0)\). Multiplication by \(X\) forces its degree to be four.
Thus \(v=\pm J_0^2\) with \(J_0\) quadratic of height \(O(H_0^{1/2})\).
For the nonsquare pencil use the block estimate above. For the
other case consider the locus over \(\C\) of pairs with \(F\) monic
of degree five, \(J_0\) squarefree of degree two, \(\gcd(F,J_0)=1\)
and the pencil discriminant square. These open degree and coprimality
conditions hold at our inputs by construction and irreducibility
over \(\Q\). Reversing the sign of the direction only replaces \(T\)
by \(-T\). Now the map \(-F/J_0^2\) has poles
of orders \(2,2,1\). Riemann--Hurwitz leaves six finite ramification
units, and every branch value uses at least two since its discriminant
multiplicity is the sum of the local ramification orders. There are at
most three finite branch values. For fixed values only finitely many
covers occur up to source isomorphism, by the finite monodromy choices
on the punctured sphere and unique completion. Specifying the simple
pole at infinity leaves two affine parameters, and fixing \(J_0\)
specifies all three poles. Indeed an affine change sending
the other two distinct poles to specified points has at most two
choices with their order unspecified. Thus at most three branch
parameters and two pole positions vary. The coefficient of \(X\) in the expansion of \(-F/J_0^2\) at infinity
is \(-1/\lc(J_0)^2\), determining \(\lc(J_0)\) up to sign, and
then \(F\) is fixed. Hence the pair locus has dimension at most five,
with fiber dimension \(u\le3\) over \(J_0\). It is constructible of
bounded complexity by equating the discriminant to a square.
The stratum of quadratics with fiber dimension \(u\) has dimension
at most \(\min(3,5-u)\). Apply the grid bound first to this stratum
and then to each fiber. Since \(H_0^{1/2}\le B\), the result is
\[
 \ll (H_0^{1/2})^{\min(3,5-u)}B^u
 \le B^3 H_0=B^{4-c_0}\qquad(0\le u\le3).
\]
Finally, for a prescribed sparse list assume \(5c_0<\gamma\). After
the first discard, packing gives \(O(B^{5c_0})\) inputs per mark.
\end{proof}

\begin{prop}[Translation of nearby triples]\label{boost}
Put \(\tau=1/25000\). After a discard, every \(T\) prime above \(B\)
exceeds \(B^{2+\tau}\).
\end{prop}
\begin{proof}
By Proposition~\ref{force}, we may assume \(q>B^{1.56}\).
Below \(B^{1.999}\) there are \(O(B^{3.998})\) possible pairs
\((q,t)\), so Lemma~\ref{short} applies. The inputs with
\(|b|<B^{.999}\) cost \(O(B^{3.999})\) since the last coefficient has
bounded multiplicity over the other four. Set \(K_0=\lfloor B^{.005}\rfloor\)
and consider
\[
 B^{1.999}\le q\le B^{2+\tau}.
\]
At each \(q\) divide the integer representatives of \(t\bmod q\)
into intervals of length \(K_0\) with left endpoints \(t_0\). Call a
residue occupied if there is a remaining \(F\) with a triple root there.

Suppose five occupied residues \(t_i=t_0+j_i\) in one interval have
pairwise distances at least \(K_0^{19/20}\). Choose a corresponding
\(F_i\) for each. All \(F_i(X+j_i)\) are divisible by
\((X-t_0)^3\bmod q\). They are linearly independent over \(\Q\).
Indeed, in coefficient norm on polynomials in \(u\) of degree at most
five,
\[
 \frac{F_i(K_0u+j_i)}{b_i K_0^4}
  =(u+j_i/K_0)^4+
 O\!\left(\frac{K_0}{B^{.999}}+\frac{B^{.001}}{K_0}\right).
\]
The determinant in columns \(1,u,\ldots,u^4\) of the five leading
terms has absolute value a fixed positive multiple of the Vandermonde
product, at least a constant times \(K_0^{-10/20}\). The error is
\(O(B^{-.004})=o(K_0^{-1/2})\). Undoing the nonzero row scalings and
the common variable change proves independence.

As all five translated polynomials are monic, subtracting the first
from the others now supplies four independent integral differences
of degree at most four and norm \(O(BK_0^4)\). Let \(u_0\) be the
primitive normal to their span in \(\Z^5\). The lattice
\(u_0^\perp\cap\Z^5\) has covolume \(|u_0|_2\) and maps onto the
four-dimensional hyperplane modulo \(q\) by primitivity. Its intersection
with the inverse image of
\((X-t_0)^3\langle1,X\rangle\) has index at least \(q^2\).
Index \(q^3\) is impossible since the volume of the four differences
is \(O(B^4K_0^{16})=o(q^3)\). Thus
\[
 \|u_0\|_\infty\ll B^4K_0^{16}/q^2\ll B^{.082},
 \qquad u_0((X-t_0)^3)=u_0(X(X-t_0)^3)=0\bmod q .
\]
At least one equation in \(t_0\) is nonzero, since translated cubes
and their \(X\)-multiples span and \(u_0\) is primitive. Each \(q,u_0\)
therefore gives at most three left endpoints. Including all residues
in these intervals costs \(O(B^{2+\tau+5(.082)}K_0)\) marks.

In every other interval a maximal separated set has at most four
members, so at most \(O(K_0^{19/20})\) residues are occupied. Summing
over intervals and primes costs
\[
 O(B^{4+2\tau}K_0^{-1/20})=O(B^{4-.00017}).
\]
Both lists save a power in the number of marks. Apply Lemma~\ref{short}
to their union. The choice of the list by occupancy causes no circularity,
since the bound after the short-vector omission is pointwise per mark.
\end{proof}

\section{Quantitative cutoffs}\label{cutoffs}
Take the surviving inputs of Proposition~\ref{force} and discard short
marks by Lemma~\ref{short}. Its threshold \(B^{.999999}\) includes
all directions of size at most \(B^{.99}\) needed below. Fix one witnessing ramified
prime above \(B^{1.56}\) for each input. We need two properties of
lattice lines. The first limits the number of points on a line and the second supplies suitable directions.

\subsection{A bound on each line}
For any nonzero integral direction \(v\) of degree at most four and
size at most \(B^{.99}\), a line missing both complex collision loci
contains \(O(1)\) surviving points. Indeed the size-eight minors of
the nine-row Sylvester matrix of \(F+Tv\) and its derivative have no
common complex zero. A univariate B\'ezout identity of bounded degree
therefore yields a nonzero integer of size \(B^{O(1)}\) in their ideal,
by clearing a linear system by minors, starting at a point in the box.
There are \(O(1)\) witnessing primes dividing this integer. The minors
cannot all vanish identically modulo a witness. Otherwise divide the
pencil by its fixed gcd over that field. The moving pencil has separable
nonconstant ratio of degree at most five, so its general member is
squarefree and avoids the fixed roots. The fixed gcd would have to
contain the entire marked power since the witnessing member has
\(i_\ell=2\). This contradicts the short-mark omission. One nonzero
minor bounds the number of residues of \(T\), and the prime exceeds
the length of the relevant parameter interval for large \(B\).
For a nonprimitive direction one may divide by its content for the
line bound. For each fixed \(v\) the exceptional lines together meet
\(O(B^{3.6})\) points in our box, uniformly in \(v\). Each union lies
in a collision locus plus \(\C v\), whose closure is irreducible of
dimension at most four and contains all translated fifth powers.

If \(0\ne w\) has degree at most three there is a bounded list
\((1+jX)w\) giving a good line at every irreducible input. In fact
for \(R=F/w\) the repeated-root parameters of \(F+(s+tX)w\) lie on
\[
 (s,t)=(xR'(x)-R(x),-R'(x)).
\]
The derivative \((x,-1)R''(x)\) is generically nonzero, and the tangent
recovers \(x\). Triple roots force \(R''(x)=0\), and distinct double
roots with nonzero parameter derivatives force a singularity. There
are only boundedly many such parameter pairs, none the origin. Choose
more slopes than this bound. On a congruence coset preserved by a
good direction of size \(U\ll B^{.99}\) with the above size restriction,
counting the occupied lines gains \(O(U/B)\) over the count in the
doubled box, since each line supplies \(\gg B/U\) points there.

\begin{lem}[Quantitative real-place estimate]\label{real}
Let \(P\) be a fixed nonzero real polynomial in five variables of
degree \(d_0\ge1\). For \(0<\kappa\le1/4\) and fixed \(C_0>0\),
the surviving inputs with \(|P(z/B)|\le C_0 B^{-\kappa}\) number
\[
 O_{P,C_0,\kappa}\bigl(B^{4-\kappa/(2\cdot5^{d_0})}\bigr).
\]
For larger fixed \(\kappa\) use \(1/4\) in the saving.
\end{lem}
\begin{proof}
Induct on degree, the constant case being immediate.
Put \(a=\kappa/5,\ r=B^{-2a},\ V=B^{a/2}\). Here \(a\le1/20\).
Choose a nonzero partial derivative of \(P\). If it is constant
then the small-gradient set is empty for large \(B\). Otherwise
induction with threshold \(B^{-a}\) bounds the set
\(|\nabla P|<B^{-a}\) with saving at least
\(a/(2\cdot5^{d_0-1})=\kappa/(2\cdot5^{d_0})\). Use disjoint
grid cubes of side \(r\) in normalized coordinates. Only \(O_P(r^{-4})\)
meet the remaining set. To see this, at a point in each occupied cube
choose a largest partial derivative. In the entire fixed multiple of
the cube its absolute value is at least half its initial size for large
\(B\), and the other partials are at most three times it. On every
line in that coordinate over a sufficiently small transverse disk of
radius \(c r\) about the point, the polynomial has a root within
\(O(r)\) of the point by the intermediate value theorem, since
\(B^{-\kappa+a}=o(r)\). Integrating the number of such disks over
the transverse base proves the assertion. Almost every such line
has at most \(\deg P\) roots, and enlarged cubes have bounded overlap.

In one cube let \(\nu\) be the unit gradient at the selected point.
Taylor's formula confines the set to a slab of half-width
\(O_P(w)\) normal to \(\nu\), where
\(w=B^a(B^{-\kappa}+r^2)\). By pigeonholing dot products of vectors
in \([0,V]^5\) choose a primitive integral \(v\ne0\) with
\(\|v\|_\infty\le V\) and \(|\nu\cdot v|\ll V^{-4}\).
All the bad lines for all possible choices together cost
\(O(V^5 B^{3.6})\). On a good occupied line insert
\(\gg Br/|v|_2\) lattice points by taking consecutive steps.
These points are in an enlarged cube and slab of width
\(O_P(w+r|\nu\cdot v|/|v|_2)\). Counting by disjoint unit cubes in
the original lattice adds \(O(1/B)\) to the normalized width.
Parallel lattice lines give disjoint sets of inserted points. Their
total is at most
\(O_P(B^5r^4(w+r|\nu\cdot v|/|v|_2+B^{-1}))\)
by the volume of the enlarged slab. Divide by \(Br/|v|_2\) to
bound the number of occupied lines. Each contains \(O(1)\) original
survivors, so their contribution per cube is
\[
 \ll_P B^4r^4\left(Vw/r+V^{-4}+V/(Br)\right).
\]
The three terms are \(O(B^{-a/2}), O(B^{-2a})\) and
\(O(B^{-1+5a/2})\), respectively. Multiplying by \(O_P(r^{-4})\)
leaves saving \(a/2\). Bad lines cost \(O(B^{3.6+5a/2})\) in total
and also meet this bound. This closes the induction.
\end{proof}

Write \(\Delta(a,z)\) for the binary quintic discriminant with leading
coefficient \(a\). Its specialization
\[
 \Delta(0,z)=b^2\disc(bX^4+cX^3+dX^2+eX+f)
\]
is nonzero as a polynomial by the product formula. For any fixed
polynomial \(Q\), uniformly on a bounded box,
\[
 Q(B^{-1},w)=Q(0,w)+O_Q(B^{-1}).
\]
If \(Y<B^{4-\beta}\) then
\(\Delta(B^{-1},z/B)=B^{-8}Y^2<B^{-2\beta}\), hence
\(|\Delta(0,z/B)|\ll B^{-2\beta}\) for \(2\beta<1\).
Apply Lemma~\ref{real} to this fixed specialization, using
\(\kappa=\beta\) for \(0<\beta\le10^{-9}\). We may therefore
assume \(Y\ge B^{4-\beta}\).

\begin{lem}[Small-prime part]\label{small}
For every fixed sufficiently small \(\beta>0\) we may also suppose
\[
 m=\prod_{\ell\le B}\ell^{v_\ell(Y)}\le B^\beta
\]
after a discard.
\end{lem}
\begin{proof}
We give the estimates before choosing the small auxiliary exponent.
For a squarefree \(h\le B\) take a \(D\) mark at every prime of \(h\).
There are at most \(h^2\) choices of quadratics, with difference lattice
of determinant \(h^4\). A direction of size \(O(h^{4/5})\) exists
by pigeonholing. Good lines cost \(O(B^4h^{-6/5})\) by the line gain
on the complete residue count. For bad lines use the nonlinear cylinder
bound on each of at most \(h^3\) classes modulo \(h\), counted with
their choices of factors. Translating and rescaling preserves degree
and nonlinearity, so the extra cost is \(O(B^{3.6}h^{-.6})\).
For single primes we need this only up to \(B^{.9995}\), by
Proposition~\ref{force}. Summation thus costs \(O(B^{4-.0002})\).
For products up to \(B^{1/2}\) it costs \(O(B^{3.8})\).

For \(T\) marks the determinant is \(h^3\) and there are at most \(h\)
choices. In degree at most three choose a difference of size \(O(h^{3/4})\)
and use the bounded list of good directions. This costs \(O(B^4h^{-5/4})\).
For a product of primes with \(i_\ell\ge3\) use the projected locus of
dimension at most two and the bounded number of constants. The count
is \(O(B^4 C^{\omega(h)}h^{-2})\). These classifications may omit
the fixed primes at most five when counting the radical.

If \(i_\ell=1\) and \(\ell\mid Y\), there is a unique double root
\(t\), rational modulo \(\ell\), with
\begin{equation}\label{weak}
 F(t)=0\bmod h^2,\qquad F'(t)=0\bmod h,\qquad h=\ell .
\end{equation}
At two, every multiple root occurs in the gcd with multiplicity
at least two, so \(i_2=1\) is impossible. At an odd prime a gcd of
degree one forces exactly one double root and no other repeated
root. Hensel factorization splits off a quadratic \(X^2+uX+v\) after translating the root
to zero. The discriminant product formula gives \(\ell^2\mid u^2-4v\)
and \(\ell\mid u\), hence \(\ell^2\mid v\). For any \(h\) the condition
depends only on \(t\bmod h\), by Taylor expansion. The determinant is
\(h^3\) using the constant and linear coordinates. Thus for \(h\le B^{1/2}\)
the argument for \(T\) gives \(O(B^4h^{-5/4})\) by completing modulo
\(h^2\), without requiring squarefreeness.

For a single prime \(\ell\le B\) let \(L_t\) be the first minimum of
the lattice of linear forms vanishing at \(t\bmod\ell\). Choose independent
forms \(L_1,L_2\) of lengths \(O(L_t), O(\ell/L_t)\).
Homogenize the differences to binary quartics. With \(H_j\) the
space of binary forms of degree \(j\) over \(\Q\), we have
\[
 L_1^2 H_2+L_1 L_2 H_2=L_1 H_3 .
\]
Both products with quadratic monomials satisfy \eqref{weak} for the
homogeneous difference conditions, since each linear form vanishes
at \((t,1)\) modulo \(\ell\). They supply four independent vectors of
size \(O(\ell)\), as \(L_t^2\ll\ell\). Choose a quadratic monomial
not divisible by \(L_1\). Its product with \(L_2^2\) supplies a fifth
vector of size \(O(\ell^2/L_t^2)\). By the minima bound and
Minkowski the doubled count is
\[
 \ll (B^5/\ell^3)(1+\ell^2/(BL_t^2)).
\]
There are \(O(U^2)\) residues with \(L_t\le U<\ell\) by counting forms.
Thus \(\sum_t L_t^{-2}\ll\log(2\ell)\), and the good-line gain gives
\(O(B^4\ell^{-5/4}\log(2\ell))\) in total.

\smallskip
\noindent\emph{Quantifying the powers.}
Let \(d=\deg\mathcal R\) and choose \(D=3d\).
For a small fixed \(\lambda>0\), the single-prime sums just obtained
discard all \(\ell\mid m\) above \(B^\lambda\). If one of the four
types has radical at least \(B^\lambda\), form a subproduct
\(B^\lambda\le h\le B^{2\lambda}\) by stopping at the first crossing.
The product estimates, summed over all such \(h\), give a saving.
We may assume \(\operatorname{rad}(m)\le30 B^{4\lambda}\).

For each \(\ell\mid m\) put \(j_\ell=\lfloor v_\ell(Y)/(2D)\rfloor\).
If \(j_\ell>0\), then either \(\ell^{Dj_\ell}\mid\mathcal R\), or
\eqref{weak} holds for \(h=\ell^{Dj_\ell}\). Indeed, writing
\(u=Dj_\ell\), we have \(v_\ell(D_0(f))\ge4u\), so if the resultant
is not divisible by \(\ell^u\), then \(v_\ell(D_0'(f))<u\).
Hensel gives a simple root \(f_*\) of \(D_0\) at distance divisible
by \(\ell^{2u}\) from \(f\). The corresponding polynomial has exactly
one double root by the critical-value formula. It belongs to \(\Z_\ell\)
by uniqueness and monicity. Reduction gives \eqref{weak}.

Split \(\prod\ell^{j_\ell}\) between these two alternatives. If either
part exceeds \(B^\lambda\), take a divisor \(s\) between \(B^\lambda\)
and \(B^{2\lambda}\) using individual prime factors. In the weak case
use \eqref{weak} at \(h=s\) by Chinese remaindering. In the other case
\(s^D\mid\mathcal R\). Choose a fixed primitive integral direction on
which the leading form of \(\mathcal R\) is a nonzero integer \(A\)
and complete to a unimodular basis. On each line the resulting
degree-\(d\) polynomial has leading coefficient \(A\). Modulo
\(\ell^j\) its roots lie in at most \(d\) classes modulo
\(\ell^{\max(0,\lceil(j-v_\ell(A))/d\rceil)}\), by factoring over
\(\overline{\Q}_\ell\) and using the ultrametric inequality.
Thus the proportion of residue classes modulo \(s^D\) is
\(O_A(d^{\omega(s)}s^{-3})\). Since \(s^D\le B\) for small \(\lambda\),
complete residues and the bounded number of constants give a saving
after summing over \(s\). In the absence of either crossing,
\(m\le(30 B^{6\lambda})^{2D}\). Taking \(0<\lambda<\beta/(24D)\)
proves the lemma.
\end{proof}

\section{Removing primes of the index}\label{idx}
Fix a sufficiently small \(\beta>0\), always at most \(10^{-9}\).
We work with \(m\le B^\beta,\ Y\ge B^{4-\beta}\). We first bound the number
of generators in a fixed quintic field and then count the possible
index divisors by successive minima.

\begin{lem}\label{indexlem}
After a discard \(y>B^{2.01}\) and no prime above \(B\) divides \(I\).
\end{lem}
\begin{proof}
Let \(R_i\) be the decreasing rearrangement of the maxima of one
and the absolute values of the conjugates of a generator. Then
\[
 B^{4-\beta}\le Y\ll\prod_i R_i^{5-i}
       =(\prod_iR_i)^4/\prod_iR_i^{i-1},\qquad \prod_iR_i\ll B.
\]
Thus \(R_2\ll B^\beta\) and \(R_1\gg B^{1-\beta}\). Group generators
by the one large real embedding, dividing only that coordinate by \(B\)
in Minkowski space. Their scaled norms are \(O(B^\beta)\).

If the rational span of these generators and 1 has dimension two,
write them as \(a+b_0\gamma\) with \(\gamma\) primitive modulo
\(\Z\) in the corresponding integral lattice. Then \(|b_0|^{10}\mid I\)
by the Vandermonde formula, so \(|b_0|^{10}\mid m\) since \(Y\ll B^4\).
There are \(O(B^\beta)\) possible translations for each \(b_0\) by a
small embedding. Otherwise products of at most two generators, including
1, span the field. Indeed take three independent elements from the list
with 1. Every triple of embedding rows is independent by transitivity
of \(A_5\) on triples and full column rank. To isolate any row over
the normal closure multiply two linear forms killing respectively
two disjoint pairs of the other rows.

Among \(N\) generators in this group two have nonzero difference
\(\gamma\) of scaled norm at most \(R=C B^\beta N^{-1/5}\).
If \(R\ge1\) use \(N\ll B^{5\beta}\). Otherwise \(\gamma\) is not
an integer and generates the prime-degree field. Extend
\(1,\gamma,\gamma^2\) to a basis by two of the indicated products.
The embedding determinant is at least \(y\) in modulus by integrality.
Taking \(R,R^2\) out of the two columns leaves at most \(O(B^2)\)
from the large row in each product of the expansion, with at most
\(O(B^{4\beta})\) additional loss from the two new columns.
Thus \(y\ll B^{2+4\beta}R^3\), giving in every case
\[
 N\ll B^{12\beta}\big(1+(B^2/y)^{5/3}\big).
\]
Sum \eqref{fields} dyadically up to \(B^{2.01}\) with
\(\rho=10^{-5}\). Both powers of \(Z\) increase and
\(2.01(1.99+\rho)+12\beta<4\), as required.

\smallskip
\noindent\emph{The possible index prime.}
We have proved the first assertion. Now \(I\ll B^{1.99}\).
If a prime \(r>B\) divides \(I\), it occurs once.
At each ramified prime above \(B\) the exponent in \(y\) is one by
Proposition~\ref{force}. Two such primes and the extra index factor
would give \(Y>B^{2(1.56)+1}\), exceeding the bound for \(Y\)
for large \(B\). This counts the index factor even if it also ramifies. Thus
\begin{equation}\label{idxform}
 Y=mpr,\qquad B<r\ll B^{1.99},\qquad p>B^{1.56},
\end{equation}
where \(p\) is the unique ramified prime above \(B\).
In fact \(p\ge y/m>B^{2.01-\beta}\), whereas
\(r\ll B^{1.99}\). In particular \(p\ne r\).
At \(r\) inertia acts trivially on all embeddings, so the splitting
field is unramified there. The root differences have integral valuations
and \(v_r(Y)=1\), hence just one pair coincides. This gives the weak
mark \eqref{weak} with \(h=r\).

\smallskip
\noindent\emph{Four or five successive minima in the box.}
For dyadic \(r\asymp R_0\) let \(l\) be the number of minima of
the weak lattice at most \(4B\), in maximum norm. If \(l=5\) the
doubled count is \(O(B^5/r^3)\) for each residue by Minkowski's
second theorem and the minima count of Section~15.1. There are
\(O(R_0)\) primes and \(O(R_0)\) residues per prime, giving
\(O(B^5/R_0)\). For \(R_0\ge B^{1.1}\) this suffices. Otherwise
the weak conditions restricted to polynomials of degree at most
three still have index \(r^3\), by the constant and linear terms.
Minkowski gives a nonzero \(w\) of size \(O(r^{3/4})\). Multiplication
by \(1+jX\) preserves \eqref{weak} for differences. Section~17.1
thus supplies a bounded list of directions, one good at each
irreducible input. Their lengths are \(O(B^{.825})\) and the
witnessing strong prime is \(p\ne r\). For each direction, line
counting gains \(O(R_0^{3/4}/B)\) over the doubled count.
The resulting bound is \(O(B^4 R_0^{-1/4})\).

If \(l=4\) let \(A\) denote the product of the first four minima.
At most \(O(B^4/A)\) points occur per residue, since the fifth
minimum exceeds \(4B\). For \(A\ge r^{2.01}\) the sum is
\(O(B^4R_0^{-.01})\). Otherwise form the normal of signed maximal
minors of the four independent differences realizing these minima.
It is nonzero of size \(O(A)\). Its dot product with any lattice
element is a determinant divisible by the index \(r^3\). Testing
on \(r^2\Z^5\) gives a normal \(r b'\), with \(b'\) annihilating
the lattice modulo \(r^2\). Such a functional factors through
the surjection \(w\mapsto(w(t),w'(t))\) to
\(\Z/r^2\oplus\Z/r\), so in ascending order
\[
 0<\|b'\|_\infty\ll A/r,\qquad
 b'_j\equiv a t^j + r e_0 j t^{j-1}\pmod{r^2}\quad(0\le j\le4),
\]
with the derivative term zero at \(j=0\). The marked root \(t\ne0\bmod r\)
since \(0<|f|\le B<r\).
If \(r\mid a\), put \(b'=r z'\). Then \(A\gg r^2\),
\(\|z'\|_\infty\ll r^{.01}\), and
\(z'_0t^2-2z'_1t+z'_2=0\bmod r\). Indeed
\(z'_j=(a/r)t^j+e_0jt^{j-1}\bmod r\). If both initial entries
vanished modulo \(r\), all entries would vanish modulo \(r\),
impossible by size. Counting the first three entries and the at most
two roots gives \(O(r^{.03})\) residues.

For \(r\nmid a\), expand \((t+re_0/a)^j\) modulo \(r^2\) to see
that \(b'_j\) is a geometric progression there. If two of the
three successive length-three windows are independent over
\(\Q\), their cross product divided by \(r^2\) is an integral
nonzero vector of size \(O(A^2/r^4)\ll r^{.02}\), forcing
\(A\gg r^2\). Its reduction remains nonzero by size. Each window
reduces to a nonzero multiple of \((1,t,t^2)\), so orthogonality
gives a nontrivial quadratic relation on \(t\). There are
\(O(r^{.06})\) vectors and at most two roots for each.

If the three windows are proportional, all entries are nonzero
modulo \(r\), and overlap forces the common rational ratio
\(b'_1/b'_0=u/v\) in lowest terms with \(v>0\).
Since \(b'_4=b'_0u^4/v^4\) is integral,
\[
 b'=j(v^4,uv^3,u^2v^2,u^3v,u^4),\quad 0\ne j\in\Z,\qquad
 U^4=\max(|u|,v)^4\le\|b'\|_\infty\ll A/r\ll r^{1.01}.
\]
Hence \(O(r^{.505})\) ratios suffice.
Here \(r\nmid v\), and \(u/v\equiv t\bmod r\). Taylor expansion
in \(\Z_r\) using \eqref{weak} gives
\(r^2\mid v^5 F(u/v)\ne0\), by irreducibility. Its size is
\(O(BU^5)\), forcing \(U\gg(r^2/B)^{1/5}\gg r^{1/5}\) and
\(A\gg rU^4\gg r^{1.8}\).
Multiplying residues by the number of primes and by \(B^4/A\)
bounds these three cases respectively by \(B^4\) times
\(O(R_0^{-.97}),O(R_0^{-.94}),O(R_0^{-.295})\).

\smallskip
\noindent\emph{At most three short directions.}
Put \(H_0=c\sqrt{R_0}\) for small absolute \(c>0\).
Each occupied coset lies in an affine space of dimension at most three
inside the box. Cover it by \(O((B/H_0)^3)\) balls of radius \(H_0/2\)
centered at retained points. For weak differences \(u,v\) of positive
degrees summing to at least three,
\(r^4\mid\operatorname{Res}(u,v)\). Indeed after \(X\mapsto X+t\)
both constant coefficients are divisible by \(r^2\) and both linear
coefficients by \(r\). Use the Sylvester matrix with columns the
coefficient vectors of \(X^j u\), \(0\le j<\deg v\), and \(X^jv\),
\(0\le j<\deg u\), in increasing order of degree. Extract \(r^2,r\)
from rows zero and one. In the resulting matrix every shifted column
has its first three entries zero modulo \(r\). For shift one they
are \(0,u(0)/r,u'(0)\) in the translated notation, and for shift
two the third entry is \(u(0)\), with the same argument for \(v\).
The three rows exist by the degree assumption and are supported on
only two unshifted columns modulo \(r\), giving another factor \(r\).
Translation does not change the resultant. At size at most \(H_0\)
the determinant is \(O(H_0^8)<r^4\) by choice of \(c\), hence zero.

If there is such an irreducible quartic difference from the center,
divide out its content to obtain a primitive \(u\). Since the
content is less than \(r\), this preserves both weak congruences. Every short difference is a multiple
of it, since nonzero constants are impossible. Each ball is on a line
\(F_0+Tu\) with integral \(T\). If \(\disc u\) is nonsquare consider
\[
 P_0(T)=r^{-2}\disc_X(F_0+Tu)\in\Z[T].
\]
Integrality follows by translating \(t\) to zero, since at constant
coefficient zero the discriminant is the squared linear coefficient
times the discriminant of the quotient by \(X\).
The leading coefficient in degree eight is
\(\lc(u)^2\disc(u)/r^2\). If \(P_0\) is squarefree, the witness \(p\)
divides its nonzero resultant with \(P_0'\) by Sylvester corank at the
strong mark. Indeed at the marked parameter the Sylvester matrix
modulo \(p\) has corank at least two. All first cofactors vanish,
so the discriminant and its derivative in the parameter vanish.
Division by \(r^2\) is legitimate since \(p\ne r\).
The resultant is \(B^{O(1)}\) and nonzero. Thus there are \(O(1)\)
possible \(p\), each determining
\(P_0(T)=m^2p^2\) for fixed \(m\). Otherwise write \(P_0=U^2V\)
over \(\Z\) with \(U\) nonconstant. A constant \(V\) would be a nonsquare in \(\Q\) by the leading
coefficient, so cannot give a nonzero square value. Otherwise
\(U(T)^2 V(T)=m^2p^2\) gives \(U(T)\mid mp\). When \(p\nmid U(T)\)
we have \(U(T)\mid m\), and when \(p\mid U(T)\) we have
\(V(T)=(m/(U(T)/p))^2\mid m^2\). Each possible signed divisor
value leaves at most eight parameters since both factors are
nonconstant. Even counting \(O(m^2)\) values per \(m\) gives
\(O(B^{3\beta})\) possible parameters summed over \(m\le B^\beta\).

\smallskip
\noindent\emph{The reciprocal quartic bound.}\phantomsection\label{recipquartic}
Anderson, Bertelli and O'Dorney \cite[Theorem 1.3]{ABO} give
\(\asymp_n H^n\log H\) separable integral reciprocal polynomials
of degree \(2n\), with all coefficients bounded in modulus by \(H\)
and group different from the full \(S_2\wr S_n\), for fixed
\(n\ge1\). The leading coefficient is allowed to vary.
Consequently there are \(O(V^4\log(2V))\) separable integral
quartics \(u\) of height \(\le V\) with square discriminant.
Indeed \(X^4 u(X+X^{-1})\) is reciprocal of degree eight with even action
on the four pairs. Each root of \(u\) indexes the two solutions
of \(X+X^{-1}=\alpha\) for that root \(\alpha\). Unless
\(u(2)u(-2)=0\), all eight solutions are distinct and the group on
pairs lies in \(A_4\), so the group embeds in
\(S_2\wr A_4\), a proper subgroup of \(S_2\wr S_4\).
The input is recoverable because the images of \(1,X,\ldots,X^4\)
have distinct highest degrees. The sum of the absolute binomial
coefficients gives the height bound \(\sum_{j=0}^4 2^j V=31V\).
Apply the theorem with \(n=4,H=31V\). Either root \(2,-2\)
costs \(O(V^4)\) by solving one linear equation. Each irreducible such
difference determines \(O(1)\) marks since \(r\mid\disc u\).
At dyadic size \(V\) each ball has \(O(H_0/V)\) points, giving
\(O((B/H_0)^3H_0^4\log B)\) altogether.

Otherwise nonzero differences from centers have lower degree or are
reducible. There are \(O(H_0^4)\) of these by counting coefficients
or summing \(O(Z^{a+1}(H_0/Z)^{5-a})\) for a factor of degree
\(a=1,2\) at dyadic height \(Z\). Each determines boundedly many marks
if \(r\) divides content, a factor's leading coefficient or discriminant,
or a resultant of distinct factors. Each vector gives at most one
input per mark and ball after fixing centers. Including centers and
the previous estimates costs
\[
 \ll (B/H_0)^3(R_0^2 B^{3\beta}+H_0^4\log B)
 \ll B^{3+3\beta}R_0^{1/2}\log B\ll B^{3.995+3\beta}\log B .
\]
In the remaining case a primitive factor \(J_1\) of degree \(s=1,2\)
and height \(\asymp Z\ll\sqrt{H_0}\) vanishing at \(t\bmod r\) occurs
at least twice. Its simple root lifts, so
\(r^2\mid\operatorname{Res}(F_0,J_1)\ne0\), giving \(R_0^2\ll B^s Z^5\).
Count the prime, the factor, its root and the quotient by \(J_1^2\),
then include the balls. Dividing by \(B^4\) costs
\[
 \ll B^{-4}(B/H_0)^3 R_0 Z^{s+1}(H_0/Z^2)^{5-2s}
 =B^{-1} R_0 H_0^{2-2s}Z^{5s-9}.
\]
This is \(O(B^{-1/5}R_0^{-3/5})\) for \(s=1\) and
\(O(B^{-1}H_0^{1/2})\) for \(s=2\). All estimates save a power
after dyadic summation by \(R_0\ll B^{1.99}\). This excludes all
remaining possibilities for the prime \(r>B\) dividing \(I\), and
completes the proof of Lemma~\ref{indexlem}.
\end{proof}

\section{The double-pair case}\label{double}
After Lemma~\ref{indexlem} the part of \(Y\) above \(B\) is a
squarefree product of at most two ramified primes, since each exceeds
\(B^{1.56}\) and has field exponent two. First suppose they are all
of type \(D\). We need uniformity as the region
of integration approaches the zero sets of two polynomials.

\begin{lem}[Nine simultaneous values]\label{nine}
Let \(\phi\) map an open subset of \(\mathbb R^4\) smoothly into \(\mathbb R^9\),
and \(W\ge0\) be smooth with compact support in a fixed bounded box.
Suppose on the \(A^{-1}\)-neighborhood of that support the maps and
their derivatives through order 30 are bounded by \(A\ge2\) and
\[
 \big\|\textstyle\sum u_j\phi_j''(x)\big\|_{\rm op}
       \ge A^{-1}\|u\|_{\mathrm{Eucl}}\quad(u\in\mathbb R^9),
 \qquad \|u\|_{\mathrm{Eucl}}=\Big(\sum_{j=1}^9 u_j^2\Big)^{1/2}.
\]
This lower bound is homogeneous of degree one. Then for an absolute \(C\)
\[
 B^{-4}\sum_{z'\in\Z^4}W(z'/B)
   \ind_{B\phi(z'/B)\in\Z^9}\ll A^C B^{-26/25}.
\]
\end{lem}
\begin{proof}
Write \(\ll_*\) for a bound allowing an absolute power of \(A\).
Use a product of nine kernels
\(H^{-2}|\sum_{j=0}^{H-1}\exp(2\pi ijt)|^2\) with
\(H=\lfloor B^{3/25}\rfloor\). This is one at integer vectors and
has coefficients bounded by \(H^{-9}\). In a dyadic frequency shell
\(J\le |k|_2<2J\), take a smooth grid partition into
\(O_*(J^4)\) balls of radius \(c A^{-3}/J\) with bounded overlap,
fixed small \(c>0\). Use the same centers for every frequency in this shell and retain
only balls meeting the support. At each center let \(r\) be the number of absolute
eigenvalues of \(\sum k_j\phi_j''\) above \(1/(2A)\), capped at three.
Take the largest \(r\) with absolute values \(\mu_i\), so
\(\mu_1\ge J/A\). On the ball the Hessian changes by at most \(1/(20A)\).
The normalized contribution of one mode on this ball is
\begin{equation}\label{station}
 \ll_* J^{-4}\left(\prod_{i=1}^r(B\mu_i/J^2)^{-1/2}
                             +(B/J)^{-10}\right).
\end{equation}
Indeed Poisson summation gives phases
\(B(k\cdot\phi(x)-l\cdot x)\), \(l\in\Z^4\). Put \(x=x_0+w/J\).
Outside a ball of radius \(O(A)\) about the central gradient of
\(k\cdot\phi\), integration by parts ten times gives the summable
error with decay of order ten in the frequency distance. For the
\(O_*(1)\) remaining frequencies rotate to the central eigenbasis
and, fixing the other coordinates, set
\(v_i=(B\mu_i/J^2)^{1/2}w_i\). The restricted Hessian in \(v\) is
within \(1/10\) of a diagonal sign matrix. Derivatives of order
\(j\ge3\) needed here are \(O_*(JB^{1-j/2})\), and cutoff derivatives
are \(O_*(1)\) since \(J\ll B^{3/25}\). The restricted gradient is
bi-Lipschitz by integration on segments in the convex ball section.
The set where its norm is at most two has bounded volume. On dyadic
gradient shells of size \(R\ge1\) the volume is \(O(R^r)\) and eight
integrations by parts with smooth shell cutoffs cost \(O_*(R^{-8})\)
per unit volume. This gives \eqref{station}, including the Jacobians.

At a fixed center the matrices for different \(k\) are \(A^{-1}\)-
separated. For \(r=1,2\) they are within bounded distance of symmetric
matrices of rank at most \(r\) and norm \(O(AJ)\). A net of mesh
\(1/(AJ)\) on the Grassmannian of image spaces, followed by a unit
net on symmetric forms there, gives \(O_*(J^{r(4-r)+r(r+1)/2})\)
unit balls, each containing \(O_*(1)\) separated matrices. Hence
the counts for \(r=1,2,3\) are \(O_*(J^4),O_*(J^7),O(J^9)\).
The first eigenvalue gives \(O_*((J/B)^{1/2})\) in \eqref{station}
inside the parentheses. Each further retained one gives
\(O_*(J/B^{1/2})\). The \(J^4\) from summing the centers cancels
\(J^{-4}\), so the three contributions per shell, before \(H^{-9}\),
are bounded by
\[
 O_*\big(B^{-1/2}J^{9/2}+B^{-1}J^{17/2}+B^{-3/2}J^{23/2}\big).
\]
The summed distant-frequency error is
\(O_*(H^{-9}B^{-10}H^{19})\).
Summing the shells and including zero gives
\[
 \ll_* H^{-9}+B^{-1/2}H^{-9/2}+B^{-1}H^{-1/2}+B^{-3/2}H^{5/2}
 \ll_* B^{-26/25}.
\]
The radii, nets, cutoffs and finite integrations above incur only
polynomial losses in \(A\).
\end{proof}

For coefficients \((a,b,c,d,e,f)\) of a binary quintic define
\[
\begin{aligned}
 U={}&50a^3df-80a^3e^2-30a^2bcf+54a^2bde+36a^2c^2e-27a^2cd^2\\
     &+8ab^3f-42ab^2ce+18abc^2d-4ac^4+8b^4e-4b^3cd+b^2c^3 .
\end{aligned}
\]
Substitution of \((X^2+uX+v)^2(X+w)\) gives zero. By homogeneity
this is a polynomial identity on all \(G^2L\). Let \(U_j\) be the
coefficient of \(t^j\) after \(Z\mapsto Z+tX\), with \(Z\) the second
binary variable. These are integral equations on the same locus. Put
\[
 \mathcal I=\{0,1,2,3,4,5,6,7,9\},\qquad
 \Phi=(U_j/\sqrt{\Delta})_{j\in\mathcal I}.
\]
On the positive discriminant region \(\Phi\) is homogeneous of degree
one under positive scaling. At an integral input each prime of \(Y/m\) divides all the numerators.
Indeed the entire translated polynomial in \(t\) vanishes as an
identity on \(G^2L\) modulo that prime. Since \(Y/m\) is squarefree,
it divides each \(U_j\), so homogeneity gives
\begin{equation}\label{integral9}
 mB\Phi(B^{-1},z/B)\in\Z^9.
\end{equation}
For clarity we give an exact reproducible nondegeneracy test.
At \((0,1,0,0,0,1)\), \(\Delta=256\). In rows ordered by \(\mathcal I\)
and columns \(cc,cd,ce,cf,dd,de,df,ef,ff\), the determinant of the
second derivatives of \(\Phi\) is \(5250987\).
To check it, replace coefficient \(a_i\) in \(U\) by
\(\sum_{k=i}^5\binom{k}{i}a_k t^{k-i}\) in descending coefficient
order \(a_0=a\). For numerator \(V=U_j\) and \(R=\Delta\), form each
entry before specializing as
\[
 \frac{4R^2 V_{il}-2R(V_i R_l+V_l R_i+V R_{il})+3V R_i R_l}
      {4R^{5/2}} .
\]
Here subscripts on \(V,R\) mean differentiation. Dividing the rows
by \(1,3,12,84,-42,-42,-84,12,1\) gives determinant \(-1/1024\).
One may compute \(R\) as the polynomial resultant divided by \(a\)
before setting \(a=0\).

Apply Lemma~\ref{real} to the cleared determinant at \(a=0\), keeping
its absolute value at least \(B^{-\beta}\). Also
\(\Delta(B^{-1},z/B)\ge B^{-2\beta}\).
The change in either fixed polynomial from \(a=0\) to \(a=B^{-1}\)
is \(O(B^{-1})=o(B^{-2\beta})\) uniformly on the box. Thus both bounds
hold up to fixed factors at both arguments. Use smooth cutoffs on these
two inequalities with half the thresholds, and a fixed majorant on
the box. For fixed integer \(b\) apply Lemma~\ref{nine} in the other
four variables to \(m\Phi(B^{-1},b/B,\cdot)\). One can take
\(A=C_1 B^{1000\beta}\), including the factor \(1\le m\le B^\beta\)
in the upper derivative bounds. Scaling by \(m\) improves the lower
Hessian bound. Indeed differentiation
of the displayed rational powers gives such upper bounds through
order 30. The adjugate of the nine-row minor gives the lower bound,
and the cutoffs have the same type of derivative bounds on a
neighborhood of inverse polynomial size. Thus summing \eqref{integral9}
over \(b\) and \(m\le B^\beta\) costs
\[
 \ll B\cdot B^\beta\cdot B^{4-26/25+10^7\beta}
 =B^{4-1/25+C''\beta}
\]
for an absolute \(C''\) independent of \(\beta\). Fix \(\beta>0\)
small enough that \(C''\beta<1/50\), as well as \(\beta\le10^{-9}\).
All earlier discards are valid for this fixed choice.

\section{Quintics with a triple-root prime}\label{qgraph}
The remaining possibilities have
\[
 Y=mpq,\qquad q>B^{2+\tau}\text{ of type }T,\qquad
 p=1\text{ or }p\text{ of type }D,\qquad p\ll B^{2-\tau}.
\]
There cannot be two such \(T\) primes. We include \(p=1\) in the
same argument. We encode the coefficients by a rational three-plane.

\subsection{A rational graph}
Define the matrices
\[
 H_*=\begin{pmatrix}h_0&h_1&h_2\\h_1&h_3&h_4\\h_2&h_4&h_5\end{pmatrix},
 \qquad J=\begin{pmatrix}0&0&-2\\0&1&0\\-2&0&0\end{pmatrix},\qquad
 g=J^{-1}.
\]
The following quartics have the indicated integral multiples, with
\(h_5,h_4\) obtained by reversing the six coefficients in \(h_0,h_1\)
respectively.
\[
\begin{aligned}
 h_0={}&75a^2df-20a^2e^2-45abcf+abde+9ac^2e-3acd^2
              +12b^3 f-3b^2ce+b^2d^2,\\
 2h_1={}&100a^2ef+20abdf-36abe^2-45ac^2f+32acde-9ad^3
              +12b^2cf-3bc^2e+bcd^2,\\
 4h_2={}&375a^2f^2-110abef-15acdf+32ace^2-9ad^2e
              +32b^2df-9b^2e^2-9bc^2f+bcde,\\
 2h_3={}&125a^2f^2+30abef-55acdf+24ace^2-3ad^2e+24b^2df\\
        &-27b^2e^2-3bc^2f+21bcde-6bd^3-6c^3e+2c^2d^2 .
\end{aligned}
\]
Writing \(R=2JH_*\), \(w=(a,b,c,d,e,f)^t\), we have
\begin{equation}\label{hmatrix}
 (\operatorname{tr}R)^2-\operatorname{tr}(R^2)=30\Delta,\qquad
 \det R=-9\Delta\operatorname{tr}R,\qquad M(h)w=0,
\end{equation}
where
\[
 M(h)=\begin{pmatrix}
 -2h_2+3h_3&-2h_1&h_0&0&0&0\\
 10h_4&-6h_2+h_3&-2h_1&3h_0&0&0\\
 5h_5&2h_4&-4h_2&0&3h_0&0\\
 0&3h_5&0&-4h_2&2h_1&5h_0\\
 0&0&3h_5&-2h_4&-6h_2+h_3&10h_1\\
 0&0&0&h_5&-2h_4&-2h_2+3h_3
 \end{pmatrix}.
\]
These are direct polynomial identities. A finite check is to form the
Sylvester determinant divided by \(a\) for \(\Delta\), subtract right
from left in \eqref{hmatrix} and expand in the six indeterminates.
For the modular claims substitute the coefficient lists of
\((X+u)^3(X^2+vX+w_0)\) into \(4H_*\) and of
\((X^2+uX+v)^2(X+w_0)\) into \(\operatorname{adj}(4H_*)\).
All entries in both substitutions expand to zero. This also treats
a nonsplit quadratic. These checks only require integer arithmetic.

Consequently \(4H_*/q\) at our monic input is integral of rank at
most one modulo \(p\) when \(p>1\). Write \(4H_*/q=uv^t+pE\)
over \(\Z_p\) by lifting a rank-one factorization (allowing \(u=0\)).
In the column expansion, any term with two columns from \(uv^t\)
vanishes. Thus two-row minors are divisible by \(p\) and the determinant
by \(p^2\). For \(p=1\) the divisibility is automatic.
For \(N=R/Y\), the entries
and minors of all sizes therefore have a common denominator dividing
\((2m)^3p\). Since \(\|N\|\ll B^\beta\), the rational three-plane
\(\mathcal P=\{(x,Nx):x\in\Q^3\}\) has height
\begin{equation}\label{budget}
 \htp\mathcal P\ll m^3p B^{3\beta}\ll B^{2-\tau+6\beta}.
\end{equation}
Height here is the Euclidean length of the primitive Pl\"ucker vector,
equivalently the covolume of the saturated integral lattice in the plane.
Indeed the graph coordinates are one and the signed minors, and a
basis of the saturated lattice extends to an integral basis of
\(\Z^6\).

The plane is isotropic for
\(\Omega((x,y),(x',y'))=x^tgy'-y^tgx'\) by symmetry of \(gN\).
For a frame with top and bottom blocks \(U,V\) set
\(\det(U+tV)=\sum c_i t^i\). By \eqref{hmatrix} its Pl\"ucker
coordinates satisfy two linear equations
\begin{equation}\label{condplane}
 \alpha=c_3+9c_1=0,\qquad \gamma=c_2-15c_0=0.
\end{equation}

\subsection{Recovering the input}
A graph determines \([H_*]\). When \(h_0\ne0\) the first four rows
of \(M\) recover \(c,d,e,f\) successively in terms of \(a,b\).
The monic fiber is contained in a line, possibly reduced to a point.
Use the direction \(v\) obtained from those rows by taking \(a=0,b=1\).
We require the following open conditions in addition to \(h_0\ne0\).
The characteristic polynomial of \(R\) has distinct roots,
\(\Delta(v)\ne0\), and the equations \(M(h)v=0\) in the six unknowns
\(h\) have rank at least five. They hold at the test coefficient vector
\((0,1,0,0,0,1)\), where \(H_*=\operatorname{diag}(12,0,-20)\),
the characteristic polynomial is \(T^3+3840T\), and \(v\) is the
test vector itself. Substitution gives rank five. Choose a nonvanishing
minor there. Clearing denominators, the excluded equations specialize
at \(a=0\) to nonzero polynomials. By homogeneity a failure at
the normalized vector \((B^{-1},z/B)\) gives size \(O(B^{-1})\)
for its specialization at \((0,z/B)\), by the same uniform polynomial
estimate as in Section~\ref{cutoffs}. Apply Lemma~\ref{real} to the
fixed specialization with \(\kappa=\beta<1\).

If the monic equations give a line, take a primitive integral direction
on it, again denoted \(v\). The rank condition and \eqref{hmatrix}
give \([H_*(v)]=[H_*]\), as the first identity ensures nonvanishing.
Hence \(\Delta(v)\) is a nonzero rational square, and there are at
most two possible graphs for a direction, by the first identity and
normalization. Since \(a(v)=0\), its quartic has square discriminant.
The \hyperref[recipquartic]{reciprocal quartic bound} for at most
three short directions in Section~\ref{idx} gives
\(O(V^4\log(2V))\) possibilities at dyadic size \(V\).
With \(\zeta=\tau/4\), the directions up to \(B^{1-\zeta}\) therefore
cost \(O(B^{4-3\zeta}\log B)\) using \(O(1+B/V)\) points per line.
Each remaining graph costs \(O(B^\zeta)\) inputs.

\begin{prop}[Plane bound]\label{planes}
The number of rational graphs of height at most \(P\) that are
\(\Omega\)-isotropic, satisfy \eqref{condplane} and have \(N\) with
distinct geometric eigenvalues is \(O_\eps(P^{2+\eps})\) for each
\(\eps>0\).
\end{prop}
The proof occupies the next two sections. In view of
\eqref{budget}, the exponent \(2+\eps\) permits a saving for small
enough \(\eps\) and \(\beta\).

\section{The conic through a short vector}\label{qconic}
By Minkowski every graph contains a primitive integral
\(s=(x,y)\) of length at most \(C P^{1/3}\). Here \(x,y\) are triples
and \(y\) no longer denotes a field discriminant. Work on a dyadic
shell \(S\le|s|_2<2S\). Write
\[
 A=x^tgx,\quad C=x^tgy,\quad D=y^tgy,\quad
 M=\max(|A|,|2C|,|D|),\quad h=\gcd(A,2C,D),
\]
\[
 G=4(AD-C^2),\qquad d=(D-9A)(D+15A)+16C^2 .
\]
The quantities \(A,2C,D\) are integral. We have \(M>0\), since a totally
isotropic pair for \(g\) is proportional and would give a null eigenvector
of the self-adjoint operator \(N\). Its three distinct eigenlines are
mutually orthogonal and nondegenerate. Subscripts \(+\) and \(-\)
on positive integers retain, respectively, the prime powers above five
and those at \(2,3,5\).

Write \(W=s^\perp/\Q s\) using \(\Omega\), with lattice
\((s^\perp\cap\Z^6)/\Z s\). The map
\(\bigwedge^2W\to\bigwedge^3\Q^6\) given by wedging with \(s\)
is injective and saturated on integral lattices by basis extension.
On the exterior square use the symmetric pairing induced by
\(\Omega\), the determinant of the two-by-two matrix of pairings on
decomposable elements. In a symplectic basis its restriction to the
five-space of isotropic bivectors is proportional to wedge pairing in
symplectic volume coordinates. Its null vectors are precisely the
decomposable bivectors, by the four-dimensional Pl\"ucker relation.

\smallskip
\noindent\emph{The two local lattices.}
At every odd prime \(\ell\), \(g\) is integral with unit determinant
\(-1/4\). Thus \(\Omega\) is perfect over \(\Z_\ell\). Since \(s\)
is primitive there is \(s'\) with \(\Omega(s,s')=1\). Subtracting
the components along this pair gives an orthogonal direct sum of
its span and a perfect rank-four module \(W_0\), identified integrally
with \(W\) at \(\ell\). Choose symplectic pairs \(e_1,f_1,e_2,f_2\)
in \(W_0\) by the same construction. Write \(P_i=e_i\wedge f_i\)
and \(\xi=P_1+P_2\). In the determinant pairing on
\(\bigwedge^2 W_0\) we have
\[
 \langle \xi,u\wedge v\rangle=\Omega(u,v),\qquad
 \langle\xi,\xi\rangle=2.
\]
The six-dimensional pairing is perfect as the exterior square of an
isomorphism. Since two is a unit, the kernel of contraction by \(\Omega\)
is the orthogonal direct summand \(\xi^\perp\), hence perfect as well.
Explicitly it has basis \(P_1-P_2\) and the four wedges of one
vector from each pair. Over \(\Q\) the half wedge square of a
bivector in this basis agrees up to sign with half its determinant
norm, by expansion. At two the denominators are bounded because integral lifts pair by the fixed form \(\Omega\) and its minors.

Insert \(s\) into the two alternating trilinear forms in
\eqref{condplane}. On the five-space the two resulting covectors have
Gram matrix equal to \(-8\) times
\begin{equation}\label{contractions}
 \begin{pmatrix}9D-81A&-12C\\-12C&-D-15A\end{pmatrix},
 \qquad\text{of determinant }-9d\text{ before the common factor}.
\end{equation}
Here is why the calculation on six coordinates in Appendix~A computes
this pairing. Write \(\theta=\alpha\) or \(\gamma\). Contraction
of \(\theta\) with the inverse symplectic bivector is zero. Indeed
over \(\C\) simultaneously change both triples to make \(g\) the
identity. Each determinant monomial contains one coordinate from
each symplectic pair, so no contraction within a pair survives.
This is a tensor identity and holds over \(\Q\), hence also over
\(\Z_\ell\) for odd \(\ell\).
For \(\omega=\iota_s\theta\), in the adapted basis
\(s,s',W_0\) write
\[
 \omega=\omega_0+(s')^*\wedge\lambda,\qquad
 \omega_0\in\bigwedge^2 W_0^*,\quad\lambda\in W_0^* .
\]
There is no \(s^*\)-term because \(\iota_s\omega=0\).
The second summand pairs to zero with either covector of this form
under the dual determinant pairing, since \((s')^*\) pairs only
with \(s^*\). Also \(\omega_0(\xi)=0\), by the contraction identity
and \(\omega(s,s')=0\). The orthogonal splitting just proved therefore
identifies the norm and mutual pairing on the primitive five-space
with those of the original two covectors. This proves the restriction
assertion, including over each \(\Z_\ell\) for \(\ell>2\).

For the numerical factor, the simultaneous change of coordinates
has squared determinant on one triple \(1/\det g=-4\), and each
trilinear form acquires that same single determinant factor.
In identity coordinates the pairings are invariant quadratics in
the two triples and thus linear combinations of \(A,C,D\)
by sign changes and permutations. At \(x=u e_1,y=v e_1\) their values
on a diagonal graph on the two remaining pairs are
\[
 v(t_2t_3+9)+9u(t_2+t_3),\qquad u(t_2t_3-15)+v(t_2+t_3).
\]
There are no other terms. Polarizing the half wedge square
\(a_0a_2-a_1^2\) on coefficients of \(1,t_2+t_3,t_2t_3\)
gives \eqref{contractions} before the common factor. In detail, the
determinant pairing of a two-form with itself in these coordinates is
\(2a_0a_2-2a_1^2\). The two unmixed terms pair with one another and
the two mixed terms pair with opposite sign. Thus the factor for the
original determinant pairing is \(2(-4)=-8\).

\subsection{The saturation index}
For \(M>0\) the covectors are independent. The part \(k\) above five
of the index of their span in its saturation in the dual five-lattice
satisfies
\begin{equation}\label{kcondition}
 k\mid h_+,\qquad y\equiv t x\bmod k,\qquad
 (t^2-45)(t^2+3)\equiv0\bmod k .
\end{equation}
Here are the details, also covering \(d=0\). Work over \(\Q\) or
modulo \(\ell^j\) for \(\ell>5\). For a relation
\(u\alpha+v\gamma\) with a unit coefficient, the alternating blocks
after insertion have triple-product vectors
\[
 a=-15vx+9uy,\qquad b=9ux+vy,\qquad c=vx+uy
\]
for the top, mixed and bottom blocks. The restricted relation holds
precisely when the two-form wedges to zero with \((-gy,gx)\):
its contraction with the inverse symplectic form on the quotient
is zero. A form vanishing on the isotropic bivectors would have to
be a multiple of the quotient symplectic form, and contraction of
that form is a unit up to sign, namely two. Thus the restriction to
\(s^\perp\) must vanish. This is the wedge test because the last
covector is primitive and can be completed to a basis. Expanding the mixed parts gives
\[
 a\otimes gx+b\otimes gy=(b^tgy)I_3,\qquad
 b\otimes gx+c\otimes gy=(b^tgx)I_3 .
\]
Both right sides vanish by testing a primitive common kernel vector
of the two rows, obtained by lifting to \(\Z_\ell\) in the local case.
The unmixed parts give \(a^tgy=c^tgx=0\).
The coefficient matrix for \((a,b,c)\) in \((x,y)\) has a unit
two-row minor, since \(-15v^2-81u^2,-24uv,9u^2-v^2\) cannot
all vanish in the residue field. If only \(y\) is primitive, reduction
would give \(x=0,\ b=c=0\), impossible. Pair a column to one with
\(gx\) and to \(t\) with \(gy\). Then \(a=-tb,\ b=-tc\), so \(c\)
is primitive. The second tensor equation forces \(y=tx\), and
\(c^tgx=0\) forces \(A=0\). This is impossible over \(\Q\) for \(M>0\).
Locally it gives divisibility of all three Gram entries and
\[
 18tu+(t^2-15)v=0,\qquad(t^2+9)u+2tv=0.
\]
The determinant is \(-(t^2-45)(t^2+3)\). Modulo \(\ell\)
the last two equations cannot have zero coefficient matrix, and
\(t\) is fixed by \(x,y\) since \(x\) is primitive. Thus the relation
space has dimension at most one. The first Smith invariant is a
unit, so if the index has valuation \(j>0\), the second invariant
supplies a primitive relation modulo \(\ell^j\). This proves
\eqref{kcondition} at the full local index. Combine by Chinese
remaindering. The quartic in \eqref{kcondition} has simple roots
above five, giving \(O_\eps(k^\eps)\) choices for \(t\).

\subsection{Counting on the nonsingular conic}
For \(d\ne0\) the two hyperplanes in the five-space cut out a ternary
space with nonsingular quadratic form. Put \(e=|d|_+\). The number
of eligible graphs through \(s\) is bounded by
\begin{equation}\label{planecost}
 \ll_\eps S^\eps\left(1+\frac P S U_s\right),\qquad
 U_s=\frac{k\sqrt{h_+}}{\sqrt e}.
\end{equation}
First, the ternary integral lattice has Gram determinant with part
above five equal to \(e/k^2\). In fact a saturated binary sublattice
of a unimodular lattice has the same discriminant group as its
orthogonal complement locally. Pairing the ambient lattice onto the
dual of either gives the claim by dividing by their orthogonal sum.
Apply this to the saturated span of the two covectors. Thus the ternary
elementary divisor valuations at \(\ell>5\) are \(0,a,b\) with
\(a\le b\) and \(a\le v_\ell(h)\) by \eqref{contractions}, since
saturation can only decrease the content. In the Euclidean quotient
norm the pairing is bounded by using shortest real lifts. Hence the
ternary covolume is \(\gg\sqrt e/k\), using the bounded denominators
of pairings. Wedging with \(s\) scales each length by \(|s|_2\),
giving covolume \(\gg S^3\sqrt e/k\).

In local diagonal coordinates the zeros with coefficient valuations
\(0,a,b\) lie in at most \(b-a+1\) lattices of index at least
\(\ell^{b-a/2}\). For odd \(a\) the first two terms have opposite
valuation parity, so both have valuation at least \(b\). For even \(a\)
divide the first variable by the forced \(\ell^{a/2}\) and use the
binary congruence modulo \(\ell^{b-a}\). Distribute powers between
the two linear factors in the split case. Otherwise each variable is
divisible by \(\ell^{\lceil(b-a)/2\rceil}\). Combining gives at most
\(\tau_0(e)\ll_\eps S^\eps\) lattices, each of index at least
\(e/(k^2h_+^{3/2})\), where \(\tau_0\) is the divisor function.

A nonsingular ternary conic in a lattice of covolume \(C_0\) has
\(O(1+P/C_0^{1/3})\) projective directions represented by vectors of
length at most \(P\). Indeed its unit lifts can be divided into
\(O(1+1/r)\) arcs of length and unit tangent variation at most \(r\).
Both total lengths are bounded by the spherical Crofton formula
\cite{Santalo} and B\'ezout, since
a general great circle cuts the quadratic or the normalized cross
product of position with its quadratic gradient in boundedly many
points, counted with multiplicity. Diagonalization bounds the number
of components. Three unit vectors in one arc have determinant \(O(r^3)\)
by subtracting the first and estimating the perpendicular errors to
the initial tangent by \(O(r^2)\). Take \(r\) a small constant times
\(\min(1,C_0^{1/3}/P)\). The lattice determinant then forces dependence,
and a line meets a nonsingular conic at most twice. Applying this to
the sublattices above proves \eqref{planecost}.

\section{Summing the planes and completing the quintic proof}\label{qend}
We establish, on every dyadic shell and with \(s\) primitive and
\(M>0\),
\begin{equation}\label{sums}
 \sum_{d\ne0}U_s\ll_\eps S^{4+\eps},
 \qquad \#\{s:d=0\}\ll_\eps S^{3+\eps}.
\end{equation}
The first sum controls nonsingular conics. The second bounds the number of short vectors that lead to singular sections.

\subsection{A fixed Gram triple}
For \(G\ne0\), fixed \(A,2C,D\), and fixed \(k,t\) as in
\eqref{kcondition}, the number of possible primitive pairs is
\begin{equation}\label{rep}
 \ll_\eps S^\eps\frac{S}{\sqrt M}
       \left(\frac h k\gcd(k,|G|/h^2)\right)^{1/2}.
\end{equation}
This includes \(k=1\) without any restriction. Put
\(z=(y-tx)/k\), \(0\le t<k\). The transformed pair is primitive.
Its Gram content \(h'\) divides \(h\). Write
\(a=A/h,\ b=2C/h,\ c=D/h,\ G'=4ac-b^2\).
We have \(k\mid(h/h')(b-2ta)\) and
\(k^2\mid(h/h')(c-tb+t^2a)\), whence
\(k\mid(h/h')G'\) by subtracting the squared first linear factor
from \(4a(c-tb+t^2a)\).

Associate to \(w\) the traceless integral matrix
\(\left(\begin{smallmatrix}w_2&w_1\\-w_3&-w_2\end{smallmatrix}\right)\)
with square \(g(w,w)I_2\). Write \(X,Z\) for the matrices of \(x,z\).
The matrices \(1,X,Z,XZ\) span the rational matrix algebra, and
their integral span is an order of index \(|G|/k^2\), by the
four-column determinant and \(XZ+ZX=2g(x,z)I_2\). The multiplication
table is determined by the Gram matrix, so all pairs for this triple
are rationally conjugate, since a matrix-algebra automorphism is inner
by transporting matrix units.

Fix one primitive pair. Integral conjugacy classes in this orbit
are bounded by the number of homothety classes of rational lattices
stable under both matrices. Indeed changing an integral basis gives
integral conjugacy and the common centralizer consists of scalars.
At each \(\ell\) normalize the smaller elementary divisor valuation
to zero, so the lattice has cyclic quotient of order \(\ell^j\).
The order contains its index times the full matrix ring. Acting on
a primitive lattice vector therefore puts the index times
\(\Z_\ell^2\) into the lattice, proving \(j\le v_\ell(|G|/k^2)\).
For \(j>0\) the lattice is the inverse image of an invariant projective
line modulo \(\ell^j\). Local choices determine the normalized lattice
by intersection, since the scalings can be chosen simultaneously by
a rational number.

There are \(O(\ell^{v_\ell(h')/2})\) such lines per \(j\) with
absolute constant. Choose a combination of \(X,Z\) primitive in its
three entries with norm valuation \(v_\ell(h')+O(1)\). For \(\ell>3\)
avoid at most one projective combination failing primitivity and
at most two roots of the divided norm, with no loss in valuation.
At \(2,3\) add \(0,\ell,2\ell\) times the other matrix to a primitive
one. These three combinations remain primitive, and their norms are
values of a quadratic whose coefficient content is \(h'\).
The evaluation determinant is \(2\ell^3\), so at least one value has
valuation at most \(v_\ell(h')+v_\ell(2\ell^3)\). The eigenline equation
\(\det(w,Tw)=0\) for this combination \(T\) has discriminant four
times its norm and content dividing two locally. In each affine
projective chart, after removing content, a nonunit quadratic coefficient
either leaves a unit derivative or no root. With a unit quadratic
coefficient complete the square. A square congruence with right side
of valuation \(v\) has \(O(\ell^{\min(j,v)/2})\) roots modulo
\(\ell^j\), by extracting the common power and counting unit roots.
The bounded losses at two are harmless. The divisor bound now gives
\(O_\eps(S^\eps\sqrt{h'})\) orbits.

\smallskip
\noindent\emph{Packing in a single integral orbit.}
Return to the original pair, since the substitution defining \(z\)
commutes with conjugation. We prove that one orbit contributes
\(O((S/\sqrt M)\log(2S))\) pairs. Fix a representative \(x,y\)
in the size box. Model the hyperbolic plane by one sheet of
\(g(u,u)=-1\), taking the sign of each time axis on that sheet.
Conjugation by \(\mathrm{GL}_2(\Z)\) preserves the traceless lattice
and its form. Its kernel on the three-space consists of the scalar
units, and passing to unoriented axes can enlarge the kernel by at
most a factor two. Fix a unit time axis \(o\). The set of real
isometries moving \(o\) by at most a fixed distance is compact since the image of \(o\) is in a compact disk, and the remaining frame is
orthonormal in its positive definite orthogonal complement.
Only finitely many integral isometries belong to this set. The
stabilizer therefore has bounded order and the positive displacements
have a fixed positive lower bound. By invariance the distinct inverse
images of \(o\) are uniformly separated with bounded multiplicity.

Place equal disjoint metric balls of a fixed sufficiently small radius
about those images from transformations \(T\) sending the pair into
the box. For every \(u\) in such a ball, \(Tu\) is in a fixed compact
set up to sign. Consequently
\[
 |g(u,x)|+|g(u,y)|\ll S.
\]
The projection \(v\) of \(u\) to \(\langle x,y\rangle\) has coefficients
\(O(S^3)\) there, by inverting the Gram matrix with entries \(O(S^2)\)
and determinant \(G/4\) of modulus at least \(1/4\).
Thus \(|v|_2\ll S^4\). A normal \(w=g^{-1}(x\times y)\)
has length \(O(S^2)\) and
\(g(w,w)=(AD-C^2)/\det g\) by the cofactor identity.
Writing \(u=v+\lambda w\) gives \(|\lambda|\ll S^4\)
from \(g(u,u)=-1\). In particular \(|u|_2\ll S^6\), confining
all balls to distance \(O(\log(2S))\) of \(o\) by the hyperboloid
distance formula.

Some \(v_0\in\{x,y,x+y,x-y\}\) has \(|g(v_0,v_0)|\gg M\),
since the last two norms differ by \(4C\). Normalize it to absolute
norm one. The absolute pairing of \(u\) with this unit vector is
\(O(S/\sqrt M)\). For a timelike vector that pairing is \(\cosh r\)
with \(r\) the distance to its axis, giving a disk of area
\(2\pi(\cosh r_{\max}-1)\ll S/\sqrt M\). For a spacelike vector
use signed distance \(r\) to its orthogonal geodesic and arclength
\(t\) on the geodesic. In standard Lorentz coordinates
\(u=(\cosh r\cosh t,\cosh r\sinh t,\sinh r)\). Hence
\(|\sinh r|\ll S/\sqrt M\) and the metric is
\(dr^2+\cosh^2 r\,dt^2\). Projection to \(t\) is distance
nonincreasing, so the containing disk limits its range to
\(O(\log(2S))\). Integration of \(\cosh r\,dr\,dt\) gives area
\(O((S/\sqrt M)\log(2S))\). Dividing by the common positive ball
area and using bounded multiplicity proves the orbit bound.
Finally \(k\mid(h/h')G'\) implies
\(h'\le(h/k)\gcd(k,|G'|)\). Combining with the orbit count and
absorbing the logarithm into \(S^\eps\) proves \eqref{rep}.

\subsection{Summation when \(G\ne0\)}
Take dyadic \(M\asymp M_0,\ h\asymp H_0\), let \(R=M_0/H_0\gg1\),
and write
\[
 d=h^2 n,\qquad n=(c-9a)(c+15a)+4b^2 .
\]
There are \(O_\eps(S^\eps R)\) normalized triples of size \(O(R)\)
for each \(n\). Fix \(b\) and factor \(n-4b^2\), allowing \(O(R)\)
pairs for the at most two \(b\)'s giving zero. Also
\(\sum_{0<|n|\ll R^2}|n|_+^{-1/2}\ll R\) by summing the three
omitted prime powers as geometric series. For \(n\ne0\), multiply
\eqref{rep} by \(U_s=k/(\sqrt{h_+}\sqrt{|n|_+})\), use \(k\mid h_+\),
and allow \(S^\eps\) for the divisor choices of \(k,t\).
The result per triple and \(h\) is
\[
 \ll_\eps S^\eps\frac S{\sqrt{M_0}}\,
       \frac{\sqrt h\,\sqrt{\gcd(h,|G'|)}}{\sqrt{|n|_+}}.
\]
For a fixed normalized triple, summing
\(\sqrt{\gcd(h,|G'|)}\) over \(h\asymp H_0\) costs
\(O_\eps(H_0 S^\eps)\) by divisors of \(G'\ne0\).
Thus this dyadic contribution is
\[
 \ll_\eps S^{1+\eps} M_0^{-1/2}H_0^{3/2}R^2
 =S^{1+\eps} M_0^{3/2}H_0^{-1/2}\ll_\eps S^{4+\eps}.
\]
For \(n=0\) apply \eqref{rep} with \(k=1\) to the
\(O_\eps(S^\eps R)\) triples, giving
\(O_\eps(S^{1+\eps}\sqrt{M_0H_0})=O_\eps(S^{3+\eps})\).
Here and below arbitrarily small divisor and dyadic losses are absorbed
by changing \(\eps\).

\subsection{Degenerate Gram triples}
Set
\[
 f_4(u,v)=(v^2+27u^2)(v^2-5u^2),\quad
 j_4(u,v)=(v^2-45u^2)(v^2+3u^2).
\]
Neither has a rational projective zero. At a coprime pair the part
\(|f_4|_-\) is bounded, since neither \(5\) nor \(-27\) is a square
at \(2,3,5\), by valuations or the unit square test. Moreover
\begin{equation}\label{pell}
 \sum_{\substack{(u,v)=1\\0<\max(|u|,|v|)\le T}}
 |f_4(u,v)|^{-1/2}\ll_\eps (2T)^\eps .
\end{equation}
On a dyadic shell of size \(V\), the first factor is \(\gg V^2\).
For \(m=v^2-5u^2\ne0\) the ideal of \(v+u\sqrt5\) divides \((m)\).
There are \(O_\eps(V^\eps)\) ideals and \(O(\log(2V))\) generators
per ideal in the box by the geometric progression of absolute values
of units and the norm bound. Sum \(|m|^{-1/2}\) up to \(O(V^2)\).

When \(x=uw,y=vw\) with \(w\) primitive and \((u,v)=1\),
\(d=g(w,w)^2 f_4(u,v)\ne0\) and \(h=|g(w,w)|\).
Equation \eqref{kcondition} gives \(k\mid j_4(u,v)\), so
\(k/\sqrt{h_+}\le\sqrt{k}\ll V^2\). Counting \(O((S/V)^3)\)
vectors \(w\) and using \eqref{pell} gives \(O_\eps(S^{3+\eps})\)
for this part of the sum.

Otherwise, if \(G=0\), the pair spans a degenerate plane. Identify
\(w\) with the quadratic \(w_1 U^2+2w_2 UV+w_3 V^2\). The radical
line is the square of a rational linear form up to scaling, and its
perpendicular consists of the quadratics divisible by that form, by
polarization. Write \(x=LL_1,y=LL_2\) with \(L\) primitive of dyadic
size \(R\) and \(L_i\) integral of size \(O(S/R)\) by Gauss and
Mahler measure. Put
\((\det(L,L_1),\det(L,L_2))=j(u,v)\) with \(j>0,(u,v)=1\).
Then \((A,2C,D)=j^2(u^2,2uv,v^2)/4\), so
\(d=j^4 f_4(u,v)/16\ne0\), \(h_+=j_+^2\).
By \eqref{kcondition}, \(k\mid j(v-tu)\) by primitivity of \(L\).
Hence \(k/\gcd(k,j)\mid j_4(u,v)\), and
\[
 k/j_+\ll\min(j,(S/j)^4)\ll S^{4/5},\qquad
 U_s\ll S^{4/5}|f_4(u,v)|^{-1/2}.
\]
For a given \(L,j,u,v\) there are \(O((1+S/R^2)^2)\) choices of
the factors by the two determinant equations. For \(R\le\sqrt S\)
sum over \(O(R^2)\) choices of \(L\), \(O(S)\) choices of \(j\) and
use \eqref{pell}. The cost is \(O_\eps(S^{19/5+\eps})\).
For \(R>\sqrt S\) simply count \(O(R^2(S/R)^4)\) pairs per scale
and use \(U_s\ll S^{4/5}\). This proves \eqref{sums}.

\subsection{Singular conics and the final summation}
When \(d=0\) the contracted covectors are independent with Gram rank
one by \eqref{contractions} and \(M>0\). The ternary section has
one-dimensional radical and its conic is two distinct geometric lines.
A rational point is their intersection or lies on a rational line.
Each such line parametrizes Lagrangian extensions of a fixed rational
two-plane \(U\) through \(s\). Indeed the bivectors of two distinct
points have zero mutual wedge by polarization. Their two-planes in
\(W\) therefore meet in a line, which lifts to \(U\). Its isotropic
extensions form precisely the indicated pencil.

If \(U\) has height \(H_0\), there are \(O(1+(P/H_0)^2)\) extensions
of height at most \(P\). The rank-two quotient
\((U^\perp\cap\Z^6)/(U\cap\Z^6)\) has covolume bounded below by the
nondegenerate integral form \(2\Omega\) of bounded norm. Wedging with
a basis of \(U\cap\Z^6\) bounds the primitive extension vector by
\(P/H_0\). Use the two-minimum estimate when two directions occur,
and primitivity otherwise.

For \(H_0\le P^{2/3}\) select a primitive vector of size \(O(\sqrt{H_0})\)
in \(U\). It has \(M>0\) if the pencil includes a graph counted here,
and \(d=0\) since its conic contains a line. Each vector gives at most
two such lines. Equation \eqref{sums} bounds the number of \(U\)'s
per scale by \(O_\eps(H_0^{3/2+\eps})\). Summing the extension estimate
costs \(O(P^2)\). For greater height use the original vector of length
\(O(P^{1/3})\), with \(O_\eps(P^{1+\eps})\) choices. Each gives at most
one intersection point and two lines of \(O(P^{2/3})\) points each.
Finally \eqref{planecost} and \eqref{sums} give for the nonsingular part
\[
 \ll_\eps \sum_{S\ll P^{1/3}\ {\rm dyadic}}
             S^\eps(S^6+PS^3)\ll_\eps P^{2+\eps}.
\]
This proves Proposition~\ref{planes}.

\begin{proof}[Proof of Theorem~\ref{qmain}]
The all-\(D\) contribution saves a power by Section~\ref{double}.
In the other case combine \eqref{budget} with the graph multiplicity
from Section~\ref{qgraph} and Proposition~\ref{planes}. Apart from
the previous discards the bound is
\[
 \ll_\eps B^{4-3\zeta}\log B+
        B^{\zeta+(2-\tau+6\beta)(2+\eps)},\qquad
 \tau=1/25000,\quad\zeta=\tau/4.
\]
Take \(\eps=\tau/8\). The second exponent is below \(4-\tau\)
for \(\beta\le10^{-9}\). This is where the shift beyond \(B^2\)
matters. At \(\tau=0\) the plane estimate alone gives no saving.

For clarity about the quantifiers, choose \(\beta\) as at the end of
Section~\ref{double}, then \(\lambda\) in Lemma~\ref{small}.
Use Lemma~\ref{real} for the fixed polynomial tests and
Lemma~\ref{short} for the finitely many sparse lists, taking
\(c_0=10^{-6}\) throughout. Each invocation has a
strictly positive exponent independent of \(B\). After absorbing the
logarithms, take the minimum of the finitely many resulting savings,
the group saving in Section~1.1 and the reducible saving of
Lemma~\ref{red}. This gives a positive absolute saving without \BL. The
subsection below checks the numerical value in the statement.
\end{proof}

\subsection{One explicit choice of the saving}\label{exponent}
We give conservative numerical margins to make the quantifiers in
the proof verifiable. They are much smaller than the savings in
individual steps. The choice
\[
 \delta_5=10^{-200},\qquad
 \beta=10^{-20},\qquad\lambda=10^{-27},\qquad c_0=10^{-6}
\]
suffices. The same \(c_0\) is used for every short-mark omission, including
the one in Section~\ref{cutoffs}.

\smallskip
\noindent\emph{Analytic losses.}
In Lemma~\ref{nine} one may take \(C=10000\).
To detail the slack, the partition uses \(O(A^{12}J^4)\) centers.
In \(w\) the cutoff derivatives of order \(j\le12\) cost
\(O_j(A^{3j+1})\), and in \(v\) at most \(O_j(A^{4j+1})\)
since \(J/\sqrt{B\mu_i}\ll\sqrt A\).
Derivatives of order \(3\) to \(12\) of the rescaled phase in \(v\)
cost \(O_j(A^{1+j/2}JB^{1-j/2})\).
On gradient shells of size \(R\ge1\), a derivative of order \(i\le10\)
of the integration-by-parts vector \(\nabla\phi_*/|\nabla\phi_*|^2\),
with \(\phi_*\) the rescaled scalar phase, is
\(O_i(A^{8i}R^{-1})\) by the chain rule. The shell cutoff has
the same bound without \(R^{-1}\). For the distant frequencies take
out \(B/J\) in the \(w\) phase and use the same estimate with \(R\)
the frequency distance, since derivatives of its gradient of positive
order are \(O_i(A)\). Ten integrations differentiate the products
at most ten times in total. Even allowing \(A^{1000}\) for these
bounds, \(A^4\) for nearby frequencies, \(A^2\) for the small retained
eigenvalues, and \(A^{20}\) for the matrix net and packing leaves the
stated margin.

In Section~\ref{double} take \(A=C_1 B^{1000\beta}\).
Through order 30, differentiation of \(\Delta^{-1/2}\) costs at most
\(O(B^{61\beta})\) on the enlarged support. Smooth cutoffs at the
two polynomial thresholds cost at most \(O(B^{60\beta})\).
The Hessian entries before scaling by \(m\) are \(O(B^{5\beta})\),
and their minor has absolute value \(\gg B^{-\beta}\) by its cleared
numerator and bounded \(\Delta\). Thus the inverse minor matrix costs
\(O(B^{41\beta})\) by cofactors. The neighborhood of radius \(A^{-1}\)
lies within the enlarged region by the mean value theorem.
One may therefore take \(C''=10^7+1\).

\smallskip
\noindent\emph{Algebraic and lattice losses.}
The real-place lemma for degree \(d_0\) and \(\kappa\le1/4\) saves at
least \(\kappa/(2\cdot5^{d_0})\), by the displayed powers in its proof
and induction. The cleared Hessian determinant has degree at most
\(9\cdot19=171\). In the graph argument clearing \(h_0^4\) in the
direction gives entries of degree at most 16, so its discriminant
and the rank minor have degrees at most 128 and 80. The characteristic
discriminant has degree at most 24. Thus we may use \(d_0\le171\)
and \(\kappa=\beta\) in all of these tests, saving more than \(10^{-142}\).

The resultant \(\mathcal R\) has degree at most \(7\cdot8=56\),
so \(D\le168\) in Lemma~\ref{small}. The chosen \(\lambda\)
is admissible and the summed tails save at least \(\lambda/10\),
using \(C^{\omega(h)}\ll h^{1/10}\) for any fixed \(C\).

\clearpage
\noindent\textbf{Quintic savings by contribution.}
The table gives lower bounds for \(s\) in \(O(B^{4-s})\), allowing
fixed logarithmic factors before the final absorption. In the
normalized counts of Section~15 this means \(O(B^{-1-s})\).
Commas separate cases and the right column rounds their minimum down.
Here \(\rho=10^{-5}\), \(b_0=c_0/50\), \(\tau=1/25000\).
Use \(\rho\) also for the two harmless power losses in the
squarefree modulus sums.
\par\medskip
{\small\renewcommand{\arraystretch}{1.16}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Contribution & Saving or lower bounds & Minimum at least\\
\midrule
1, 6\quad Solvable groups, reducibles & \(.09,\ 1\)& \(.09\)\\
15\quad Small fields & \(3-1.05(1.99+\rho)\)& \(.91\)\\
Tame product, first crossing & \(.05-\rho,\ .01-\rho\)& \(.009\)\\
Small \(q\), diagonal and modes & \(.9995+.001-1,\ .068\)&\(.0005\)\\
Large \(q\), diagonal and modes & \(.001,\ 2(.615)-.005-1\)&\(.001\)\\
Prime interval, zero and cones & \(.23,\ .104,\ .88,\ .10\)&\(.10\)\\
Collision cylinders, \(i_\ell\ge3\) & \(.4,\ 1\)&\(.4\)\\
\midrule
16\quad Nonsquare blocks & \(b_0/10\)& \(2\cdot10^{-9}\)\\
Bad reduction, square pencils & \(3c_0-4b_0,\ c_0\)& \(10^{-6}\)\\
Small \(q\), small \(b\) & \(.002-5c_0,\ .001\)& \(.001\)\\
Five separated residues & \(2-\tau-5(.082)-.005-5c_0\)&\(1.58\)\\
Other intervals & \(.005/20-2\tau-5c_0\)& \(.000165\)\\
\midrule
17, 19, 20\quad Polynomial tests & \(\beta/(2\cdot5^{171})\)& \(10^{-142}\)\\
17\quad \(D\) marks on bad lines & \(.4(1-.9995),\ .2\)& \(.0002\)\\
Good \(D\), triple, weak tails & \(\lambda/5,\ \lambda/4,\ \lambda/4\)& \(2\cdot10^{-28}\)\\
Higher collisions, resultant powers & \(.9\lambda,\ 1.9\lambda\)& \(9\cdot10^{-28}\)\\
\midrule
18\quad Generator count & \(4-2.01(1.99+\rho)-12\beta\)& \(.000079\)\\
Five minima, four with large \(A\)& \(.1,\ .25,\ .01\)& \(.01\)\\
Three normal-vector cases & \(.97,\ .94,\ .295\)& \(.295\)\\
At most three minima, balls & \(.005-3\beta\)& \(.004\)\\
Repeated factor, degrees 1 and 2 & \(.2+.6,\ 1-1.99/4\)& \(.50\)\\
\midrule
19\quad Nine values & \(1/25-(10^7+1)\beta\)& \(.039\)\\
20--22\quad Short directions & \(3\tau/4\)& \(.00003\)\\
Remaining graphs & \(4-\tau/4-(2-\tau+6\beta)(2+\tau/8)\)& \(.00004\)\\
\bottomrule
\end{tabular*}}\par\medskip

The four entries for the prime interval come from the zero mode
at \(P=B^{1.23}\) and the three nonzero bounds at \(P=B^{1.56}\).
The factors \(5c_0\) pay for the number of inputs per mark. The
small-prime sums use \(\sum_{h\ge B^\lambda}h^{-1-a}\ll_a B^{-a\lambda}\)
with a possible logarithm and \(C^{\omega(h)}\ll_C h^{1/10}\).
The repeated-factor estimates use \(B\ll R_0\ll B^{1.99}\).
All bounds are for separate exceptional sets, so one takes their
minimum. Half of that minimum absorbs the fixed logarithmic losses
and finite sums, still leaving more than \(10^{-200}\).

\clearpage
\section{The counts in every degree}\label{allsummary}
\begin{proof}[Proof of Theorem~\ref{allmain}]
In degrees one and two use the exact boundary counts in Section~1.
For three and four combine \cite[Theorems 1.4 and 1.6]{CD4} at
\(\eps=1/1000\) with Lemma~\ref{red}, using \(5/2+1/\sqrt6+1/1000<2.91\). The quintic assertion is
Theorem~\ref{qmain} with Section~\ref{exponent}. For degrees at least
six use Theorem~\ref{six}. A reducible separable polynomial with
square discriminant cannot have a full point stabilizer for \(n\ge3\).
Thus the square-discriminant count is covered in these degrees as well.
\end{proof}

\subsection{Summary of the counts}
Write \(L_H=\log(2H)\). Only the last row uses \BL, through Lemma~\ref{uniform}.
The first two rows concern irreducibles. In the rows involving \(N_n\)
and \(E_n^\all\), the same polynomial may be counted in both terms.

\begin{center}
\normalsize\renewcommand{\arraystretch}{1.4}
\begin{tabular}{@{}llll@{}}
\toprule
Degrees & Contribution & Upper bound & Input\\
\midrule
\(3\) & \(I_3\) & \(H^{3/2+\eps}\) & \cite[Thm.\ 1.4]{CD4}\\
\(4\) & \(I_4\) & \(H^{5/2+1/\sqrt6+\eps}\) & \cite[Thm.\ 1.6]{CD4}\\
\(n\ge6\) composite & imprimitive & \(H^{n/2+1}\) & Lemma~\ref{imp}\\
\(n\ge3\) & \(R_n\) & \(H^{n-2}L_H^2\) & Lemma~\ref{red}\\
\(5\) & \(N_5+E_5^\all\) & \(H^{4-10^{-200}}\) & Theorem~\ref{qmain}, \S\ref{exponent}\\
\(n\ge6\) & \(N_n+E_n^\all\) & \(H^{n-1-1/2{,}000{,}000}\) & Theorem~\ref{six}\\
\(n\ge5\) & \(E_n^\all\) & \(H^{n-3/2}L_H\) & \BL, Theorem~\ref{main}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Why the point stabilizers are excluded}
The excluded point stabilizers genuinely occur at the larger scale.
For \(n\ge3\), the choice \(f=Xg\) with \(g\) monic of degree \(n-1\)
and full symmetric group already yields \(\gg_n H^{n-1}\) such forms.
For \(n=3\) this follows from the split quadratic count in
Lemma~\ref{red}. For \(n\ge4\) it follows from \cite[Theorem 1]{B}.
Conversely a point stabilizer fixes a root, hence arises from a reducible
polynomial. This explains why excluding precisely the stated permutation
action removes the main obstruction.

\clearpage
\subsection{Computing the constants in Theorem~\ref{allmain}}\label{computing}
It suffices to bound each constant from above. Absorb logarithms
using \(\log x\le x^\eta/\eta\) for \(x\ge1\) with rational \(\eta>0\)
inside the indicated margins, and cover a bounded initial range by
the size of the whole box.

\smallskip
\noindent\emph{Counting estimates.}
Use the proofs of the upper bounds in \cite{CD4,CD,B,Sch,ABO,ST}
with fixed rational error exponents. The resolvent and determinant
arguments use bounded degrees, polynomial heights and effective prime counts in ordinary intervals. The lattice and sieve estimates use volumes,
projection bounds and finite residue counts. In particular, for
\eqref{fields} one needs only the cusp estimate and the sieve before
maximality. The local proportions of types \(5\) and \(1112\) in
\cite{ST} can be bounded below effectively by finite group orbit
counts. For \(C^{\omega(m)}\ll_\eta m^\eta\) take the product of
\(\max(1,Cp^{-\eta})\) over \(p\le C^{1/\eta}\).
The real and lattice cutoffs in degree five use the parameters of
Section~\ref{exponent}. Constants in polynomial tests can be bounded
from the coefficients by differentiation, elimination and real
quantifier elimination \cite{CLO,BPR}.

\smallskip
\noindent\emph{Primes in the comparison arguments.}
The families in Sections~\ref{marks}, \ref{twistsec} and \ref{fourier}
for which we spread cohomology have fixed equations. For a sign
summand first use the entire finite cover with constant coefficients.
Stratify the parameter space in characteristic zero. On each stratum
filter the source by closed sets so that each successive difference
admits a smooth projective relative compactification with relative
simple normal crossings boundary. Such data exist by stratifying the
generic fiber into smooth pieces, resolving the compactified pairs
\cite{Ko}, shrinking the base and inducting on the complement.
They can be found by enumerating equations, charts and inverse maps.
The required identities, covering conditions, smoothness and
transversality are checked by elimination and Jacobian minors. Clearing
denominators in these checks gives a computable integer to invert,
also divisible by two. Choose the base strata smooth over the localized integers, so every component meets characteristic zero.

Smooth proper base change on all boundary intersections, followed by
localization for the pieces and the filtration, makes the compact
cohomology sheaves lisse on each stratum \cite{SGA4,SGA45}.
Kernels, cokernels, extensions and rational sign summands preserve
lissity. Thus the vanishing in Section~\ref{marks} persists. The
mod-two ranks in Lemma~\ref{threefold} can be bounded on complex
fibers by counting simplices in compatible semialgebraic
triangulations of compactified pairs \cite[Theorem 5.43]{BPR}.
One may enumerate triangulations and test them by real quantifier
elimination at one algebraic point of each connected stratum.
In Section~\ref{fourier}
the product-sign Euler characteristic on a complex hyperplane equals
the compact Euler characteristic of its open part where both forms
are squarefree, since the local system there has rank one and all
other stalks vanish. Compute it by the same triangulation. This labels
the strata by integers. Elimination on pairs of strata with unequal
labels then finds the required open and \(\Delta_*\).

\smallskip
\noindent\emph{Varying additive characters.}
Use the effective bounds for the six operations in \cite[\S8]{QST} with
\cite[Propositions 6.21 and 7.5]{QST}. For the exceptional sets apply
\cite[Theorem 6.23]{QST} first on affine space, enclosing the nonlisse
locus and axes in a hypersurface of bounded degree. Apply it again
on each irreducible component of that hypersurface, adding singular
loci and pairwise intersections to the second exceptional set.
Their degrees are bounded by the Jacobian criterion and B\'ezout.
On the remaining smooth divisorial strata strict support forces the
higher cohomology sheaves in Section~\ref{fourier} to vanish.
This bounds both exceptional degrees and the Betti numbers used
in the sieve effectively.

\clearpage
\subsection{An effective form of Theorem~\ref{main} from a uniform hypersurface bound}\label{uniformeffective}
Here and in Section~\ref{vojtaeffective} we give two independent
conditional implications. We state the parts of the stronger claims
that suffice, so that their applicability does not depend on a choice
of terminology for strong Bombieri--Lang.

\smallskip
\noindent\textbf{Uniform hypersurface hypothesis.}
There is a specified computable function \(B(s)\) with the following
property. Let \(X\subset\A^N_{\Q}\) be a geometrically integral
closed surface with a smooth projective model of general type.
Suppose \(N\le s\) and \(X\) is cut out set-theoretically by
equations of degree at most \(s\). Some polynomial of degree at most
\(B(s)\) over \(\overline{\Q}\) vanishes on \(X(\Q)\) without vanishing
identically on \(X\). The proposed bound \(B(s)=\operatorname{Ack}(23,s+1)\)
would suffice, where
\[
 \operatorname{Ack}(0,j)=j+1,\quad
 \operatorname{Ack}(i+1,0)=\operatorname{Ack}(i,1),\quad
 \operatorname{Ack}(i+1,j+1)=\operatorname{Ack}(i,\operatorname{Ack}(i+1,j)).
\]
This is the rational-field case of a uniform assertion for affine
varieties dominating a positive-dimensional variety of general type.
The identity on function fields gives the requisite dominance, using
the affine coordinates with denominator one. For clarity, a smooth
projective model of general type also supplies a differential
description of this condition. Take three sections
\(\omega_0,\omega_1,\omega_2\) of \(mK\) for which
\(z_i=\omega_i/\omega_0\), \(i=1,2\), are algebraically independent.
Such sections exist since a pluricanonical map has two-dimensional
image. Relative to \((dz_1\wedge dz_2)^{\otimes m}\) their
coefficients are \(g,gz_1,gz_2\). The forms are regular at every
discrete valuation trivial on the ground field. Indeed properness
gives a center on the model, and smoothness gives there two local
functions whose differentials frame the cotangent bundle. Thus for each valuation there are local functions \(v_1,v_2\)
such that each of \(g,gz_1,gz_2\) has the form
\[
 c\,\det\bigl(\partial v_j/\partial z_i\bigr)_{i,j=1,2}^{m}
 \quad\text{with }c\text{ in the valuation ring}.
\]
Here the derivations with respect to the \(z_i\) extend to the
function field by separability. This gives the valuation test for
general type in the uniform claim.

\smallskip
\noindent\emph{Application.}
Use the affine monic chart of the quotient in Proposition~\ref{tf}.
For generators take the coefficients and the \(G\)-orbit sums of
\(\prod r_i^{e_i}\), \(0\le e_i<n\). In fact each root satisfies the
monic equation of degree \(n\), so these monomials span the root ring
over the coefficient ring. Averaging gives the asserted generators.
Elimination computes the relations. A good rational plane adds only
linear equations in the coefficient coordinates. Hence one computes
a single \(s=s(n)\ge2\) valid for all the resulting affine surfaces
by taking a maximum over the finitely many groups. The surfaces are
geometrically integral and have general type by Lemma~\ref{surface}.

Their degrees are at most \(s^s\) by B\'ezout, using successive
hypersurface cuts in ambient dimension at most \(s\). Indeed take
generic linear combinations of the defining equations to cut down
each component of dimension greater than two, retaining the surface.
At most \(N-2\) steps are needed. Intersecting
with the hypersurface in the hypothesis gives a covering of total
degree at most \(s^s B(s)\) in these affine coordinates, with degrees
measured on projective closures. This replaces Lemma~\ref{uniform}
in the count. All projections used there are linear in these
coordinates. Lemma~\ref{det} needs only degrees, so even finding the
covering polynomial is unnecessary. The bound is uniform as the
plane varies, which a bound involving its coefficient heights would
not by itself ensure.

\clearpage
\subsection{An effective form of Theorem~\ref{main} from an effective Vojta inequality}\label{vojtaeffective}
\noindent\textbf{Effective height hypothesis.}
Given a smooth projective geometrically integral variety \(X\)
over a number field \(k\), a very ample \(L\), height presentations
and a rational \(\eta>0\), one can compute equations for a proper
closed subset \(Z\subset X\) and a constant \(C\) such that
\[
 h_{K_X}(x)\le\eta h_L(x)+C\qquad (x\in X(k)\setminus Z).
\]
This is the degree-one case over \(k\) of the claimed effective
truncated Vojta inequality with empty boundary. The counting term is
zero, and the normalized logarithmic discriminant of \(k\) is fixed
and computable. A computable \(C\) with an unspecified \(Z\) would
not supply the input used here.

\smallskip
\noindent\emph{Effective non-density on a single target.}
Let \(X\) have positive dimension and general type. Choose a very
ample \(L\) such that \(M=L-K_X\) is globally generated, using
additive notation. Write \(a_i\) for embedding sections of \(L\)
and \(b_j\) for generators of \(M\). Use their projective heights
and take \(h_{K_X}=h_L-h_M\).
Find \(m>0\) and \(0\ne u\in H^0(X,mK_X-L)\) such that each
\(u a_i b_j^m\) is the restriction of a degree-\(m\) polynomial in
the \(a_i\). Indeed bigness gives such a section for some \(m\) and
then for all its multiples by multiplying by sections of powers
of \(L\). Restriction of ambient forms is surjective in sufficiently
large degree by Serre vanishing \cite{Hart}. Thus a search by linear
algebra terminates without a vanishing threshold.

Away from \(u=0\), the projective coordinates \(u a_i b_j^m\)
have height \(h_L+m h_M\) by the product formula. Evaluation of the
ambient polynomials bounds this by \(m h_L+C'\), with \(C'\)
bounded by the local triangle inequalities on their coefficients.
Consequently \(h_L\le m h_{K_X}+C'\) there. Taking
\(\eta=1/(2m)\) gives \(h_L\le2(mC+C')\) off \(Z\cup\{u=0\}\).
Enumerate the finitely many remaining points up to this height by
bounding the minimal polynomials of the coordinate ratios. A ratio of height at most \(T\) and
degree \(d\le[k:\Q]\) has primitive minimal polynomial of coefficient
height at most \(2^d\exp(dT)\) by the Mahler measure formula. Adjoining them to the two closed
sets gives a computable proper closed set containing \(X(k)\).

\smallskip
\noindent\emph{Uniformity over the base.}
For the input to Lemma~\ref{uniform} take projective closures in the
affine coordinates of Section~\ref{uniformeffective}. These closures
are birational to the original surfaces. One can stratify the plane
parameters so that the closures form flat families. Compute a
degree-compatible Gr\"obner basis over each generic point, shrink
where its leading terms and reductions specialize, homogenize and
repeat on the complement. The standard monomials in each degree give
flatness on the stratum \cite{CLO}.

On each irreducible base piece search simultaneously over finite
extensions of \(k\), fiber powers, smooth projective targets and
dominant rational maps. Require a positive-dimensional geometrically
integral target with a pluricanonical system of full image dimension.
The equations, maps and sections are finite data, and these properties
are testable by elimination and differential ranks. Correlation and
the descent argument of the lemma guarantee termination. Pull back the
computed exceptional set, take the closure and add the indeterminacy
locus. Elimination finds a nonempty base open where the resulting
equations cut each fiber properly. Their multidegrees give the bound
in the lemma. Repeat on the complement, whose dimension decreases, taking a maximum over all pieces.
This computes a uniform bound even though the height hypothesis
only concerns individual targets.

For either route, enumerate rational directions and test the covering
condition of Lemma~\ref{directions} by elimination. The remaining
bounds in Sections~5--6 are then effective, giving \(C_n,H_0(n)\)
for Theorem~\ref{main} under the chosen hypothesis.

\clearpage
\appendix
\section{Exact checks for the identities and exponents}
The following Python code uses SymPy over the rationals. It checks
the substitutions and matrix identities in Sections~\ref{double}
and \ref{qgraph}, the nonzero Hessian minor, the rank condition
for recovery and the pairing in Section~\ref{qconic}. The variables
\(r,l,m,n,o,p\) below are \(h_0,\ldots,h_5\) in order.
The code is included for reproducibility of these finite calculations.
{\fontsize{8.2}{9.1}\selectfont
\begin{verbatim}
import sympy as s
from itertools import combinations_with_replacement
a,b,c,d,e,f,X,t,u,v,w = s.symbols('a b c d e f X t u v w')
z = [a,b,c,d,e,f]
F = sum(x*X**(5-i) for i,x in enumerate(z))
D = s.discriminant(F,X)
def coeffs(g):
    return dict(zip(z,s.Poly(g,X).all_coeffs()))
pair = coeffs((X**2+u*X+v)**2*(X+w))
triple = coeffs((X+u)**3*(X**2+v*X+w))
U = (50*a**3*d*f-80*a**3*e**2-30*a*a*b*c*f+54*a*a*b*d*e+36*a*a*c*c*e
     -27*a*a*c*d*d+8*a*b**3*f-42*a*b*b*c*e+18*a*b*c*c*d-4*a*c**4
     +8*b**4*e-4*b**3*c*d+b*b*c**3)
assert s.expand(U.xreplace(pair)) == 0
def rev(P):
    return P.xreplace(dict(zip(z,z[::-1])))
r = (75*a*a*d*f-20*a*a*e*e-45*a*b*c*f+a*b*d*e+9*a*c*c*e-3*a*c*d*d
     +12*b**3*f-3*b*b*c*e+b*b*d*d)
l = (100*a*a*e*f+20*a*b*d*f-36*a*b*e*e-45*a*c*c*f+32*a*c*d*e
     -9*a*d**3+12*b*b*c*f-3*b*c*c*e+b*c*d*d)/2
m = (375*a*a*f*f-110*a*b*e*f-15*a*c*d*f+32*a*c*e*e-9*a*d*d*e
     +32*b*b*d*f-9*b*b*e*e-9*b*c*c*f+b*c*d*e)/4
n = (125*a*a*f*f+30*a*b*e*f-55*a*c*d*f+24*a*c*e*e-3*a*d*d*e
     +24*b*b*d*f-27*b*b*e*e-3*b*c*c*f+21*b*c*d*e-6*b*d**3
     -6*c**3*e+2*c*c*d*d)/2
o,p = rev(l),rev(r)
H = s.Matrix([[r,l,m],[l,n,o],[m,o,p]])
M = s.Matrix([[-2*m+3*n,-2*l,r,0,0,0],[10*o,-6*m+n,-2*l,3*r,0,0],
              [5*p,2*o,-4*m,0,3*r,0],[0,3*p,0,-4*m,2*l,5*r],
              [0,0,3*p,-2*o,-6*m+n,10*l],[0,0,0,p,-2*o,-2*m+3*n]])
R = 2*s.Matrix([[0,0,-2],[0,1,0],[-2,0,0]])*H
assert all(s.expand(x)==0 for x in M*s.Matrix(z))
assert s.expand(R.trace()**2-(R*R).trace()-30*D)==0
assert s.expand(R.det()+9*D*R.trace())==0
assert all(s.expand(x.xreplace(triple))==0 for x in H)
assert all(s.expand(x.xreplace(pair))==0 for x in H.adjugate())
A = [sum(s.binomial(k,i)*z[k]*t**(k-i) for k in range(i,6))
     for i in range(6)]
E = s.Poly(U.xreplace(dict(zip(z,A))),t)
Z = dict(zip(z,[0,1,0,0,0,1]))
assert D.xreplace(Z)==256 and H.xreplace(Z)==s.diag(12,0,-20)
cols = [x for x in combinations_with_replacement([c,d,e,f],2) if x!=(e,e)]
rows = []
for i in [0,1,2,3,4,5,6,7,9]:
    L = E.nth(i)/s.sqrt(D)
    rows.append([L.diff(j,k).xreplace(Z) for j,k in cols])
assert s.Matrix(rows).det()==5250987
assert s.Matrix(rows).det()/s.prod([1,3,12,84,-42,-42,-84,12,1])==-s.S(1)/1024
assert R.xreplace(Z).charpoly(t).as_expr()==t**3+3840*t
# Recover the coefficient matrix of the six linear equations in h.
hh = s.symbols('h0:6')
def equations(r,l,m,n,o,p):
    return s.Matrix([[-2*m+3*n,-2*l,r,0,0,0],[10*o,-6*m+n,-2*l,3*r,0,0],
        [5*p,2*o,-4*m,0,3*r,0],[0,3*p,0,-4*m,2*l,5*r],
        [0,0,3*p,-2*o,-6*m+n,10*l],[0,0,0,p,-2*o,-2*m+3*n]])
assert equations(r,l,m,n,o,p)==M
assert (equations(*hh)*s.Matrix(z).xreplace(Z)).jacobian(hh).rank()==5
\end{verbatim}
}

\clearpage
\noindent
For the pairing, use the determinant form on the exterior square
of the dual six-space. The two columns below are the trilinear
forms evaluated on \(s\) and two coordinate vectors. Their primitive
restrictions have the same pairing, as shown in Section~\ref{qconic}.
{\fontsize{8.2}{9.1}\selectfont
\begin{verbatim}
from itertools import combinations
x,y = s.Matrix(s.symbols('x1:4')),s.Matrix(s.symbols('y1:4'))
g = s.Matrix([[0,0,-2],[0,1,0],[-2,0,0]]).inv()
O = s.zeros(6)
O[:3,3:],O[3:,:3] = g,-g
P = O.inv()
pairs = list(combinations(range(6),2))
def insert(i,j):
    a,b = s.eye(6)[:,i],s.eye(6)[:,j]
    cols = [v[:3,:]+t*v[3:,:] for v in [x.col_join(y),a,b]]
    pol = s.Poly(s.Matrix.hstack(*cols).det(),t)
    return [pol.nth(3)+9*pol.nth(1),pol.nth(2)-15*pol.nth(0)]
L = s.Matrix([insert(i,j) for i,j in pairs])
B = s.Matrix([[P.extract(i,j).det() for j in pairs] for i in pairs])
A,C,D = x.dot(g*x),x.dot(g*y),y.dot(g*y)
Q = s.Matrix([[9*D-81*A,-12*C],[-12*C,-D-15*A]])
assert all(s.expand(v)==0 for v in L.T*B*L+8*Q)
assert s.expand(Q.det()+9*((D-9*A)*(D+15*A)+16*C*C))==0
def traceless(w):
    return s.Matrix([[w[1],w[0]],[-w[2],-w[1]]])
X,Y = traceless(x),traceless(y)
T = s.Matrix.hstack(*[v.reshape(4,1) for v in [s.eye(2),X,Y,X*Y]])
assert s.expand(T.det()-4*(A*D-C*C))==0
\end{verbatim}
}

\subsection*{Checks on the exponents}
The following independent calculation uses exact fractions. The dictionary
gives the prime counts assigned to \(Q\) for the long proper selections
in Section~\ref{endSieve}. The test after the loop checks that each of
its eight rows is used. We then check the bounds and the minimum of
all 24 rows in Section~\ref{exponent}. Run the three code blocks
in order in one Python session.
{\fontsize{8.2}{9.1}\selectfont
\begin{verbatim}
from fractions import Fraction as F
from itertools import product
eps = F(1,10**6)
a = F(1,3)+F(1,200)
w = (F(2,3)-2*eps-a)/2
b = (1+eps-a-2*w)/2
def size(v):
    return v[0]*a+v[1]*w+v[2]*b
Q = {(0,2,2):(0,4,4), (1,0,1):(2,0,2), (1,0,2):(2,0,3),
     (1,1,0):(2,2,0), (1,1,1):(2,1,2), (1,1,2):(1,2,4),
     (1,2,0):(2,4,0), (1,2,1):(2,4,0)}
used = set()
for v in product(range(2),range(3),range(3)):
    if v in [(0,0,0),(1,2,2)]:
        continue
    h = size(v)
    if 2*h < 1:
        assert 3*h > h+F(1,100)
        continue
    used.add(v)
    assert all(0 <= j <= 2*i for i,j in zip(v,Q[v]))
    q = size(Q[v])
    d = 2*h-q
    assert 1 < q <= F(4,3)+4*eps and 1-d >= q-1
    assert min(3*q/4,3*(1-d),1-6*eps) > h+F(1,100)
assert used == set(Q)
assert size((1,2,2)) == 1+eps and size((1,2,4)) == F(4,3)+4*eps
assert a/2-12*(a-F(1,3)) > F(109,1000)
assert F(1,300)-102*eps > F(1,1000)
tau, beta, lam = F(1,25000), F(1,10**20), F(1,10**27)
assert F(5,1000)/20-2*tau-5*F(1,10**6) > F(1,10**4)
assert lam < beta/(24*168) and (10**7+1)*beta < F(1,50)
assert beta/(2*5**171) > F(1,10**142)
assert F('2.01')*(F('1.99')+F(1,10**5))+12*beta < 4-F(1,10**6)
assert tau/4+(2-tau+6*beta)*(2+tau/8) < 4-tau
# Rows in Section 22.5. All finite decimals here are exact.
c0, rho = F(1,10**6), F(1,10**5)
b0 = c0/50
def row(lower,*bounds):
    vals = [F(x) for x in bounds]
    assert min(vals) >= F(lower)
    return min(vals)
savings = [
    row('.09','.09',1),
    row('.91',3-F('1.05')*(F('1.99')+rho)),
    row('.009',F('.05')-rho,F('.01')-rho),
    row('.0005',F('.9995')+F('.001')-1,
        2*F('1.23')-6*F('.232')-1),
    row('.001','.001',2*F('.615')-F('.005')-1)]
t = F('1.56')
savings += [
    row('.10','.23',2*t-F('3.6')*(t-1)-1,
        3*t-5*(t-1)-1,F('2.5')*t-5*(t-1)-1),
    row('.4','.4',1),
    row('2e-9',b0/10),
    row('1e-6',3*c0-4*b0,c0),
    row('.001',F('.002')-5*c0,'.001'),
    row('1.58',2-tau-5*F('.082')-F('.005')-5*c0),
    row('.000165',F('.005')/20-2*tau-5*c0),
    row('1e-142',beta/(2*5**171)),
    row('.0002',F('.4')*(1-F('.9995')),'.2'),
    row('2e-28',lam/5,lam/4,lam/4),
    row('9e-28',F('.9')*lam,F('1.9')*lam),
    row('.000079',4-F('2.01')*(F('1.99')+rho)-12*beta),
    row('.01','.1','.25','.01'),
    row('.295',2-1-F('.03'),2-1-F('.06'),F('1.8')-1-F('.505')),
    row('.004',F('.005')-3*beta),
    row('.50',F('.2')+F('.6'),1-F('1.99')/4),
    row('.039',F(1,25)-(10**7+1)*beta),
    row('.00003',3*tau/4),
    row('.00004',4-tau/4-(2-tau+6*beta)*(2+tau/8))]
assert len(savings)==24 and min(savings)==beta/(2*5**171)
assert min(savings)/2 > F(1,10**200)
\end{verbatim}
}
\clearpage
\phantomsection
\end{document}